\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage{tikz}
\usetikzlibrary{positioning,calc,decorations.pathreplacing}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\sharedtheorem{maintheorem}{Theorem}
\sharedtheorem{maincorollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{assumption}{Assumption}
\sharedtheorem{example}{Example}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{maintheorem}{Theorem}{Theorems}
\crefname{maincorollary}{Corollary}{Corollaries}
\crefname{appendix}{Appendix}{Appendices}
\crefname{assumption}{Assumption}{Assumptions}
\crefname{example}{Example}{Examples}

\newcommand{\PBcoprime}{1.1}        %
\newcommand{\PBtable}{6.5}          %
\newcommand{\PEmain}{1.1}           %
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Cd}{\mathbb{C}^2_{\mathrm{d}}}
\newcommand{\Cr}{\mathbb{C}^2_{\mathrm{r}}}
\newcommand{\PPd}{\mathbb{P}^2_{\mathrm{d}}}
\newcommand{\PPr}{\mathbb{P}^2_{\mathrm{r}}}
\newcommand{\tX}{\widetilde{X}}
\newcommand{\tL}{\widetilde{L}}
\newcommand{\tl}{\tilde{l}}
\newcommand{\tD}{\widetilde{D}}
\newcommand{\hX}{\widehat{X}}
\newcommand{\hL}{\widehat{L}}
\newcommand{\hf}{\hat{f}}
\DeclareMathOperator{\ord}{ord}

\newcommand{\gR}{\gamma_R}
\newcommand{\gD}{\gamma_D}
\newcommand{\gQ}{\gamma_Q}
\newcommand{\gtwo}{\gamma_2}
\newcommand{\fu}{\mathfrak{u}}
\newcommand{\fw}{\mathfrak{w}}
\newcommand{\fc}{\mathfrak{c}}

\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother

\title[Orevkov maps and their boundary]{Orevkov maps: the boundary of a possible counterexample to
the plane Jacobian conjecture}
\author{Ryosuke Adachi}
\date{December 13, 2026}

\begin{document}

\begin{abstract}
Orevkov maps are possible counterexamples to the plane Jacobian conjecture of the kind that
Orevkov considered. An Orevkov map is a Keller map $F=(P,Q)$ with one dicritical component, with a
branch curve that has one place at infinity and two characteristic pairs there, and with one
further property. Orevkov states without proof the shape of the boundary of a compactified domain
and derives relations between numerical data. We prove the shape and the relations for a
compactification determined by the map, locate the line at infinity, and compute $\deg P$ and
$\deg Q$. The relations have one solution of topological degree at most $9$, which earlier
results on the degrees exclude. Hence every Orevkov map has topological degree at least $10$.
The enumeration of the solutions of topological degree at most $9$ is formalized in Lean~4.
\end{abstract}

\maketitle
{\hypersetup{linkcolor=black}\tableofcontents}

\section{Introduction}\label{sec:intro}

A \emph{Keller map} is a polynomial map from a complex affine space to itself whose Jacobian
determinant is a non-zero constant. The Jacobian conjecture asserts that every Keller map is injective
\cite{BCW1982,vandenEssen2000,Keller1939}. In 2026, Alp\"oge gave a Keller map $\C^3\to\C^3$
that is not injective \cite{AlpogeX}. Its products with identity maps show that the conjecture is
false in every dimension at least three.
Building on Alp\"oge's map, Gallagher gave non-injective Keller maps $\C^3\to\C^3$ whose
\emph{topological degree}, the number of preimages of a general point, takes every value at least
$3$ \cite[Corollary~1]{Gallagher2026}, and Gao generalized the construction to every dimension at
least three \cite{Gao2026}. The case of dimension two, the plane Jacobian
conjecture, remains open.

This paper studies possible counterexamples in the plane, that is, non-injective Keller maps
$F=(P,Q)\colon\Cd\to\Cr$, where the domain $\Cd$ and the range $\Cr$ are two copies of $\C^2$.
We write $N$ for the topological degree of $F$. The arguments use tools
that exist only in dimension two. The points over which $F$ is not proper form a curve $D\subset\Cr$
\textup{(}\cref{def:branch,lem:nonproper}\textup{)}, the \emph{branch curve} of $F$
\textup{(}also called the non-properness set\textup{)}.
Over $\Cr\setminus D$, the map $F$ is a finite unramified covering of degree $N$
\textup{(}\cref{subsec:domain}\textup{)}. If $D$ has
one place at infinity, its singularity at infinity is described by its Puiseux characteristic
pairs. The Abhyankar--Moh semigroup theorem \cite{AbhyankarMoh1973} restricts these pairs.

Orevkov \cite{Orevkov2001} compactifies the domain and the range so that $F$ extends to a
morphism $f\colon\tX\to X$ with $\tX$ smooth. He studies the curves of $\tX\setminus\Cd$, which
we call the \emph{boundary curves}. A
\emph{dicritical component} of $F$ is a boundary curve that $f$ maps onto a component of the
closure of $D$ \cite[\S2.1]{Orevkov2001}. In \cite[\S2.4]{Orevkov2001}, Orevkov considers
the maps with one dicritical component whose branch curve has two characteristic pairs at
infinity, under one further condition. For these maps, he states the shape of the boundary without proof and derives from it
relations between numbers attached to its curves.

\subsection{Results}

We take for $X$ the smallest compactification of the range, obtained by blowing up the projective
plane $\PPr\supset\Cr$ at infinity, in which the closure of $D$ and the boundary $L=X\setminus\Cr$
have normal crossings in a neighborhood of $L$. Suppose that $D$ has one place at infinity and two characteristic pairs there.
Then $L$ is a tree of rational curves, and exactly one of them
meets three other curves of $L$
\textup{(}\cref{prop:range}\textup{)}. We call it $L_1$.
We call $L_2$ the curve of $L$ that meets the closure of $D$. We say that a curve $E$ of $L$ is
\emph{unsplit} under $F$ if $f$ maps exactly one boundary curve onto $E$.

\begin{definition}
A non-injective Keller map $F$ is an \emph{Orevkov map} if
\begin{enumerate}[label=\textup{(\roman*)}]
\item its branch curve $D$ has one place at infinity and two characteristic pairs there,
\item $F$ has exactly one dicritical component $\tD$, and
\item $L_1$ is unsplit under $F$.
\end{enumerate}
\end{definition}

In place of (iii), Orevkov assumes only that some curve of $L$, not necessarily $L_1$, is unsplit \cite[\S2.4]{Orevkov2001}. We prove that, for Keller maps that satisfy (i) and (ii), the two conditions are equivalent \textup{(}\cref{thm:star}\textup{)}.

The compactification $\tX$ of the domain is not unique. We use one that depends only on $F$. The
normalization of $X$ in the function field of the domain is a normal surface $\bar X$ with a
finite morphism $\bar f\colon\bar X\to X$ that extends $F$. The \emph{minimal
compactification} of $F$ is the minimal resolution of the singularities of $\bar X$
\textup{(}\cref{def:normalized}\textup{)}. The \emph{numerical data} of $F$ are $N$
and integers attached to the boundary of the minimal compactification, such as ramification indices and determinants of chains of
boundary curves (of minus their intersection matrices) \textup{(}\cref{def:data}\textup{)}. For Orevkov maps, our main result proves
the shape of the boundary and Orevkov's relations.

\begin{maintheorem}[Orevkov's figures and relations]\label{thm:shape}
Let $F$ be an Orevkov map.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{thm:shape:a} The boundary of the minimal compactification of $F$ has simple normal
crossings and the shape of \cite[Fig.~4--6]{Orevkov2001} without the vertex of the line at
infinity of the domain \textup{(}\cref{def:shape}\textup{)}. It is a tree of rational curves in
which exactly two curves, $\tL_1$ and $\tL_2$, meet three or more others. Here, $\tL_1$ is the only
curve that $f$ maps onto $L_1$, and $f$ maps $\tL_2$ onto $L_2$. Every branch at one of them that does not
contain the other is a linear chain, and one of these chains contains the dicritical component.
\item\label{thm:shape:b} The numerical data of $F$ satisfy Orevkov's relations
\cite[(8)--(15)]{Orevkov2001}.
\end{enumerate}
\end{maintheorem}

The relations are equalities and coprimality conditions between the numerical data. For instance,
over each of the three points in which $L_1$ meets the rest of $L$, the ramification indices of
the restriction of $f$ to $\tL_1$ add up to the degree of this restriction.

\Cref{lem:range-relations,prop:shape,prop:relations} state this in full, with the relations
as \eqref{eq:O8}--\eqref{eq:O15}.
A compactification built from polynomial coordinates of the domain maps the line at infinity of
the domain to the point in which $D$ meets $L$. Some such compactification has the boundary of Orevkov's figures, with the line at
infinity on the chain that joins $\tL_2$ to the dicritical component, if and only if $P$ has two
points at infinity with respect to these coordinates.
Coordinates with this property exist \textup{(}\cref{thm:coordinates}\textup{)}. In
them, and in the coordinates of the range fixed in \cref{subsec:range}, $\deg P$ and $\deg Q$ are products of the numerical data \textup{(}\cref{prop:degrees}\textup{)}.

The new ingredient of the proof is the normalization $\bar X$, a compactification that depends
only on $F$. Away from the closure of $D$, the map $\bar f$
is branched only along $L$, whose curves meet transversally, so $\bar X$ is locally toric
there. This determines the boundary of the minimal compactification except for the
ramification indices at finitely many points, which we determine with the line at infinity of
polynomial coordinates of the domain. Each relation then computes the determinant of a part of
the boundary in two ways.

\begin{maincorollary}\label{cor:degree}
The topological degree of an Orevkov map is at least $10$.
\end{maincorollary}

The proof of \cref{cor:degree} begins with a finite enumeration of the solutions of the relations,
formalized in Lean. No solution has $N<9$, and there is exactly one with $N=9$, as Orevkov reports
\cite[\S2.4]{Orevkov2001}.
In polynomial coordinates in which $P$ has two points at infinity, this solution gives the degrees
$(64,48)$. Keller maps of these degrees are injective by the results of Moh \cite{Moh1983}, of
Valqui, Guccione and Guccione \cite{VGG2013,GGV}, and of Guccione, Guccione, Horruitiner and
Valqui \cite{GGHV} \textup{(}\cref{subsec:earlier}\textup{)}, so for $N=9$ the corollary rests on
their results. For Keller maps in general, counterexamples of topological
degree at most $5$ are excluded \textup{(}\cref{subsec:earlier}\textup{)}.

Orevkov's relations have so far rested on figures stated without proof.
\Cref{thm:shape,thm:coordinates} prove the shape, the relations and the position of the line at
infinity in his figures. \Cref{thm:star} and the relation in \cref{thm:coordinates}
between the position of the line and the points at infinity of $P$ are new
\textup{(}\cref{subsec:earlier}\textup{)}. \Cref{cor:degree} follows from Orevkov's enumeration
and the earlier results on the degrees once the relations are proved.

The solution with $N=9$ is the first of an infinite series of solutions of Orevkov's relations.
In \cite{PaperII}, an elliptic fibration on a
rational surface excludes the members of the series with $N=9e$ and $e\equiv1\pmod3$. For $N=9$,
this gives a proof that uses neither the degrees nor a computer. In \cite{PaperIII}, local models
over the singular points of the branch curve exclude three further solutions, and in
\cite{PaperIV}, a pencil of curves on the compactified domain excludes infinitely many others.

\subsection{Relation to earlier work}\label{subsec:earlier}

\emph{The method at infinity.} Orevkov studies a Keller map through its extension to
compactifications of the domain and the range \cite[\S\S1--2]{Orevkov2001}. He restricts the
determinants of the branches of their boundaries \cite[\S2.3]{Orevkov2001}. The tools are the
properties of trees obtained by blowing up a line, the edge determinant formula, the behavior of
determinants under proper maps, the coverings branched along linear chains, and the canonical
class. The case of topological degree $2$ is elementary, and degree $3$ was
excluded in \cite{Orevkov1986} by means of the Abhyankar--Moh embedding theorem \cite{AbhyankarMoh1975}. As
stated in \cite[\S2.3]{Orevkov2001}, these restrictions suffice to exclude counterexamples of
degree $4$ \cite{DomrinaOrevkov1998,Domrina2000}. The proofs for degree $4$ also use
\cite[Lemma~4.2]{Orevkov1986} and the embedding theorem.
\.Zo\l\k{a}dek extends the exclusion to topological degree $5$ by Newton--Puiseux charts
\cite[Theorem~6.12]{Zoladek2008}.
Domrina and Orevkov expect the methods at infinity to exclude every topological degree below $9$,
the smallest topological degree of a solution of Orevkov's relations
\cite[Introduction]{DomrinaOrevkov1998}. They observe that the degrees of this solution are the
first difficult case of Moh \cite{Moh1983} and Heitmann \cite{Heitmann1990}.

\emph{Orevkov's class.} We name these maps ``Orevkov maps'' after Orevkov \cite[\S2.4]{Orevkov2001}.
We know of no earlier definition of this class of polynomial maps. Orevkov's own class consists of
meromorphic immersions of $(+1)$-pairs \textup{(}\cref{subsec:class}\textup{)}, where a
$(+1)$-pair is a surface with a smooth rational curve of self-intersection $+1$. In
\cite[\S3]{Orevkov2001}, Orevkov constructs, for one solution of his relations with $N=21$, such
an immersion that is not an embedding \cite[Proposition~0.2]{Orevkov2001}, and no polynomial map
realizes it \cite[Proposition~4.1]{Orevkov2001}. The name refers to polynomial maps, not to this
immersion. Orevkov states his conditions and draws his figures for a regular
compactification, one built from polynomial coordinates of the domain \cite[\S2.4]{Orevkov2001}.
Our results concern the minimal compactification. He does not fix the compactification of the range. Without condition~(iii), Domrina
\cite[\S3, Statement~2]{Domrina2006} proves a part of the description of the boundary over $L_1$
\textup{(}\cref{rem:sources}\textup{)}.

\emph{The line at infinity.} Borisov \cite[\S3]{Borisov2015} proves that the extension of $F$ to a
regular compactification maps the proper transform of the line at infinity of the domain to a
point of the line at infinity of $\PPr$. Abhyankar
\cite[(18.15)]{Abhyankar1977} proves that $P$ has at most two points at infinity. The position of
the line in the boundary was restricted case by case in the proofs for topological degree~$4$
\cite{DomrinaOrevkov1998,Domrina2000}. We know of no earlier statement that relates the points at
infinity of $P$ to this position \textup{(}\cref{thm:coordinates}\textup{)}.

\emph{The degrees $(64,48)$.} Moh's result covers all degrees up to $100$ \cite[p.~211]{Moh1983}.
For $(64,48)$, his Appendix~II prints a reduction of the number of unknown coefficients, but not
the computation that completes it \cite[pp.~207--209]{Moh1983}. Valqui, Guccione and Guccione
solve this case by computer \cite[\S3.5]{VGG2013}, with \cite[Theorem~8.12]{GGV}.
Heitmann shows that a counterexample with both degrees below $100$ has one of four pairs of
degrees, among them $(64,48)$, the exceptional cases of Moh
\cite[Corollary~2.26]{Heitmann1990}. He studies the pair $(64,48)$ in \cite[\S3]{Heitmann1990},
and Orevkov notes that his solution with $N=9$ is the one discussed there, and that the four
solutions of his relations with $\max(\deg P,\deg Q)<100$ correspond to the four difficult cases of
Moh \cite[\S2.4]{Orevkov2001}. Guccione, Guccione, Horruitiner and Valqui exclude every pair of
degrees with maximum below $125$ except $(72,108)$ \cite[Theorem~2.1]{GGHV}, the degrees of a
solution with $N=21$ \cite{PaperIII}.

\subsection{Notation}\label{subsec:notation}

An object of the range is written with a plain letter, and the corresponding object of the
domain with the same letter and a tilde. A letter that names a space, a curve, a point, a map or
a coordinate is used on one side only. The letter $D$ denotes the branch curve, its closure
in $\PPr$ and its proper transforms. \Cref{tab:notation,tab:conventions} list the
objects, accents and letters, and \cref{tab:orevkov-names} Orevkov's names.

\begin{table}[H]
\small
\begin{tabular}{@{}lll@{}}
\toprule
Object & Domain & Range\\\midrule
affine and projective plane & $\Cd\subset\PPd$ & $\Cr\subset\PPr$\\
line at infinity & $\tl$ & $l$\\
compactification & $\tX$, with $f\colon\tX\to X$ & $X$\\
normalization of $X$ in the function field of $\Cd$ & $\bar X$, with $\bar f\colon\bar X\to X$ & \\
minimal compactification & $\hX$, with $\hf\colon\hX\to X$ & \\
boundary & $\tL=\tX\setminus\Cd$, $\hL=\hX\setminus\Cd$ & $L=X\setminus\Cr$\\
distinguished curves & $\tL_1$, $\tL_2$, $\tD$ & $L_1$, $L_2$, $D$\\
a chain and determinants & $\tilde\gamma_Q$; $\tilde d_D$, $\tilde d_2$, $\tilde d_Q$ & $\gamma_Q$; $d_D$, $d_2$, $d_Q$\\
\bottomrule
\end{tabular}
\caption{The notation for the two sides. The objects are defined in \cref{sec:setting}.}
\label{tab:notation}
\end{table}

\begin{table}[H]
\small
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Meaning & Example\\\midrule
bar & normalization, on the domain side & $\bar X$, $\bar f$\\
hat & minimal compactification, on the domain side & $\hX$, $\hL$\\
$d$ with an index & determinant of the chain or branch of that name & $d_R=\det\gamma_R$, $\tilde d_Q=\det\tilde\gamma_Q$\\
prime & the other branch at a vertex & $d_2'$\\
index $1$, $2$ & the curve $L_1$, $L_2$, or $\tL_1$, $\tL_2$ & $\gamma_2$, the twig of $L$ at $L_2$\\
$n$ & ramification index along a curve & $n_2$, along $\tL_2$\\
$\iota$ & ramification index at a point & $\iota_z$\\
$m$ & degree of the restriction of $f$ to a curve & $m_2$, on $\tL_2$\\
$k$ with an index & a count of points in \ref{ass:F3}, \ref{ass:F6} & $k_R$\\
\bottomrule
\end{tabular}
\caption{Accents and letters. The accents have no other meaning.}
\label{tab:conventions}
\end{table}

\subsection{Organization}

\Cref{sec:setting} gives the definitions. \Cref{subsec:determinants,app:range} prove the facts on
the compactifications of the domain and of the range. \Cref{sec:shape,sec:relations} prove the shape of
the boundary and Orevkov's relations, \cref{sec:star} the equivalence with Orevkov's assumption,
and \cref{subsec:line} the results on the line at infinity and the degrees. \Cref{sec:degree}
proves \cref{cor:degree}, and \cref{sec:open} states open questions. The rules for determinants, the arithmetic of \cref{lem:count,prop:line-branch,cor:leaves}, a part of the
arithmetic of Orevkov's relations and the enumeration in the proof of \cref{cor:degree} are proved
in Lean~4 with Mathlib (\cref{sec:computations}).

\subsection{AI disclosure}

The proofs, the computations, the Lean formalization and the text were produced with Claude
Fable~5.2 and Claude Opus~5.5.
The author directed the research, chose the problems and the standards for publication, and
edited the manuscript. The author is responsible for the submission.
\section{Orevkov maps}\label{sec:setting}

Throughout, $F=(P,Q)\colon\Cd\to\Cr$ with $P,Q\in\C[x_1,x_2]$ is a non-injective Keller map of
topological degree $N$. This section defines the compactifications of the range and of the
domain, the Orevkov maps, and the shape of the boundary that Orevkov's
figures describe.

\subsection{Conventions}\label{subsec:trees}

The boundaries of the compactifications in this paper are trees of rational curves. Let $\Gamma$ be a compact curve on a smooth surface whose components are smooth rational curves,
any two of which meet transversally in at most one point, no three through one point, and whose
dual graph is a tree. We identify components with vertices of the dual graph. The
\emph{determinant} $\det\Gamma$ of $\Gamma$ is the determinant of minus the intersection matrix
of its components, and the empty curve has determinant $1$ \cite[\S1.1]{Orevkov2001}. A
\emph{branch} of $\Gamma$ at a vertex $t$ is the closure of a connected component of
$\Gamma\setminus t$ \cite[\S1.1]{Orevkov2001}. It meets $t$ in exactly one point, at which we
say it is \emph{attached}. The \emph{valency} $\operatorname{val}t$ is the number of branches at
$t$. We write $[b_1,\dots,b_r]$ for a linear chain $t_1,\dots,t_r$ with $t_i^2=-b_i$, $t_i$
meeting $t_{i+1}$. A \emph{twig} at $t$ is a branch at $t$ that is a linear chain attached to $t$
at one of its ends.
If $\operatorname{val}t\ge3$, the twigs at $t$ are the maximal twigs of $\Gamma$ that meet $t$, in the
sense of Fujita \cite[\S3]{Fujita1982}. We follow the definition as stated in
\cite[\S2.1]{Palka2019}.

\subsection{The compactification of the range}\label{subsec:range}

We compactify the range by resolving the closure of the branch curve at infinity
\textup{(}\cref{prop:range}\textup{)}.

\begin{definition}[{\cite[\S2.1]{Orevkov2001}}]\label{def:branch}
Let $S$ be a smooth projective surface that contains the domain $\Cd$ as an open subset and
on which $F$ extends to a morphism $F_S\colon S\to\PPr$. The \emph{dicritical components} of $F$ are the components $C$ of
$S\setminus\Cd$ for which $F_S(C)$ is a curve other than the line at infinity. The \emph{branch
curve} of $F$ is the union $D\subset\Cr$ of the sets $F_S(C)\cap\Cr$ over the dicritical
components $C$.
\end{definition}

A further blow-up of $S$ at a point of
$S\setminus\Cd$ adds a component that $F_S$ maps to a point, so $D$ and the number of the
dicritical components do not depend on $S$.
By \cref{lem:nonproper}, $D$ is non-empty, and it is the set of points of $\Cr$ over which $F$ is
not proper. Let $l$ be the line at infinity of $\PPr$. We
assume that $D$ has \emph{one place at infinity}, that is, the closure of $D$ in $\PPr$ meets
$l$ in a single point $p_\infty$, and the germ of $D$ at $p_\infty$ is irreducible. In
particular, $D$ is irreducible.

Choose affine coordinates $(u',v')$ of the range such that the level curves of $v'$ pass through
$p_\infty$ and those of $u'$ do not. Let $r'=\deg(v'|_D)$ and $r''=\deg(u'|_D)$ be the numbers of
points in which $D$ meets a general level curve of $v'$ and of $u'$. Since the level curves of
$v'$ meet $D$ at $p_\infty$ and those of $u'$ do not, $r'<r''$. Let
\[
  (\xi_\infty,\eta_\infty)=(1/u',\,v'/u'),
\]
coordinates of $\PPr$ at $p_\infty$, in which $l=\{\xi_\infty=0\}$. In the fan of $\PPr$ with
respect to these coordinates, the rays $(1,0)$, $(0,1)$ and $(-1,-1)$ correspond to the lines
$l$, $\{v'=0\}$ and $\{u'=0\}$.

If $r'=0$, then $D$ is a line $\{v'=c\}$ and $r''=\gcd(r',r'')=1$. Otherwise, $u'$ and $v'$ have
poles of orders $r''$ and $r'$ on the place of $D$ at infinity. So $\xi_\infty$ and
$\eta_\infty$ vanish there to the orders $r''$ and $r''-r'$. Hence there is a local parameter
$\tau$ of the place, determined up to an $r''$-th root of unity, in which the germ of $D$ at
$p_\infty$ has the parametrization
\begin{equation}\label{eq:puiseux}
  \xi_\infty=\tau^{r''},\qquad \eta_\infty=\sum_{i\ge r''-r'}c_i\tau^i,\qquad c_{r''-r'}\ne0 .
\end{equation}

\begin{definition}\label{def:pairs}
If $r'=0$, the curve $D$ has no \emph{characteristic pairs} at infinity. If $r'\ge1$, let $h_1$
be the least $i$ such that $c_i\ne0$ and $r''\nmid i$ in \eqref{eq:puiseux}, and, as long as
$\gcd(r'',h_1,\dots,h_k)\ge2$, let $h_{k+1}$ be the least $i$ such that $c_i\ne0$ and
$\gcd(r'',h_1,\dots,h_k)\nmid i$. The number of these exponents is the number of
characteristic pairs of $D$ at infinity.
\end{definition}

Let $r'\ge1$. As $0<r''-r'<r''$, we have $h_1=r''-r'$ and $\gcd(r'',h_1)=\gcd(r',r'')$. Let
$k\ge1$ and $e=\gcd(r'',h_1,\dots,h_k)\ge2$. An index $i$ with $c_i\ne0$ and $e\nmid i$ exists.
Otherwise, both $\xi_\infty=\tau^{r''}$ and $\eta_\infty$ would be power series in $\tau^e$,
and the parametrization \eqref{eq:puiseux} would not be injective. So $h_{k+1}$ is defined, and
$\gcd(e,h_{k+1})<e$. Hence the exponents are finitely many, and the last of them brings the
greatest common divisor down to $1$. Multiplying $\tau$ by an $r''$-th root of unity multiplies
each $c_i$ by the $i$-th power of that root, so the exponents do not depend on the choice of
$\tau$. Hence $D$ has two characteristic pairs at infinity if and only if
\[
  \gcd(r',r'')\ge2\quad\text{and}\quad\gcd(r',r'',h_2)=1 .
\]
\Cref{rem:pairs} shows that this condition does not depend on the choice of $(u',v')$ and agrees
with the definition of \cite[\S2.4]{Orevkov2001}.

Consider compositions of blow-ups at $p_\infty$ and at points infinitely near to it. Let
$X\to\PPr$ be the shortest composition after which the union of the proper transform of $D$ and of
the total transform $L$ of $l$ is a divisor with normal crossings in a neighborhood of $L$. It is
a compactification of the range with boundary $L=X\setminus\Cr$. We keep the notation $D$
and $l$ for the proper transforms in $X$. From now on, we assume that $D$ has two characteristic
pairs at infinity. The following proposition is proved in \cref{app:range}.

\begin{proposition}[The boundary of $X$]\label{prop:range}
Let $D$ have two characteristic pairs at infinity. Then $X$ is obtained from $\PPr$ by two
toric modifications, and the following hold.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:range:a} The first modification is centered at $p_\infty$. It gives a surface
$X_1$ and creates a component $L_1$ of $L$. On $X_1$, the total transform of $l$ consists of
$L_1$ and two linear chains attached to $L_1$ at one of their ends. One ends with $l$ and has
determinant $r'/\gcd(r',r'')$, the other ends with the exceptional curve $E_X$ of the first
blow-up at $p_\infty$ and has determinant $r''/\gcd(r',r'')$. The proper transform of $D$
passes through a point $p_Q$ of $L_1$ that lies on no other component of the boundary
$X_1\setminus\Cr$ of $X_1$.
\item\label{prop:range:b} The second modification is centered at $p_Q$. It creates a component
$L_2$, a linear chain $\gQ$ between $L_1$ and $L_2$, and a twig $\gtwo$ of $L$ at $L_2$, of
determinants $d_Q$ and $d_2=\gcd(r',r'')\ge2$, with $\gcd(d_2,d_Q)=1$. The branch
$\gQ\cup L_2\cup\gtwo$ of $L$ at $L_1$ contracts to the smooth point $p_Q$.
\item\label{prop:range:c} The curve $D$ meets $L$ in a single point $p$, which lies on $L_2$
and on no other component of $L$, and $D$ is transversal to $L_2$ there.
\end{enumerate}
In particular, the two chains of \ref{prop:range:a} are the twigs of $L$ at $L_1$, and $L_1$ is
the only component of $L$ that meets three other components of $L$.
\end{proposition}

We write $\gR$ and $\gD$ for the two twigs of $L$ at $L_1$ and the integers $d_R$, $d_D$ for their
determinants. Either twig may be called $\gR$. For Orevkov maps, \cref{prop:shape} fixes
the choice. We write $p_R$, $p_D$, $p_Q$ for the points of $L_1$ where $\gR$, $\gD$, $\gQ$ are
attached, and $q_Q$, $q_2$ for the points of $L_2$ where $\gQ$ and $\gtwo$ are attached. By
\cref{prop:range}, $d_R$ and $d_D$ are the numbers $r'/d_2\ge1$ and
$r''/d_2\ge2$ in some order. The determinant of the branch of $L$ at $L_2$ that contains $L_1$ is
called $d_2'$.
Orevkov's figures print the determinants of the branches at a vertex as weights on its edges,
and \cref{fig:range} shows them for $L$ as in \cite[Fig.~5]{Orevkov2001}. We have
\begin{equation}\label{eq:coprime}
  \gcd(d_R,d_D)=1,\qquad \gcd(d_2,d_Q)=1,\qquad d_2\ge2,\qquad d_Q\ge1 ,
\end{equation}
by \cref{prop:range}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  v/.style={circle,fill,inner sep=0pt,minimum size=4pt},
  br/.style={decorate,decoration={brace,amplitude=4pt,raise=4pt}},
  sm/.style={font=\scriptsize},
]
\coordinate (L1) at (0,0);
\coordinate (L2) at (4.8,0);
\coordinate (ER) at (-2.2,1.9);
\coordinate (ED) at (-2.2,-1.9);
\coordinate (G2) at (7.8,0);
\coordinate (Db) at (4.8,-1.6);

\draw (L1) -- ($(L1)!0.3!(ER)$);
\draw[dashed] ($(L1)!0.3!(ER)$) -- (ER);
\draw (L1) -- ($(L1)!0.3!(ED)$);
\draw[dashed] ($(L1)!0.3!(ED)$) -- (ED);
\draw (L1) -- ($(L1)!0.2!(L2)$);
\draw[dashed] ($(L1)!0.2!(L2)$) -- ($(L1)!0.8!(L2)$);
\draw ($(L1)!0.8!(L2)$) -- (L2);
\draw (L2) -- ($(L2)!0.3!(G2)$);
\draw[dashed] ($(L2)!0.3!(G2)$) -- (G2);
\draw[->,>=stealth] (L2) -- (Db);

\node[v] at (L1) {};
\node at (0.2,-0.42) {$L_1$};
\node[v,label={[label distance=1pt]above:$L_2$}] at (L2) {};
\node[v,label=left:$E_R$] at (ER) {};
\node[v,label=left:$E_D$] at (ED) {};
\node[v] at (G2) {};
\node[below] at (Db) {$D$};

\draw[br] (ER) -- ($(L1)!0.4!(ER)$) node[midway,above right=5pt and 3pt] {$\gR$};
\draw[br] ($(L1)!0.4!(ED)$) -- (ED) node[midway,below right=5pt and 3pt] {$\gD$};
\draw[br] ($(L1)!0.25!(L2)$) -- ($(L1)!0.83!(L2)$)
  node[midway,above=8pt] {$\gQ$\quad($\det\gQ=d_Q$)};
\draw[br] ($(L2)!0.25!(G2)$) -- (G2) node[midway,above=8pt] {$\gtwo$};

\node[sm] at (-0.78,0.28) {$p_R$};
\node[sm] at (-0.25,0.62) {$d_R$};
\node[sm] at (-0.78,-0.28) {$p_D$};
\node[sm] at (-0.25,-0.62) {$d_D$};
\node[sm] at (0.8,-0.2) {$p_Q$};
\node[sm] at (0.8,0.2) {$1$};
\node[sm] at ($(L2)+(-0.5,-0.2)$) {$q_Q$};
\node[sm] at ($(L2)+(-0.5,0.2)$) {$d_2'$};
\node[sm] at ($(L2)+(0.5,-0.2)$) {$q_2$};
\node[sm] at ($(L2)+(0.5,0.2)$) {$d_2$};
\node[sm] at ($(L2)+(-0.2,-0.5)$) {$p$};
\end{tikzpicture}
\caption{The boundary $L$ of $X$ and the curve $D$. A vertex is a component of $L$, an edge
an intersection point, and a dashed segment a linear chain, named by the brace. The chain $\gQ$
may be empty. The arrow is $D$. At the ends of the edges at $L_1$ and $L_2$ are written the
point of attachment and the determinant of the branch in that direction.}
\label{fig:range}
\end{figure}

Once the labeling $\gR$, $\gD$ is chosen, we take the coordinates $(u,v)$ of the range to be
$u'$ and $v'$ in the following order. The level curves of $u$ meet $D$ in $d_Dd_2$ points, and
those of $v$ in $d_Rd_2$ points \textup{(}\cref{lem:first-stage}\ref{lem:first-stage:b}\textup{)}.
We always write $F=(P,Q)$ in these coordinates, that is, $P=u\circ F$ and $Q=v\circ F$. This is
the order of the coordinates in \cite[(16)]{Orevkov2001}. Passing from given affine coordinates of the range
to $(u,v)$ replaces $F$ by its composition with an affine automorphism of the range. This changes
neither the assumptions nor the conclusions of this paper, except that the statements about $P$
and $Q$ refer to these coordinates. By \cref{lem:first-stage}, the closures of the lines
$\{u=c\}$ pass through the curve $E_R$ at the end of $\gR$ away from $L_1$, and those of the lines $\{v=c\}$ through the curve
$E_D$ at the end of $\gD$ away from $L_1$. If $d_D>d_R$, then $u=u'$, $E_R=l$ and $E_D=E_X$. If $d_D<d_R$, then
$u=v'$, $E_R=E_X$ and $E_D=l$.

The function $v'$ is a morphism from $X$ to $\PP^1$. Its level curves form the pencil of
the lines through $p_\infty$, whose only base point is $p_\infty$. The first blow-up of $X\to\PPr$
is the blow-up of $p_\infty$ \textup{(}\cref{lem:first-stage}\ref{lem:first-stage:a}\textup{)},
and this pencil has no base point on that blow-up.

Finally, we put
\[
  \kappa=d_Q-d_2(d_R+d_D) .
\]

\subsection{Compactifications of the domain}\label{subsec:domain}

On the side of the domain, we use smooth compactifications on which $F$ extends to a morphism
to $X$, and the normalization of $X$ in the function field of the domain.

\begin{definition}\label{def:compactification}
A \emph{compactification of $F$} is a triple $(\tX,X,f)$, where $\tX$ is a smooth projective
surface that contains the domain $\Cd$ as an open subset and $f\colon\tX\to X$ is a morphism
that extends $F$. Its \emph{boundary} $\tL=\tX\setminus\Cd$ must be a curve with simple normal
crossings. Let $(x_1,x_2)$ be polynomial coordinates of the domain, that is, the components of a
polynomial automorphism of $\Cd$, and
$\PPd\supset\Cd$ the corresponding projective plane. A compactification $(\tX,X,f)$ of $F$ is
\emph{regular with respect to $(x_1,x_2)$} if the identity of $\Cd$ extends to a morphism
$\sigma\colon\tX\to\PPd$.
\end{definition}

Simple normal crossings means that the components are smooth, any two of them meet
transversally, and no three of them pass through one point. A compactification of $F$ does
not involve polynomial coordinates of the domain, and regularity does. We write
\[
  \tL_\infty=f^{-1}(L),
\]
and $\tL_{FC}$ for the closure of $\tL\setminus\tL_\infty$, in Orevkov's notation.
Apply \cref{def:branch} to $S=\tX$, with $F_S$ the composition of $f$ and the morphism
$X\to\PPr$. A component of $\tL$ is mapped by $f$ into $L$ if and only if $F_S$ maps it into
$l$. Hence the dicritical components are the components of $\tL_{FC}$ on which $f$ is not
constant, as in \cite[\S2.1]{Orevkov2001}. Their images are the components of the closure of $D$.

Let $(\tX,X,f)$ be regular with respect to $(x_1,x_2)$, and let $\tl$ be the line at infinity of
$\PPd$. By \cref{lem:identity}, $\sigma$ is a composition of blow-ups at
points of $\tl$ and at points infinitely near to them, and $\tL=\sigma^{-1}(\tl)$. We keep the notation $\tl$ for
the proper transforms of $\tl$. The components of $\tL$ other than $\tl$ are exceptional curves of
$\sigma$. A compactification that is regular with respect to some polynomial coordinates is a \emph{regular compactification} in the sense of \cite[\S2.1]{Orevkov2001}.

Let $\bar X$ be the normalization of $X$ in the function field $\C(x_1,x_2)$ of the domain, and
$\bar f\colon\bar X\to X$ the induced finite morphism, of degree $N$. The map $F$ is \'etale,
hence quasi-finite.
Over an affine open subset $U$ of $X$, the coordinate ring of $\bar f^{-1}(U)$ is the integral
closure of that of $U$ in $\C(x_1,x_2)$ \cite[Definition~4.1.24 and the text after it]{Liu2002}.
Its elements are integral over the coordinate ring of $U$, hence regular on the smooth variety
$F^{-1}(U)$. By this and Zariski's main theorem
\cite[Corollary~4.4.6]{Liu2002}, $F$ factors through an open immersion of the domain into $\bar X$. We regard the domain $\Cd$ as an
open subset of $\bar X$.

\begin{lemma}\label{lem:Xbar}
Let $\bar X$ and $\bar f\colon\bar X\to X$ be as above.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:Xbar:a} The complement $\bar X\setminus\Cd$ is a curve.
\item\label{lem:Xbar:b} Let $(\tX,X,f)$ be a compactification of $F$. Then $f=\bar f\circ\psi$
for a birational morphism $\psi\colon\tX\to\bar X$ that is the identity on $\Cd$, and $\psi$
contracts exactly the components of $\tL$ on which $f$ is constant.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:Xbar:a} The complement is closed, it is not empty because $\bar X$ is finite over the
projective surface $X$, and it has dimension at most $1$ because $\Cd$ is dense in $\bar X$.
Suppose that the complement has an isolated point $z$. Let $U$ be an affine open neighborhood of
$z$ in the normal surface $\bar X$ with
$U\setminus\{z\}\subset\Cd$. The coordinate functions $x_1$, $x_2$ are regular on
$U\setminus\{z\}$, hence at the generic points of all curves in $U$. As the coordinate ring of
$U$ is a normal noetherian domain, it is the intersection of its localizations at the prime
ideals of height $1$ \cite[Chapter~II, Proposition~6.3A]{Hartshorne1977}. So $x_1$ and $x_2$ are
regular on $U$, and they define a morphism $\varphi\colon U\to\Cd$ that is the identity on
$U\setminus\{z\}$. Let $(y_i)$ be a sequence of points of $\Cd$ that tends to $z$ in $\bar X$.
Then $y_i=\varphi(y_i)$ tends to $\varphi(z)$ in $\Cd$, hence in $\bar X$. As $\bar X$ is Hausdorff,
$z=\varphi(z)$ lies in $\Cd$, a contradiction.

\ref{lem:Xbar:b} The surface $\tX$ is normal, its function field is $\C(x_1,x_2)$, and $f$ is
dominant. Over an affine open subset $U$ of $X$, the elements of the coordinate ring of
$\bar f^{-1}(U)$ are integral over that of $U$ \cite[Definition~4.1.24 and the text after it]{Liu2002}, hence regular on
the normal surface $f^{-1}(U)$. So $f$ factors through a morphism
$\psi\colon\tX\to\bar X$, which is the identity on $\Cd$. As $\bar f$ is finite, a curve of
$\tX$ is contracted by $\psi$ if and only if it is contracted by $f$.
\end{proof}

By \cref{lem:Xbar}\ref{lem:Xbar:a}, the complement $\bar X\setminus\Cd$ is a curve.
Its components that do not lie over $L$ lie over $D$. Indeed, a compactification $(\tX,X,f)$ of
$F$ exists. To obtain one, blow up $\PPd$ at the points of indeterminacy of the rational map to $X$ that extends
$F$, and at the successive ones, and then until the boundary has simple normal crossings. By
\cref{lem:Xbar}\ref{lem:Xbar:b}, each component of $\bar X\setminus\Cd$ is the image of a
component of $\tL$ on which $f$ is not constant. If it does not lie over $L$, this component is
dicritical, and its image in $X$ is a component of the closure of $D$. Hence $F^{-1}(\Cr\setminus D)=\bar f^{-1}(\Cr\setminus D)$, and over $\Cr\setminus D$
the map $F$ is a finite unramified covering of degree $N$.

For every dominant polynomial map from $\C^n$ to itself, Jelonek showed that the set of points
over which it is not proper is empty or a hypersurface \cite{Jelonek1993}. For $F$, this set is
the branch curve.

\begin{lemma}\label{lem:nonproper}
The branch curve $D$ is non-empty. A point $y\in\Cr$ lies in $D$ if and only if no compact
neighborhood $K$ of $y$ has a compact preimage $F^{-1}(K)$.
\end{lemma}

\begin{proof}
If $D$ is empty, then $F$ is a finite unramified covering of $\Cr$, which is simply connected. Then $N=1$ and $F$ is injective, contrary to our assumption.

Let $y\in D$. By \cref{def:branch}, there is a dicritical component $C$ of a compactification
$S$ and a point $c\in C$ with $F_S(c)=y$. As $\Cd$ is dense in $S$, there are points $x_k\in\Cd$
that converge to $c$ in $S$, and $F(x_k)$ converges to $y$. Let $K$ be a compact neighborhood
of $y$. For large $k$, the point $x_k$ lies in $F^{-1}(K)$. If $F^{-1}(K)$ were compact, a
subsequence of $(x_k)$ would converge in $\Cd$, whereas $(x_k)$ converges to $c\notin\Cd$ in $S$.

Let $y\notin D$. The set $D$ is closed in $\Cr$, as a finite union of the sets $F_S(C)\cap\Cr$
with $F_S(C)$ closed in $\PPr$. Hence $y$ has a compact neighborhood $K$ in
$\Cr\setminus D$. Then $F^{-1}(K)=\bar f^{-1}(K)$, which is compact since $\bar f$ is finite.
\end{proof}

\begin{lemma}\label{lem:determined}
Let $(\tX,X,f)$ be a compactification of $F$. The components of $\tL$ on which $f$ is not
constant are the proper transforms of the components of $\bar X\setminus\Cd$, and the dicritical
components are the proper transforms of the curves that do not lie over $L$. In particular, the
dicritical components and the components of $\tL$ mapped onto a given component of $L$ depend
neither on the compactification nor on coordinates of the domain. Nor do the ramification indices
of $f$ along these curves and the degrees of the restrictions of $f$ to them.
\end{lemma}

\begin{proof}
By \cref{lem:Xbar}\ref{lem:Xbar:b}, $f=\bar f\circ\psi$ with a birational morphism
$\psi\colon\tX\to\bar X$ that contracts exactly the components of $\tL$ on which $f$ is constant.
As $\psi$ is the identity on $\Cd$, the open subset $\Cd$ of the connected surface
$\psi^{-1}(\Cd)$ is also closed in it, so $\psi^{-1}(\Cd)=\Cd$. Since $\psi$ is surjective, it
maps $\tL$ onto $\bar X\setminus\Cd$. The other components of $\tL$ are the proper transforms of the components of $\bar X\setminus\Cd$,
and $f$ has along them the ramification indices and degrees of $\bar f$, as $\psi$ is birational.
Such a component is dicritical if and only if its image is not contained in $L$, that is, if the
curve of $\bar X\setminus\Cd$ under it does not lie over $L$. The surface $\bar X$ and $\bar f$
depend only on $F$.
\end{proof}

\begin{definition}\label{def:normalized}
Let $\hX\to\bar X$ be the minimal resolution of the singularities of $\bar X$
\cite[Chapter~III, (6.2)]{BHPV}, and $\hf\colon\hX\to X$ its composition with $\bar f$. The
\emph{minimal compactification} of $F$ is the triple $(\hX,X,\hf)$.
\end{definition}

Every compactification $(\tX,X,f)$ of $F$ factors through it, since $f=\bar f\circ\psi$ with a
birational morphism $\psi\colon\tX\to\bar X$ \textup{(}\cref{lem:Xbar}\ref{lem:Xbar:b}\textup{)}, and $\psi$
factors through the minimal resolution \cite[Chapter~III, (6.2)]{BHPV}.

The surface $\hX$ is smooth and projective, it contains the domain $\Cd$ as an open subset, and
$\hf$ extends $F$. We write $\hL=\hX\setminus\Cd$ and $\hL_\infty=\hf^{-1}(L)$. The minimal
compactification is a compactification of $F$
\textup{(}\cref{def:compactification}\textup{)} if $\hL$ has simple normal crossings. For Orevkov maps, this holds by
\cref{lem:canonical}.

\subsection{Orevkov maps}\label{subsec:class}

A component $E$ of $L$ is \emph{unsplit} under $F$ if exactly one curve of $\bar X$ lies over $E$,
equivalently if $f$ maps exactly one component of $\tL$ onto $E$ for a compactification
$(\tX,X,f)$ of $F$ \textup{(}\cref{lem:determined}\textup{)}. Otherwise, $E$ is \emph{split}.

\begin{definition}[Orevkov maps]\label{ass:class}
A non-injective Keller map $F$ is an \emph{Orevkov map} if the following conditions hold:
\begin{enumerate}[label=\textup{(\roman*)}, ref=\textup{(\roman*)}]
\item\label{ass:class:D} its branch curve $D$ has one place at infinity and two characteristic
pairs there, so that $X$, $L$ and the notation of \cref{subsec:range} are defined;
\item\label{ass:class:dic} $F$ has exactly one dicritical component, that is, exactly one of
the curves of $\bar X\setminus\Cd$ does not lie over $L$;
\item\label{ass:class:L1} $L_1$ is unsplit under $F$.
\end{enumerate}
\end{definition}

The definition does not involve polynomial coordinates of the domain. Orevkov's class \cite[\S2.4]{Orevkov2001} is a class of meromorphic immersions of
$(+1)$-pairs. Here, a \emph{$(+1)$-pair} is a smooth complex surface together with a smooth
rational curve in it of self-intersection $+1$. A \emph{meromorphic immersion} of it into $\C^2$ is a
pair of meromorphic functions on the surface that are holomorphic off the curve and define an
immersion of its complement into $\C^2$ \cite[Definition~0.1]{Orevkov2001}. A Keller map gives one,
on a neighborhood of the line at infinity of $\PPd$. For Keller maps, it is defined by the same conditions, except that
\ref{ass:class:L1} is replaced by the assumption $(\ast)$ that some component of $L$, not
necessarily $L_1$, is unsplit \textup{(}\cref{rem:orevkov-assumptions}\textup{)}. For Keller
maps and given the other two conditions, $(\ast)$ is equivalent to \ref{ass:class:L1}
\textup{(}\cref{thm:star,cor:star-compactifications}\textup{)}.

The following definition spells out what Orevkov's figures \cite[Fig.~4--6]{Orevkov2001} and his list
of ramification indices \cite[(12)]{Orevkov2001} say about the boundary of a compactification.

\begin{definition}[The shape of Orevkov's figures]\label{def:shape}
For a compactification $(\tX,X,f)$ of $F$, we consider the following properties.
\begin{enumerate}[label=\textup{(Sh\arabic*)}, ref=\textup{(Sh\arabic*)}]
\item\label{ass:F1} \emph{The dicritical component.} The only component of $\tL_{FC}$ on which
$f$ is not constant is $\tD$. The map $f$ ramifies along $\tD$ with index $n$, and
$f|_{\tD}\colon\tD\to D$ has degree $m$. The curve $\tL_{FC}$ is a linear chain with end
$\tD$. The rest $H$ of it \textup{(}of determinant $d_H$, possibly empty\textup{)} is mapped to a
single point of $\Cr$. The curve $\tD$ meets $\tL_\infty$ in one point.
\item\label{ass:F2} \emph{Over $L_1$.} The only component of $\tL$ mapped onto $L_1$ is $\tL_1$.
The map $f$ ramifies along $\tL_1$ with index $n_1$, and $f|_{\tL_1}$ has degree $m_1$. Hence
$N=m_1n_1$.
\item\label{ass:F3} \emph{The points of $\tL_1$.} The points of $\tL_1$ over $p_R$, $p_D$, $p_Q$
and the ramification indices of $f|_{\tL_1}$ at them are the following. Over $p_R$, there are
$k_R$ points, all of index $d_R$. Over $p_D$, there are one point of index $\iota_D$ and $k_D$ points
of index $d_D$. Over $p_Q$, there are one point of index $\iota_Q$ and $k_Q$ points of index $1$.
\item\label{ass:F4} \emph{The branches at $\tL_1$.} At each point of \ref{ass:F3}, exactly one
branch of $\tL$ at $\tL_1$ is attached, and there are no other branches. The branches at the
points over $p_R$ and $p_D$ are linear chains, of determinant $\tilde d_D$ for the point of index
$\iota_D$ and of determinant $1$ for the others. The $k_Q$ branches at the points of index $1$
over $p_Q$ are linear chains of determinant $1$. The branch at the point of index $\iota_Q$, the
\emph{dicritical branch}, contains $\tL_2$ and $\tD$.
\item\label{ass:F5} \emph{Over $L_2$.} The only component of the dicritical branch mapped onto $L_2$
is $\tL_2$. The map $f$ ramifies along $\tL_2$ with index $n_2$, and $f|_{\tL_2}$ has degree
$m_2$. The part $\tilde\gamma_Q$ of $\tL$ between $\tL_1$ and $\tL_2$ is a linear chain of
determinant $\tilde d_Q$. The restriction $f|_{\tL_2}$ has ramification index $m_2$ at the point where
$\tL_2$ meets this chain, and this point is the only point of $\tL_2$ over $q_Q$.
\item\label{ass:F6} \emph{The branches at $\tL_2$.} The points of $\tL_2$ over $q_2$ are one
point of index $\iota_2$ and $k_2$ points of index $d_2$. The branches attached at them are linear
chains, of determinants $\tilde d_2$ and $1$ respectively. Among the points of $\tL_2$ over $p$,
exactly one \textup{(}of index $\iota_\Lambda$\textup{)} carries a branch, and this branch contains
$\tD$. The branches of $\tL$ at $\tL_2$ are these and the branch containing $\tL_1$.
\end{enumerate}
\begin{enumerate}[label=\textup{(Sh7$'$)}, ref=\textup{(Sh7$'$)}]
\item\label{ass:F7prime} \emph{The shape of the tree.} The part $\Lambda$ of $\tL$ between
$\tL_2$ and $\tD$ is a linear chain \textup{(}possibly empty\textup{)}, and the only vertices of
$\tL$ of valency at least $3$ are $\tL_1$ and $\tL_2$.
\end{enumerate}
\end{definition}

Properties \ref{ass:F1}--\ref{ass:F7prime} do not involve polynomial coordinates of the domain.
For a suitable labeling $\gR$, $\gD$ of the two twigs, the minimal compactification of an Orevkov map has all of them \textup{(}\cref{prop:shape}\textup{)}. The position of the line at infinity
depends on the coordinates, and so does whether the following property holds
\textup{(}\cref{thm:coordinates}\textup{)}.

\begin{definition}\label{def:F7}
A compactification $(\tX,X,f)$ of $F$ has the property
\begin{enumerate}[label=\textup{(Sh7)}, ref=\textup{(Sh7)}]
\item\label{ass:F7} \emph{the position of $\tl$,} if it is regular with respect to polynomial
coordinates $(x_1,x_2)$ of the domain, it satisfies \ref{ass:F7prime}, and the proper transform
$\tl$ of the line at infinity is a component of the chain $\Lambda$.
\end{enumerate}
\end{definition}
\section{Determinants and compactifications of the domain}\label{subsec:determinants}

This section proves the rules for the determinants of trees of curves
\textup{(}\cref{lem:det}\textup{)} and the facts about the compactifications of the domain that
the later sections use.
In the first subsection, $s$, $t$ and $w$ denote vertices of a tree of curves.

\subsection{Determinants of trees of curves}

In this subsection, $\Gamma$ is a curve as in \cref{subsec:trees}, and $\mathcal I_\Gamma$ denotes
minus the intersection matrix of its components, so that $\det\Gamma=\det\mathcal I_\Gamma$.

\begin{lemma}\label{lem:det}
Let $\Gamma$ be a curve as in \cref{subsec:trees}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:det:a} \emph{Vertex formula.} Let $t$ be a vertex with $t^2=-b$, let
$\Gamma_1,\dots,\Gamma_r$ be the branches at $t$, and let $w_i$ be the vertex of $\Gamma_i$ that meets $t$.
Then
\[
  \det\Gamma=b\prod_i\det\Gamma_i-\sum_i\det(\Gamma_i\setminus w_i)\prod_{j\ne i}\det\Gamma_j .
\]
\item\label{lem:det:b} \emph{Edge formula.} Let $t$ and $w$ be vertices that meet, and let
$\Gamma_t\ni t$ and $\Gamma_w\ni w$ be the two parts of $\Gamma$ obtained by removing the edge
$tw$. Then $\det\Gamma=\det\Gamma_t\det\Gamma_w-\det(\Gamma_t\setminus t)\det(\Gamma_w\setminus w)$.
\item\label{lem:det:c} \emph{Edge formula across a chain}
\cite[Proposition~1.1]{Orevkov2001}. Let $s$ and $t$ be vertices joined by a linear chain
$\Gamma'$ \textup{(}not containing $s$, $t$; possibly empty\textup{)}, and let $\Gamma_s\ni s$ and
$\Gamma_t\ni t$ be the two parts of $\Gamma$ obtained by removing $\Gamma'$ \textup{(}the edge $st$
if $\Gamma'$ is empty\textup{)}. Then
\[
  \det\Gamma\cdot\det\Gamma'=\det(\Gamma_t\cup\Gamma')\det(\Gamma_s\cup\Gamma')
  -\det(\Gamma_s\setminus s)\det(\Gamma_t\setminus t).
\]
Here, $\Gamma_t\cup\Gamma'$ is the branch at $s$ that contains $\Gamma'$, and
$\det(\Gamma_s\setminus s)$ is the product of the determinants of the other branches at $s$. The
same holds with $s$ and $t$ exchanged.
\item\label{lem:det:d} \emph{Blow-ups.} Blowing up a point of $\Gamma$ and adding the exceptional
curve to the total transform does not change the determinant.
\item\label{lem:det:e} \emph{Chains.} For a chain $[b_1,\dots,b_r]$ with $r\ge1$ and all
$b_i\ge2$, we have $\det[b_1,\dots,b_r]>\det[b_2,\dots,b_r]\ge1$ and
\[
  \frac{\det[b_1,\dots,b_r]}{\det[b_2,\dots,b_r]}=b_1-\cfrac{1}{b_2-\cfrac{1}{\ \ddots\ }} .
\]
The chain is determined by the pair $(\det[b_1,\dots,b_r],\det[b_2,\dots,b_r])$. In particular,
$\det[b_1,\dots,b_r]\ge2$, and a chain
of determinant $1$ all of whose self-intersections are at most $-2$ is empty.
\end{enumerate}
\end{lemma}

\begin{proof}
Item \ref{lem:det:c} is proved after \cref{lem:dual}.

\ref{lem:det:a} Split $\mathcal I_\Gamma$ according to the row and the column of $t$. The only
non-zero entries between $t$ and $\Gamma_i$ are the entries $-1$ at $(t,w_i)$. The Schur complement
of the block of the branches gives
$\det\Gamma=\prod_i\det\Gamma_i\cdot\bigl(b-\sum_i(\mathcal I_{\Gamma_i}^{-1})_{w_iw_i}\bigr)$, and
$(\mathcal I_{\Gamma_i}^{-1})_{w_iw_i}=\det(\Gamma_i\setminus w_i)/\det\Gamma_i$ by Cramer's rule. If some
$\det\Gamma_i=0$, the formula holds as an identity of polynomials in the entries.

\ref{lem:det:b} The same computation, the only non-zero entry between the two blocks being the
entry $-1$ at $(t,w)$.

\ref{lem:det:d} By \ref{lem:det:a}, $\det\Gamma$ is an affine function of $b$ with slope
$\det(\Gamma\setminus t)$. Suppose first that the point lies on one component $t$ only. Then
$t^2$ drops by $1$ and a $(-1)$-curve $\mathcal E$ is attached to $t$. By \ref{lem:det:b} for the
edge $t\mathcal E$, the new determinant is
$\bigl(\det\Gamma+\det(\Gamma\setminus t)\bigr)\cdot1-\det(\Gamma\setminus t)\cdot1=\det\Gamma$.
Suppose now that the point is $t\cap w$. Let $\Gamma_t$ and $\Gamma_w$ be as in \ref{lem:det:b}.
After the blow-up, the branches at the new $(-1)$-curve are the proper transforms of $\Gamma_t$
and $\Gamma_w$, in which $t^2$ and $w^2$ have dropped by $1$. By \ref{lem:det:a} at the new
$(-1)$-curve, the new determinant is
\begin{multline*}
  \bigl(\det\Gamma_t+\det(\Gamma_t\setminus t)\bigr)\bigl(\det\Gamma_w+\det(\Gamma_w\setminus w)\bigr)
  -\det(\Gamma_t\setminus t)\bigl(\det\Gamma_w+\det(\Gamma_w\setminus w)\bigr)\\
  -\bigl(\det\Gamma_t+\det(\Gamma_t\setminus t)\bigr)\det(\Gamma_w\setminus w)
  =\det\Gamma_t\det\Gamma_w-\det(\Gamma_t\setminus t)\det(\Gamma_w\setminus w)=\det\Gamma .
\end{multline*}

\ref{lem:det:e} We argue by induction on $r$. If $r=1$, then $\det[b_1]=b_1\ge2$, the chain
$[b_2,\dots,b_r]$ is empty, of determinant $1$, and the quotient is $b_1$. Let $r\ge2$. By
\ref{lem:det:a} at the first vertex of the chain,
\[
  \det[b_1,\dots,b_r]=b_1\det[b_2,\dots,b_r]-\det[b_3,\dots,b_r] ,
\]
where $[b_3,\dots,b_r]$ is empty if $r=2$. By induction,
$\det[b_2,\dots,b_r]>\det[b_3,\dots,b_r]\ge1$, so
$\det[b_1,\dots,b_r]\ge2\det[b_2,\dots,b_r]-\det[b_3,\dots,b_r]>\det[b_2,\dots,b_r]$. Dividing by
$\det[b_2,\dots,b_r]$ gives
\[
  \frac{\det[b_1,\dots,b_r]}{\det[b_2,\dots,b_r]}
  =b_1-\cfrac{1}{\det[b_2,\dots,b_r]/\det[b_3,\dots,b_r]} ,
\]
hence the continued fraction by induction. Here, the subtracted term lies strictly between $0$ and
$1$, so the quotient is not an integer, whereas it is the integer $b_1$ if $r=1$. So the pair
$(\det[b_1,\dots,b_r],\det[b_2,\dots,b_r])$ determines whether $r=1$, then $b_1$ as the least
integer that is at least the quotient, and then the pair
$(\det[b_2,\dots,b_r],\det[b_3,\dots,b_r])$, whose second entry is
$b_1\det[b_2,\dots,b_r]-\det[b_1,\dots,b_r]$. By induction, it determines the chain.
\end{proof}

For components $s$, $t$ of $\Gamma$, let $\ell(s,t)$ be the product of the determinants of the
connected components of $\Gamma$ minus the vertices of the path from $s$
to $t$. For $s=t$, the path is $s$, and $\ell(s,s)=\det(\Gamma\setminus s)$. If $\det\Gamma=-1$,
the intersection matrix of the components of $\Gamma$ is unimodular, so for each component $s$
there is a unique integral divisor $s^*$ supported on $\Gamma$ with $s^*\cdot w=\delta_{sw}$ for
all components $w$.

\begin{lemma}\label{lem:dual}
Let $\Gamma$ be a curve as in \cref{subsec:trees} with $\det\Gamma=-1$, and let $s$, $t$ be components of $\Gamma$. The
coefficient of $s^*$ at $t$ is $\ell(s,t)$.
\end{lemma}

\begin{proof}
We show that for every curve $\Gamma$ as in \cref{subsec:trees}, without a condition on
$\det\Gamma$,
\begin{equation}\label{eq:adjugate}
  \sum_t\ell(s,t)\,(t\cdot w)=-\det\Gamma\cdot\delta_{sw}
\end{equation}
for all components $s$, $w$. For $\det\Gamma=-1$, this says that $\sum_t\ell(s,t)\,t$ has the
property that defines $s^*$. Let $w^2=-b$, let $\Gamma_1,\dots,\Gamma_r$ be the branches at $w$, and let
$t_i$ be the vertex of $\Gamma_i$ that meets $w$.

Let $w\ne s$, and let $\Gamma_1$ be the branch containing $s$. Let $\ell_{\Gamma_1}(s,t_1)$ be
$\ell(s,t_1)$ computed in $\Gamma_1$. Then
\begin{gather*}
  \ell(s,w)=\ell_{\Gamma_1}(s,t_1)\prod_{i\ge2}\det\Gamma_i,\\
  \ell(s,t_i)=\ell_{\Gamma_1}(s,t_1)\det(\Gamma_i\setminus t_i)\prod_{j\ge2,\,j\ne i}\det\Gamma_j
  \quad(i\ge2),\\
  \ell(s,t_1)=\ell_{\Gamma_1}(s,t_1)\det(\{w\}\cup \Gamma_2\cup\dots\cup \Gamma_r).
\end{gather*}
By \cref{lem:det}\ref{lem:det:a},
$\det(\{w\}\cup \Gamma_2\cup\dots\cup \Gamma_r)=b\prod_{i\ge2}\det\Gamma_i-\sum_{i\ge2}\det(\Gamma_i\setminus t_i)
\prod_{j\ge2,\,j\ne i}\det\Gamma_j$, so $-b\,\ell(s,w)+\sum_i\ell(s,t_i)=0$.

Let $w=s$. Then
\[
  \ell(s,s)=\prod_i\det\Gamma_i,\qquad
  \ell(s,t_i)=\det(\Gamma_i\setminus t_i)\prod_{j\ne i}\det\Gamma_j ,
\]
so that $-b\,\ell(s,s)+\sum_i\ell(s,t_i)=-\det\Gamma$ by \cref{lem:det}\ref{lem:det:a}.
\end{proof}

\begin{proof}[Proof of \cref{lem:det}\ref{lem:det:c}]
The idea is that, by \eqref{eq:adjugate}, the numbers $\ell(s,t)$ are the entries of the
adjugate matrix of $\mathcal I_\Gamma$. The Desnanot--Jacobi identity for $\mathcal I_\Gamma$
then expresses $\det\Gamma\cdot\det\Gamma'$ through them.

Regard the numbers $b_t=-t^2$, for the components $t$ of $\Gamma$, as indeterminates. The
determinant of every curve contained in $\Gamma$ is then a polynomial in them. It is not the zero
polynomial if the curve is not empty, since the product of the $b_t$ of its components occurs in
it with coefficient $1$. The identity \eqref{eq:adjugate} is an identity of polynomials, because
its proof uses only \cref{lem:det}\ref{lem:det:a}, which is one. Over the field of rational
functions in the $b_t$, the matrix $\mathcal I_\Gamma$ is invertible, and \eqref{eq:adjugate}
states that $\ell(s,t)=\det\Gamma\cdot(\mathcal I_\Gamma^{-1})_{st}$. Let $s\ne t$, and let
$\Gamma^{st}$ be the curve $\Gamma$ without the components $s$ and $t$. By the formula for the
inverse of a block matrix, the block of $\mathcal I_\Gamma^{-1}$ at the rows and columns $s$, $t$
is the inverse of the Schur complement of $\mathcal I_{\Gamma^{st}}$ in $\mathcal I_\Gamma$. The
determinant of this Schur complement is $\det\Gamma/\det\Gamma^{st}$. Since $\ell$ is
symmetric, taking determinants gives
\begin{equation}\label{eq:desnanot-jacobi}
  \ell(s,s)\,\ell(t,t)-\ell(s,t)^2=\det\Gamma\cdot\det\Gamma^{st} ,
\end{equation}
which is the Desnanot--Jacobi identity for $\mathcal I_\Gamma$.

Let $s$, $t$, $\Gamma'$, $\Gamma_s$ and $\Gamma_t$ be as in \ref{lem:det:c}. The components
of $\Gamma'$ meet only each other, $s$ and $t$. The branches at $s$ are $\Gamma_t\cup\Gamma'$ and
the connected components of $\Gamma_s\setminus s$. Removing $s$ from $\Gamma$ leaves these
branches, so $\ell(s,s)=\det(\Gamma_t\cup\Gamma')\det(\Gamma_s\setminus s)$, and likewise
$\ell(t,t)=\det(\Gamma_s\cup\Gamma')\det(\Gamma_t\setminus t)$. The path from $s$ to $t$ consists
of $s$, $\Gamma'$ and $t$. Removing it leaves $\Gamma_s\setminus s$ and $\Gamma_t\setminus t$, so
$\ell(s,t)=\det(\Gamma_s\setminus s)\det(\Gamma_t\setminus t)$. The curve $\Gamma^{st}$ consists of
$\Gamma_s\setminus s$, $\Gamma_t\setminus t$ and $\Gamma'$, so $\det\Gamma^{st}=\ell(s,t)\det\Gamma'$.
Substituting into \eqref{eq:desnanot-jacobi} gives
\[
  \ell(s,t)\bigl(\det(\Gamma_t\cup\Gamma')\det(\Gamma_s\cup\Gamma')-\ell(s,t)
  -\det\Gamma\cdot\det\Gamma'\bigr)=0 .
\]
The polynomial $\ell(s,t)$ is not zero, so the second factor is the zero polynomial. Hence
\ref{lem:det:c} holds for all values of the $b_t$. For $\Gamma'$ empty, it is \ref{lem:det:b}.
\end{proof}

\begin{proposition}[{\cite[Proposition~1.2\,(b)]{Orevkov2001}}]\label{prop:O-det-ratio}
Let $f\colon\tX\to X$ be a proper analytic map of smooth complex surfaces, let
$Z=Z_1\cup\dots\cup Z_r$ be a compact curve on $X$, and let $\tilde Z=f^{-1}(Z)$. Suppose that
$\tilde Z_1$ is the only irreducible component of $f^{-1}(Z_1)$ that is not contracted to a point
by $f$. Let $Z'$ and $\tilde Z'$ be the closures of $Z\setminus Z_1$ and
$\tilde Z\setminus\tilde Z_1$, and let $n_{\tilde Z_1}$ be the ramification index of $f$ along
$\tilde Z_1$. Then
\[
  \frac{\det\tilde Z'}{\det\tilde Z}=\frac{n_{\tilde Z_1}}{\deg(f|_{\tilde Z_1})}\cdot
  \frac{\det Z'}{\det Z},
\]
and if one of the denominators is zero, so is the other.
\end{proposition}

\subsection{Blow-ups between compactifications of the domain}

Two compactifications of the domain are related by blow-ups at points outside $\Cd$. This
subsection proves this and the facts on such blow-ups that the other sections use.

\begin{lemma}\label{lem:identity}
Let $M$ and $M'$ be smooth projective surfaces that contain $\C^2$ as an open subset, and let
$\pi\colon M'\to M$ be a morphism whose restriction to $\C^2$ is the identity. Then
$\pi^{-1}(\C^2)=\C^2$, and $\pi$ is a composition of blow-ups at points of $M\setminus\C^2$ and
at points infinitely near to them. In particular, $M'\setminus\C^2=\pi^{-1}(M\setminus\C^2)$, and
if $M\setminus\C^2$ is a curve with simple normal crossings, so is $M'\setminus\C^2$.
\end{lemma}

\begin{proof}
The morphism $\pi$ is birational, so its fibers are connected
\cite[Chapter~III, Corollary~11.4]{Hartshorne1977}. Let $y\in\C^2\subset M$. As $\pi$ is the
identity on $\C^2\subset M'$, the fiber $\pi^{-1}(y)$ meets the open subset $\C^2$ of $M'$ in the
single point $y$. This point is open and closed in the fiber, so $\pi^{-1}(y)=\{y\}$. Hence
$\pi^{-1}(\C^2)=\C^2$. A birational morphism of smooth projective surfaces is a composition of
blow-ups of points \cite[Chapter~V, Corollary~5.4]{Hartshorne1977}, and no center lies over
$\C^2$. The total transform of a curve with simple normal crossings under the blow-up of one of
its points has simple normal crossings.
\end{proof}

\begin{proposition}[{\cite[Proclaim~1.3]{Orevkov2001}}]\label{prop:O-proclaim}
Let $M\to\PP^2$ be a composition of blow-ups at points of a line $\Gamma_0\subset\PP^2$ and at points
infinitely near to them, and let $\Gamma$ be the total transform of $\Gamma_0$. We write $\Gamma_0$ also for
its proper transform in $M$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:O-proclaim:a} The components of $\Gamma$ are rational curves, and
$\det\Gamma=-1$.
\item\label{prop:O-proclaim:b} The determinant of every branch of $\Gamma$ at $\Gamma_0$ is $1$.
\item\label{prop:O-proclaim:c} Let $t\ne\Gamma_0$ be a component of $\Gamma$. Among the branches of
$\Gamma$ at $t$ that do not contain $\Gamma_0$, at most one has determinant different from $1$.
\end{enumerate}
\end{proposition}

Orevkov states this for blow-ups of an arbitrary $(+1)$-pair and proves it by induction on the
number of blow-ups. In the situation of the proposition, $\Gamma$ is a curve as in
\cref{subsec:trees}.

\begin{lemma}\label{lem:centre}
Let $\pi\colon M''\to M$ be a birational morphism of smooth projective surfaces and $C\subset M''$
an irreducible curve.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:centre:a} If $\pi$ maps $C$ to a point $c$, then $\pi$ factors through the
blow-up of $c$.
\item\label{lem:centre:b} Blow up the image of $C$ in $M$ if it is a point, then the image of $C$
in the new surface if it is a point, and so on. This process stops after finitely many steps at a
surface $M'$ on which the image of $C$ is a curve, and $\pi$ factors as $M''\to M'\to M$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:centre:a} The inverse of $\pi$ is not a morphism near $c$, since $\pi$ maps the curve
$C$ to $c$. So $c$ is a fundamental point of $\pi^{-1}$, and $\pi$ factors through the blow-up of
$c$ \cite[Chapter~V, Proposition~5.3]{Hartshorne1977}. \ref{lem:centre:b} By
\ref{lem:centre:a}, $\pi$ factors through each surface of the process. The number of curves
contracted by $\pi$ is finite \cite[Chapter~V, Corollary~5.4]{Hartshorne1977}, and the morphism
from $M''$ to the next surface contracts one curve less.
\end{proof}

The image of $C$ in a surface dominated by $M''$ is the center of the valuation $\ord_C$ on that
surface. So the process of \ref{lem:centre:b} blows up the center of $\ord_C$ until it is a
curve.

\begin{lemma}\label{lem:domination}
Let $(\tX,X,f)$ be a compactification of $F$. Then $f=\hf\circ\pi$ for a morphism
$\pi\colon\tX\to\hX$ whose restriction to $\Cd$ is the identity. The morphism $\pi$ is a
composition of blow-ups at points of $\hL$ and at points infinitely near to them. It contracts
only components of $\tL$ on which $f$ is constant, and $\tL=\pi^{-1}(\hL)$.
\end{lemma}

\begin{proof}
By the paragraph after \cref{def:normalized}, $f=\hf\circ\pi$ for a morphism
$\pi\colon\tX\to\hX$. The restriction of $\pi$ to
$\Cd$ is the identity, and \cref{lem:identity} applies. A curve contracted by $\pi$ is
contracted by $f$.
\end{proof}

\begin{proposition}[{\cite[Proposition~2.2]{Orevkov2001}}]\label{prop:O-canonical}
Let $(\tX,X,f)$ be a compactification of $F$. The divisor of the $2$-form $dx_1\wedge dx_2$ on
$\tX$ is supported on $\tL$. Its order along a dicritical component $C$ is $n_C-1$, where
$n_C$ is the ramification index of $f$ along $C$. More generally, let $f$ ramify
with index $n_C$ along a component $C$ of $\tL$ and map it onto a curve $f(C)$ along which
$du\wedge dv$ has order $o$, where $(u,v)$ are affine coordinates of the range. Then $dx_1\wedge dx_2$ has order $n_C(o+1)-1$ along $C$.
\end{proposition}

\begin{proof}
The form $dx_1\wedge dx_2$ has neither zeros nor poles on $\Cd$. It is a constant multiple of
$f^*(du\wedge dv)$, because the Jacobian determinant of $F$ is a non-zero constant. Near a general
point $z$ of $C$, the map $f$ has the form $(\tilde\xi_z,\tilde\eta_z)\mapsto(\tilde\xi_z,\tilde\eta_z^{n_C})$ with
$C=\{\tilde\eta_z=0\}$, and \cref{lem:orders}\ref{lem:orders:c} applies. For a dicritical component,
$o=0$.
\end{proof}

Orevkov states the first two sentences for regular compactifications. The local computation does
not use that $\tX$ is obtained from a projective plane by blow-ups.

\begin{lemma}[A common blow-up]\label{lem:common}
Let $(\tX,X,f)$ be a compactification of $F$, and let $(x_1,x_2)$ be polynomial coordinates of the
domain.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:common:a} There are a compactification $(\tX',X,f')$ of $F$ that is regular with
respect to $(x_1,x_2)$ and a morphism $\pi\colon\tX'\to\tX$ with $f'=f\circ\pi$ that is a
composition of blow-ups at points of $\tL$ and at points infinitely near to them.
\item\label{lem:common:b} The boundary $\tL$ is a curve as in \cref{subsec:trees} \textup{(}a
tree of smooth rational curves\textup{)}, and $\det\tL=-1$.
\end{enumerate}
Let $\tX'$ and $\pi$ be as in \ref{lem:common:a}, with boundary $\tL'$ and
$\sigma'\colon\tX'\to\PPd$, and let $\tl$ be the proper transform of the line at infinity.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}, resume]
\item\label{lem:common:c} Let $C$ be a component of $\tL$. We write $C$ also for its proper
transform in $\tX'$. For a branch $\Psi$ of $\tL$ at $C$, the union of the proper transform of $\Psi$
and of the exceptional curves of $\pi$ over the points of $\Psi$ is a branch of $\tL'$ at $C$. We
call it the \emph{total transform} of $\Psi$. It has the same determinant as $\Psi$. The other branches of
$\tL'$ at $C$ consist of exceptional curves of $\pi$ over points of $C$ that lie on no branch of
$\tL$, and have determinant $1$.
\item\label{lem:common:d} The intersection matrix of a curve contained in $\tL'$ that does not
contain $\tl$ is negative definite. In particular, a connected curve contained in $\tL'$ that
does not contain $\tl$ has positive determinant.
\item\label{lem:common:e} The determinant of every branch of $\tL'$ at $\tl$ is $1$. If
$C\ne\tl$ is a component of $\tL'$, then among the branches of $\tL'$ at $C$ that do not contain
$\tl$, at most one has determinant different from $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The idea is that \ref{lem:common:a} removes the points of indeterminacy of the birational map
from $\tX$ to $\PPd$ by blow-ups. The other items follow because $\tL'$ is the boundary of a
regular compactification \textup{(}\cref{prop:O-proclaim}\textup{)}, and blow-ups preserve
determinants \textup{(}\cref{lem:det}\ref{lem:det:d}\textup{)} and the number of cycles of the
dual graph.

\ref{lem:common:a} The identity of $\Cd$ is a birational map from $\tX$ to the projective plane
$\PPd$ of the coordinates $(x_1,x_2)$. Its fundamental points lie on $\tL$. It becomes a
morphism $\sigma'\colon\tX'\to\PPd$ after finitely many blow-ups at fundamental points of the
successive maps \cite[Chapter~V, proof of Theorem~5.5]{Hartshorne1977}.
Indeed, the map is given by the linear system of the proper transforms of the lines of $\PPd$,
which has no fixed component and whose base points are the fundamental points. Two general
members $\mathcal C$, $\mathcal C'$ have no common component, so
$\mathcal C^2=\mathcal C\cdot\mathcal C'\ge0$. The blow-up of a base point at which $\mathcal C$
has multiplicity $\mu\ge1$ replaces $\mathcal C^2$ by $\mathcal C^2-\mu^2$. So the base points
disappear after finitely many blow-ups. The fundamental points lie on the total transforms of
$\tL$. Let $\pi\colon\tX'\to\tX$ be the composition of these blow-ups and $f'=f\circ\pi$. The
boundary $\tX'\setminus\Cd=\pi^{-1}(\tL)$ has simple normal crossings, so $(\tX',X,f')$ is a
compactification of $F$, and it is regular with respect to $(x_1,x_2)$.

\ref{lem:common:b} By \cref{lem:identity}, applied to $\sigma'$, the curve
$\tL'=\sigma'^{-1}(\tl)$ is obtained from the line $\tl$ by blow-ups at points of the successive
total transforms. So it is a tree of smooth rational curves, and $\det\tL'=-1$ by
\cref{prop:O-proclaim}\ref{prop:O-proclaim:a}. The curve $\tL'$ is obtained from the curve $\tL$,
which has simple normal crossings, by blow-ups at points of the successive total transforms. Such
a blow-up adds to the dual graph either a vertex joined to one vertex or a vertex that subdivides
an edge. It changes neither the number of connected components nor the number of independent
cycles of the dual graph \textup{(}in which two components that meet in several points are joined
by several edges\textup{)}. As the dual graph of $\tL'$ is a tree, so is that of $\tL$. The
components of $\tL$ are smooth, and they are rational because their proper transforms are
components of $\tL'$. Now, \cref{lem:det}\ref{lem:det:d} gives $\det\tL=\det\tL'=-1$.

\ref{lem:common:c} It suffices to consider one blow-up, at a point $y$ of $\tL$, with exceptional
curve $\mathcal E$. Suppose that $y$ lies on a branch $\Psi$ at $C$. Here, the point at which $\Psi$ is
attached to $C$ counts as a point of $\Psi$. Then $\mathcal E$ belongs to the branch of the new
boundary at $C$ that contains the proper transform of $\Psi$. This branch is the total transform of
the curve $\Psi$, and its determinant is $\det\Psi$ by \cref{lem:det}\ref{lem:det:d}, applied to $\Psi$.
The other branches at $C$ are not affected. If $y$ lies on $C$ and on no branch, then $\mathcal E$
is a new branch at $C$, of determinant $1$, and the other branches are not affected. If $y$ does
not lie on $C$, it lies on a branch.

\ref{lem:common:d} Such a curve consists of curves contracted by $\sigma'$, and the intersection
matrix of the curves contracted by a birational morphism of smooth projective surfaces is negative
definite \cite[Chapter~III, (2.1)]{BHPV}. \ref{lem:common:e} This is \cref{prop:O-proclaim}\ref{prop:O-proclaim:b},
\ref{prop:O-proclaim:c} for $\sigma'$.
\end{proof}
\section{The compactification of the range}\label{app:range}

This section proves \cref{prop:range} on the compactification $X$ of the range, and Orevkov's
relations between the determinants of its boundary \textup{(}\cref{lem:range-relations}\textup{)}.

\subsection{Toric modifications}\label{subsec:toric}

We write $(i,j)\wedge(i',j')=ij'-ji'$ as in \cite[\S1.4]{Orevkov2001}. A unimodular fan in the
cone spanned by $(1,0)$ and $(0,1)$ defines a toric modification with respect to local
coordinates $(\xi_y,\eta_y)$ at a point $y$ of a smooth surface. The divisor of a ray $(i,j)$ is
the curve along which $\xi_y$ and $\eta_y$ vanish to the orders $i$ and $j$
\cite[\S3.3]{Fulton1993}.

\begin{lemma}[A toric step]\label{lem:toric-step}
Let $(\xi_y,\eta_y)$ be local coordinates at a point $y$ of a smooth surface, and let
$\mathcal C$ be an irreducible germ of a curve at $y$ with a parametrization
\[
  \xi_y=\tau^{e},\qquad \eta_y=\sum_{i\ge h}c_i\tau^i,\qquad c_h\ne0 ,
\]
where $\tau$ is a local parameter of $\mathcal C$, $e\ge2$ and $e\nmid h$. Let
$\delta=\gcd(e,h)$ and $\mathbf w=(w_1,w_2)=(e/\delta,h/\delta)$. Then $w_1\ge2$. Starting from
the cone spanned by $(1,0)$ and $(0,1)$, subdivide repeatedly the cone that contains $\mathbf w$
in its interior by the sum of its two generators, until $\mathbf w$ is a ray. Let $\pi$ be the
corresponding toric modification with respect to $(\xi_y,\eta_y)$. It is a composition of
blow-ups at points over $y$. The divisors of $(1,0)$ and $(0,1)$ are the proper transforms of
$\{\xi_y=0\}$ and $\{\eta_y=0\}$, and the others are the exceptional curves of $\pi$. Let $E$ be
the divisor of $\mathbf w$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:toric-step:a} Each center of the blow-ups that compose $\pi$ lies on the proper
transform of $\mathcal C$. At this point, the union of the proper transform of $\mathcal C$ and of
the total transform of $\{\xi_y=0\}$ is not a divisor with normal crossings.
\item\label{lem:toric-step:b} The proper transform $\mathcal C'$ of $\mathcal C$ meets the total
transform of $\{\xi_y=0\}$ in a single point $y'$. This point lies on $E$ and on no other divisor
of a ray, and $(\mathcal C'\cdot E)_{y'}=\delta$.
\item\label{lem:toric-step:c} The exceptional curves between the proper transform of
$\{\xi_y=0\}$ and $E$ form a linear chain of determinant $w_2$, and those between $E$ and the
proper transform of $\{\eta_y=0\}$ form a linear chain of determinant $w_1$. The latter is not
empty.
\item\label{lem:toric-step:d} Suppose that $\delta\ge2$, and let $h'$ be the least $i$ with
$c_i\ne0$ and $\delta\nmid i$. Then $\delta\nmid(h'-h)$, and there are local coordinates
$(\xi_{y'},\eta_{y'})$ at $y'$ with $E=\{\xi_{y'}=0\}$ in which $\mathcal C'$ has a
parametrization
\[
  \xi_{y'}=\tau'^{\,\delta},\qquad \eta_{y'}=\sum_{i\ge h'-h}c_i'\tau'^{\,i},\qquad
  c'_{h'-h}\ne0 ,
\]
where $\tau'$ is a local parameter of $\mathcal C'$.
\end{enumerate}
\end{lemma}

\begin{proof}
The idea is to compute in the charts of the toric surfaces. In the chart of a cone spanned by
$\mathbf v$ and $\mathbf v'$, the orders of the two coordinates along $\mathcal C$ are the
coefficients of $\delta\mathbf w$ in the basis $\mathbf v,\mathbf v'$. So the proper transform
of $\mathcal C$ passes through the origin of the chart exactly when $\mathbf w$ lies in the
interior of the cone.

Along $\mathcal C$, the orders of $\xi_y$ and $\eta_y$ are $e$ and $h$, that is, the vector
$\delta\mathbf w$. A cone of a fan that occurs in the process is spanned by a basis
$\mathbf v,\mathbf v'$ of $\Z^2$ with $\mathbf v\wedge\mathbf v'=1$. The corresponding chart has
coordinates $(\zeta,\zeta')$, monomials in $\xi_y^{\pm1}$, $\eta_y^{\pm1}$ whose exponent vectors
form the dual basis. The divisors of $\mathbf v$ and $\mathbf v'$ are $\{\zeta=0\}$ and
$\{\zeta'=0\}$, and the subdivision of the cone by $\mathbf v+\mathbf v'$ is the blow-up of the
origin of the chart. The orders of $\zeta$ and $\zeta'$ along $\mathcal C$ are $\delta$ times the
coefficients of $\mathbf w$ in the basis $\mathbf v,\mathbf v'$. All rays lie in the
cone spanned by $(1,0)$ and $(0,1)$, so $(0,1)$ can only be the second generator $\mathbf v'$ of
a cone.

\ref{lem:toric-step:a} Let the cone spanned by $\mathbf v,\mathbf v'$ contain $\mathbf w$ in its
interior. Then both coefficients are positive, and the proper transform of $\mathcal C$ passes through the
origin of the chart, which is the center of the next blow-up. The total transform of
$\{\xi_y=0\}$ consists of the divisors of the rays other than $(0,1)$. If $\mathbf v'\ne(0,1)$,
the divisors of $\mathbf v$ and $\mathbf v'$ both belong to it, and the proper transform of
$\mathcal C$ passes through their intersection point. If $\mathbf v'=(0,1)$, then
$\mathbf v\wedge\mathbf v'=1$ shows that the first coordinate of $\mathbf v$ is $1$, hence the
coefficient of $\mathbf v$ is $w_1$. The proper transform of $\mathcal C$ then meets the divisor of $\mathbf v$ with
multiplicity $\delta w_1=e\ge2$ at the origin. In both cases, the union is not a divisor with
normal crossings there.

\ref{lem:toric-step:b} Choose integers $i_1,i_2$ with $i_1w_1+i_2w_2=1$, and put
$\zeta=\xi_y^{i_1}\eta_y^{i_2}$ and $\theta=\xi_y^{-w_2}\eta_y^{w_1}$. Their exponent vectors
form a basis of $\Z^2$, $\zeta$ vanishes to the order $1$ along $E$, and $\theta$ has order $0$
along $E$. Hence $(\zeta,\theta)$ are coordinates on a neighborhood of the set of the points of
$E$ that lie on no other divisor of a ray. There, $E=\{\zeta=0\}$, and $\theta$ takes its values
in $\C^*$. Write $\eta_y=\tau^hg(\tau)$ with $g(0)=c_h$. Since $-w_2e+w_1h=0$ and
$i_1e+i_2h=\delta$, along $\mathcal C$,
\[
  \theta=g(\tau)^{w_1},\qquad \zeta=\tau^{\delta}g(\tau)^{i_2} .
\]
Hence $\mathcal C'$ passes through the point $y'$ of $E$ with $\theta=c_h^{w_1}$, which lies on
no other divisor of a ray, and $(\mathcal C'\cdot E)_{y'}=\delta$. The total transform of
$\{\xi_y=0\}$ is the preimage of $\{\xi_y=0\}$. The germ $\mathcal C$ meets $\{\xi_y=0\}$ only
at $y$, and $y'$ is the only point of $\mathcal C'$ over $y$.

\ref{lem:toric-step:c} By \cite[Proposition~1.5\,(d)]{Orevkov2001}, the divisors of the rays
strictly between two rays $\mathbf v$, $\mathbf v'$ of the fan form a linear chain of determinant
$\mathbf v\wedge\mathbf v'$, and $(1,0)\wedge\mathbf w=w_2$, $\mathbf w\wedge(0,1)=w_1$. Two
neighboring rays have exterior product $1$. As $w_1\ge2$, the second chain is not empty.

\ref{lem:toric-step:d} As $\delta$ divides $e$ and $\tau\mapsto(\xi_y,\eta_y)$ is injective,
some $c_i$ with $\delta\nmid i$ is not zero. As $\delta$ divides $h$, it does
not divide $h'-h$. We have $g=g_0+\tau^{h'-h}g_1$, where $g_0$ is a polynomial in
$\tau^{\delta}$ with $g_0(0)=c_h$, and $g_1(0)=c_{h'}\ne0$. Therefore
\[
  \theta-c_h^{w_1}=\bigl(g_0^{w_1}-c_h^{w_1}\bigr)
  +w_1c_h^{w_1-1}c_{h'}\,\tau^{h'-h}+O(\tau^{h'-h+1}),
\]
and the first summand is a power series in $\tau^{\delta}$ without constant term. Let
$\tau'=\tau\,g(\tau)^{i_2/\delta}$ for a choice of the root, so that $\zeta=\tau'^{\,\delta}$.
It is a local parameter of $\mathcal C'$, and $\tau'=\tau_0+O(\tau^{h'-h+1})$ with the power
series $\tau_0=\tau\,g_0(\tau)^{i_2/\delta}$ in $\tau$. The series $\tau_0$ commutes with the
multiplication by the $\delta$-th roots of unity, and so does its inverse. Hence a power series
in $\tau^{\delta}$ is, up to $O(\tau'^{\,h'-h+1})$, a power series in $\tau'^{\,\delta}$, and
$\tau^{h'-h}=c_h^{-(h'-h)i_2/\delta}\tau'^{\,h'-h}+O(\tau'^{\,h'-h+1})$. Consequently
\[
  \theta-c_h^{w_1}=\chi(\tau'^{\,\delta})+c'\tau'^{\,h'-h}+O(\tau'^{\,h'-h+1})
\]
with a power series $\chi$ without constant term and $c'\ne0$. Let $\chi_0$ be the sum of the
terms of $\chi$ of degree less than $(h'-h)/\delta$. Then $\xi_{y'}=\zeta$ and
$\eta_{y'}=\theta-c_h^{w_1}-\chi_0(\zeta)$ are local coordinates at $y'$ with the required
properties.
\end{proof}

Toric surfaces with respect to a sublattice of $\Z^2$ are used in \cref{lem:toric}. Let
$\Xi\subset\Z^2$ be a sublattice of index $N'$. For $\mathbf u,\mathbf w\in\Xi$, we write
$\mathbf u\wedge_\Xi\mathbf w=(\mathbf u\wedge\mathbf w)/N'$, the exterior product with respect to
a basis of $\Xi$. It is an integer. A sequence of vectors of $\Xi$ that are primitive in $\Xi$ is
a fan that is \emph{unimodular with respect to $\Xi$} if $\mathbf r\wedge_\Xi\mathbf r'=1$ for any
two consecutive vectors $\mathbf r$, $\mathbf r'$. Its toric surface with respect to $\Xi$ is
smooth, and the divisors of consecutive rays meet transversally in one point.

\begin{definition}\label{def:minimal-subdivision}
Let $\mathbf u,\mathbf w\in\Xi$ be primitive in $\Xi$ with $\mathbf u\wedge\mathbf w>0$. A
\emph{unimodular subdivision} of the cone spanned by $\mathbf u$ and $\mathbf w$ is a fan
$\mathbf u=\mathbf r_0,\mathbf r_1,\dots,\mathbf r_{k+1}=\mathbf w$, unimodular with respect to $\Xi$,
whose vectors lie in the cone. Then $\mathbf r_i\wedge\mathbf r_j>0$ for $i<j$. The rays
$\mathbf r_1,\dots,\mathbf r_k$ are its \emph{inner rays}, and for an inner ray $\mathbf r_i$ we
put $b_i=\mathbf r_{i-1}\wedge_\Xi\mathbf r_{i+1}$. The subdivision is \emph{minimal} if $b_i\ge2$
for every inner ray.
\end{definition}

\begin{lemma}\label{lem:fans}
Let $\Xi\subset\Z^2$ be a sublattice, and let $\mathbf u,\mathbf w\in\Xi$ be primitive in $\Xi$
with $\mathbf u\wedge\mathbf w>0$.
\begin{enumerate}[label=\textup{(Fn\arabic*)}, ref=\textup{(Fn\arabic*)}]
\item\label{lem:fans:T1} The cone spanned by $\mathbf u$ and $\mathbf w$ has exactly one minimal
unimodular subdivision \textup{(}\cref{def:minimal-subdivision}\textup{)}. Every unimodular
subdivision of the cone is obtained from it by repeatedly adding the sum of two consecutive rays. On the toric surface, this operation is the blow-up of the
intersection point of the divisors of the two rays. Consequently, if a unimodular fan $\mathcal F'$
refines a unimodular fan $\mathcal F$, then the toric surface of $\mathcal F$ is obtained from that
of $\mathcal F'$ by successively contracting $(-1)$-curves, which are divisors of rays that do not
belong to $\mathcal F$.
\item\label{lem:fans:T2} If $\mathbf u\wedge_\Xi\mathbf w=1$, the minimal unimodular subdivision has
no ray in the interior of the cone.
\item\label{lem:fans:T3} In a unimodular fan, let $\mathbf r_-$, $\mathbf r$, $\mathbf r_+$ be
consecutive rays. Then $\mathbf r_-+\mathbf r_+=b\,\mathbf r$ with
$b=\mathbf r_-\wedge_\Xi\mathbf r_+$, and the divisor of $\mathbf r$ has self-intersection $-b$.
This holds also if the divisors of $\mathbf r_-$ and $\mathbf r_+$ are not compact.
\end{enumerate}
\end{lemma}

\begin{proof}
The idea is that the numbers $b_i$ of a unimodular subdivision form a chain $[b_1,\dots,b_k]$ of
determinant $\mathbf u\wedge_\Xi\mathbf w$. When all $b_i\ge2$, this chain is the continued
fraction of \cref{lem:det}\ref{lem:det:e}, which the cone determines. A ray with $b_i=1$ can be
removed.

\ref{lem:fans:T3} As $\mathbf r_-\wedge_\Xi\mathbf r=\mathbf r\wedge_\Xi\mathbf r_+=1$, we have
$(\mathbf r_-+\mathbf r_+)\wedge\mathbf r=0$. So $\mathbf r_-+\mathbf r_+$ is a rational multiple
$b\,\mathbf r$ of $\mathbf r$, and $b$ is an integer because $\mathbf r$ is primitive in $\Xi$.
Taking the exterior product with $\mathbf r_-$ gives $b=\mathbf r_-\wedge_\Xi\mathbf r_+$. The
self-intersection is \cite[Proposition~1.5\,(c)]{Orevkov2001}, applied to the lattice $\Xi$.

\emph{The chain of a unimodular subdivision.} Let
$\mathbf u=\mathbf r_0,\dots,\mathbf r_{k+1}=\mathbf w$ be a unimodular subdivision. Then
$\mathbf r_k\wedge_\Xi\mathbf w=1$ and $\mathbf r_{k+1}\wedge_\Xi\mathbf w=0$. Taking the exterior
product of the relation $\mathbf r_{i-1}=b_i\mathbf r_i-\mathbf r_{i+1}$ of \ref{lem:fans:T3}
with $\mathbf w$ gives
\[
  \mathbf r_{i-1}\wedge_\Xi\mathbf w=b_i\,(\mathbf r_i\wedge_\Xi\mathbf w)
  -\mathbf r_{i+1}\wedge_\Xi\mathbf w\qquad(1\le i\le k).
\]
By \cref{lem:det}\ref{lem:det:a} at the end vertex of the chain, the determinants
$\det[b_i,\dots,b_k]$ satisfy the same recursion, where the empty chain has determinant $1$ and the
value $0$ stands in place of $\mathbf r_{k+1}\wedge_\Xi\mathbf w$. Hence
$\mathbf r_{i-1}\wedge_\Xi\mathbf w=\det[b_i,\dots,b_k]$ for $1\le i\le k+1$. In particular,
$\mathbf u\wedge_\Xi\mathbf w=\det[b_1,\dots,b_k]$ and
$\mathbf r_1\wedge_\Xi\mathbf w=\det[b_2,\dots,b_k]$.

\emph{Uniqueness, and \ref{lem:fans:T2}.} Let the subdivision be minimal. If $k\ge1$, then
$\mathbf u\wedge_\Xi\mathbf w>\mathbf r_1\wedge_\Xi\mathbf w\ge1$ by \cref{lem:det}\ref{lem:det:e}.
So $k=0$ if $\mathbf u\wedge_\Xi\mathbf w=1$, which proves \ref{lem:fans:T2}. Let
$\mathbf u\wedge_\Xi\mathbf w\ge2$. The vectors $\mathbf r\in\Xi$ with
$\mathbf u\wedge_\Xi\mathbf r=1$ form a coset $\mathbf r^0+\Z\mathbf u$, and
$(\mathbf r^0+j\mathbf u)\wedge_\Xi\mathbf w=\mathbf r^0\wedge_\Xi\mathbf w+j\,(\mathbf u\wedge_\Xi\mathbf w)$
for $j\in\Z$. Hence $\mathbf r_1\wedge_\Xi\mathbf w$ is the integer between $1$ and
$\mathbf u\wedge_\Xi\mathbf w-1$ that is congruent to $\mathbf r^0\wedge_\Xi\mathbf w$ modulo
$\mathbf u\wedge_\Xi\mathbf w$, and it depends only on $\mathbf u$ and $\mathbf w$. By
\cref{lem:det}\ref{lem:det:e}, the pair
$(\det[b_1,\dots,b_k],\det[b_2,\dots,b_k])$ determines $k$ and $b_1,\dots,b_k$. The ray
$\mathbf r_1$ is determined by $\mathbf u\wedge_\Xi\mathbf r_1=1$ and by
$\mathbf r_1\wedge_\Xi\mathbf w$, and $\mathbf r_{i+1}=b_i\mathbf r_i-\mathbf r_{i-1}$. So there
is at most one minimal unimodular subdivision.

\emph{Existence of a unimodular subdivision.} We argue by induction on $\mathbf u\wedge_\Xi\mathbf w$.
If $\mathbf u\wedge_\Xi\mathbf w=1$, the fan $\mathbf u,\mathbf w$ is one. Let
$\mathbf u\wedge_\Xi\mathbf w\ge2$. By the description of the coset above, there is
$\mathbf r\in\Xi$ with $\mathbf u\wedge_\Xi\mathbf r=1$ and
$1\le\mathbf r\wedge_\Xi\mathbf w\le\mathbf u\wedge_\Xi\mathbf w$. Here,
$\mathbf r\wedge_\Xi\mathbf w\ne\mathbf u\wedge_\Xi\mathbf w$. Otherwise,
$(\mathbf r-\mathbf u)\wedge\mathbf w=0$, so $\mathbf r-\mathbf u$ is an integer multiple of
$\mathbf w$, as $\mathbf w$ is primitive in $\Xi$, and $1=\mathbf u\wedge_\Xi\mathbf r$ is the same
multiple of $\mathbf u\wedge_\Xi\mathbf w\ge2$, which is impossible. As a rational
combination of $\mathbf u$ and $\mathbf w$, the vector $\mathbf r$ has the coefficients
$(\mathbf r\wedge_\Xi\mathbf w)/(\mathbf u\wedge_\Xi\mathbf w)>0$ and
$1/(\mathbf u\wedge_\Xi\mathbf w)>0$. So $\mathbf r$ lies in the
interior of the cone, and it is primitive in $\Xi$ because $\mathbf u\wedge_\Xi\mathbf r=1$. By
induction, the cone spanned by $\mathbf r$ and $\mathbf w$ has a unimodular subdivision. Preceded by
$\mathbf u$, it is a unimodular subdivision of the cone spanned by $\mathbf u$ and $\mathbf w$.

\emph{Existence of the minimal one, and \ref{lem:fans:T1}.} Let
$\mathbf r_0,\dots,\mathbf r_{k+1}$ be a unimodular subdivision. For an inner ray, $b_i$ is an
integer, and $b_i>0$ because $\mathbf r_{i-1}\wedge\mathbf r_{i+1}>0$. If $b_i=1$, then
$\mathbf r_i=\mathbf r_{i-1}+\mathbf r_{i+1}$ by \ref{lem:fans:T3}, and the fan without
$\mathbf r_i$ is still a unimodular subdivision, because $\mathbf r_{i-1}\wedge_\Xi\mathbf r_{i+1}=1$.
Removing such rays one at a time, we arrive after finitely many steps at the minimal unimodular subdivision. Read backwards, this process
obtains the given subdivision from the minimal one by adding the sum of two consecutive rays at
each step. In a basis of $\Xi$, the toric surface with respect to $\Xi$ is that of a fan that is
unimodular with respect to $\Z^2$. As in the proof of \cref{lem:toric-step}, adding the sum
$\mathbf r+\mathbf r'$ of two consecutive rays is the blow-up of the origin of the chart of the cone
spanned by $\mathbf r$ and $\mathbf r'$, which is the intersection point of their divisors. Its
exceptional curve is the divisor of $\mathbf r+\mathbf r'$. For the last part of \ref{lem:fans:T1},
apply the first part to each cone of $\mathcal F$. So the toric surface of $\mathcal F'$ is
obtained from that of $\mathcal F$ by successive blow-ups, whose exceptional curves are the
divisors of the rays of $\mathcal F'$ that are not rays of $\mathcal F$. When these curves are
contracted in the reverse order of the blow-ups, each is a $(-1)$-curve at the moment of its
contraction.
\end{proof}

\subsection{The resolution of the branch curve at infinity}

In this subsection, $D$ has two characteristic pairs at infinity \textup{(}\cref{def:pairs}\textup{)},
and $X$ is the surface defined in \cref{subsec:range}.

\begin{lemma}\label{lem:first-stage}
Let $D$ have two characteristic pairs at infinity. The resolution of $D$ at infinity
\textup{(}\cref{subsec:range}\textup{)} consists of two toric modifications.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:first-stage:a} The first modification is toric with respect to $(\xi_\infty,\eta_\infty)$,
that is, it is a subdivision of the cone spanned by $(1,0)$ and $(0,1)$. It creates the vertex $L_1$ of
$L$, with primitive ray $(r'',r''-r')/\gcd(r',r'')$. The branch of $L$ at $L_1$ on the side of
$(0,1)$ ends with the exceptional curve $E_X$ of the first blow-up at $p_\infty$
\textup{(}ray $(1,1)$\textup{)}, and the branch on the side of $(1,0)$ ends with $l$. Both are
twigs of $L$ at $L_1$.
\item\label{lem:first-stage:b} The determinant of the twig that ends with $E_X$ is
$r''/\gcd(r',r'')$, and that of the twig that ends with $l$ is $r'/\gcd(r',r'')$. By
\cref{lem:second-stage}\ref{lem:second-stage:b}, $\gcd(r',r'')$ is the determinant $d_2$ of the
twig $\gtwo$ of $L$ at $L_2$. Hence
$\{r',r''\}=\{d_Rd_2,d_Dd_2\}$, where $d_R$ and $d_D$ denote the determinants of the two twigs.
\item\label{lem:first-stage:c} For every $c\in\C$, the closure of the line $\{v'=c\}$ meets $L$
in a single point. It is a point of $E_X$ that lies on no other component of $L$, and the
intersection is transversal. The closures of the lines $\{u'=c\}$ all pass through the point
$q_\infty$ of $l$ on the closure of $\{u'=0\}$, transversally to $l$ and with pairwise distinct
tangents, and meet $L$ in no other point. The point $q_\infty\ne p_\infty$ lies on no other
component of $L$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \eqref{eq:puiseux}, \cref{lem:toric-step} applies to the germ of $D$ at $p_\infty$ with
$(\xi_y,\eta_y)=(\xi_\infty,\eta_\infty)$, $e=r''$ and $h=r''-r'$.
Here, $0<h<e$, because $1\le r'<r''$
\textup{(}\cref{def:pairs} and \cref{subsec:range}\textup{)}. Further,
$\delta=\gcd(r',r'')$ and $\mathbf w=(r'',r''-r')/\delta$. The modification $\pi$ of that lemma
is toric with respect to $(\xi_\infty,\eta_\infty)$ and subdivides the cone spanned by $(1,0)$
\textup{(}the line $l$\textup{)} and $(0,1)$ \textup{(}the line $\{v'=0\}$\textup{)}. By
\cref{lem:toric-step}\ref{lem:toric-step:a}, each of its blow-ups is centered at a point at which
the union of $D$ and of the total transform of $l$ is not a divisor with normal crossings.
These blow-ups form the first modification. We write $X_1$ for the surface it gives. It creates $L_1$, the divisor of $\mathbf w$.
The first subdivision adds the ray $(1,1)$, whose divisor is $E_X$. As $0<w_2<w_1$ \textup{(}that is,
$0<h<e$\textup{)}, the vector $\mathbf w$ lies in the interior of the cone spanned by $(1,0)$ and
$(1,1)$, so all further rays lie in this cone. Hence the chain from $L_1$ toward $(0,1)$ ends with
$E_X$, and the chain from $L_1$ toward $(1,0)$, together with $l$, is a linear chain that ends
with $l$. By \cref{lem:toric-step}\ref{lem:toric-step:b}, the proper transform of $D$ meets
the total transform of $l$ in a single point $p_Q$, which lies on $L_1$ and on no other
component. The second modification (\cref{lem:second-stage}) consists of blow-ups at $p_Q$ and at points
infinitely near to it, so the two chains are twigs of $L$ at $L_1$.

By \cref{lem:toric-step}\ref{lem:toric-step:c}, the determinant of the twig on the side of
$(0,1)$ is $w_1=r''/\delta$. In the fan of $X_1$,
the twig on the side of $l$ consists of the divisors of the rays strictly between $(-1,-1)$, the
ray of the line $\{u'=0\}$, and $\mathbf w$. By \cite[Proposition~1.5\,(d)]{Orevkov2001}, its
determinant is $(-1,-1)\wedge\mathbf w=w_1-w_2=r'/\delta$. That $\delta=d_2$ is
\cref{lem:second-stage}\ref{lem:second-stage:b}.

The line $\{v'=c\}$ is $\{\eta_\infty=c\,\xi_\infty\}$. Its closure meets $l$ only at
$p_\infty$. After the first blow-up, its proper transform passes, transversally to $E_X$, through
the point of $E_X$ that corresponds to its tangent direction. This is not the point of $E_X$ on
the proper transform of $l=\{\xi_\infty=0\}$. All later rays of the first modification lie in the cone
spanned by $(1,0)$ and $(1,1)$, whose chart has its origin at the point $E_X\cap l$. So the later
centers of the first modification are the point $E_X\cap l$ and points infinitely near to it. The
centers of the second modification are the point of $L_1$ through which $D$ passes and points infinitely near to it. Hence the point
of $E_X$ on the line lies on no other component of $L$, and the line meets $L$ nowhere else. The
closures of the lines $\{u'=c\}$ do not pass through $p_\infty$. They all pass through
$q_\infty$, transversally to $l$ and with distinct tangents, and meet $l$ in no other point. As
$X\to\PPr$ is an isomorphism outside $p_\infty$, they meet $L$ only at $q_\infty$, which lies on
$l$ only.
\end{proof}

\begin{lemma}\label{lem:second-stage}
Let $D$ have two characteristic pairs at infinity, let $h_2$ be as in \cref{def:pairs}, and let $p_Q$ be the point of $L_1$ through which the proper
transform of $D$ passes on $X_1$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:second-stage:a} There are local coordinates $(\xi_Q,\eta_Q)$ at $p_Q$ with
$L_1=\{\xi_Q=0\}$ in which the proper transform of $D$ has a parametrization
\[
  \xi_Q=\tau^{\gcd(r',r'')},\qquad \eta_Q=\sum_{i\ge q}c_i'\tau^i,\qquad c_q'\ne0,\qquad
  q=h_2-(r''-r'),
\]
and $\gcd(r',r'',q)=1$.
\item\label{lem:second-stage:b} The surface $X$ is obtained from the surface of the first modification by
the toric modification of \cref{lem:toric-step} with respect to $(\xi_Q,\eta_Q)$, for the ray
$(\gcd(r',r''),q)$. This is the second modification. It creates the divisor $L_2$ of this ray, the linear
chain $\gQ$ between $L_1$ and $L_2$, and the linear chain $\gtwo$ between $L_2$ and the proper
transform of $\{\eta_Q=0\}$, which is a twig of $L$ at $L_2$. Their determinants are $d_Q=q$ and
$d_2=\gcd(r',r'')\ge2$.
\item\label{lem:second-stage:c} The curve $D$ meets $L$ in a single point $p$. It lies on
$L_2$ and on no other component of $L$, and $D$ is smooth at $p$ and transversal to $L_2$.
\item\label{lem:second-stage:d} The branch $\gQ\cup L_2\cup\gtwo$ of $L$ at $L_1$ is the
exceptional curve of the second modification. It can be contracted to the smooth point $p_Q$, and its
determinant is $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:second-stage:a} This is \cref{lem:toric-step}\ref{lem:toric-step:d} for the first modification,
with $\delta=\gcd(r',r'')\ge2$, $h=r''-r'$ and $h'=h_2$. As $\gcd(r',r'')$ divides $r''-r'$,
$\gcd(r',r'',q)=\gcd(r',r'',h_2)=1$.

\ref{lem:second-stage:b}, \ref{lem:second-stage:c} As $\gcd(r',r'')\ge2$ and
$\gcd(r',r'',q)=1$, $\gcd(r',r'')$ does not divide $q$. So \cref{lem:toric-step} applies at $p_Q$
with $e=\gcd(r',r'')$, $h=q$, $\delta=1$ and $\mathbf w=(\gcd(r',r''),q)$. By
\cref{lem:toric-step}\ref{lem:toric-step:b}, after this modification, the proper transform of
$D$ meets the total transform of $l$ in a single point $p$ of $L_2$, which lies on no other
component. The intersection number there is $1$, so the union of the two curves is a divisor with
normal crossings at $p$. By \cref{lem:toric-step}\ref{lem:toric-step:a}, applied to both modifications,
the center of each blow-up of the two modifications is a point at which this union is not a divisor with
normal crossings. A composition of blow-ups over
$p_\infty$ after which this union has normal crossings is not an isomorphism near such a point.
The point is then a fundamental point of the inverse, and the composition factors through its
blow-up \cite[Chapter~V, Proposition~5.3]{Hartshorne1977}. By induction, it factors through the
composition of the two modifications, which is therefore the shortest composition, that is, $X$. The chains and their
determinants are given by \cref{lem:toric-step}\ref{lem:toric-step:c}. The chain $\gtwo$ is
attached to $L_2$ at one of its ends, and the proper transform of $\{\eta_Q=0\}$ is not a
component of $L$, so $\gtwo$ is a twig.

\ref{lem:second-stage:d} The second modification is a composition of blow-ups at $p_Q$ and at points
infinitely near to it, and its exceptional curve is $\gQ\cup L_2\cup\gtwo$. The exceptional curve
of the blow-up of a point has determinant $1$, and further blow-ups at its points do not change
the determinant (\cref{lem:det}\ref{lem:det:d}).
\end{proof}

\begin{proof}[Proof of \cref{prop:range}]
Parts \ref{prop:range:a}, \ref{prop:range:b} and \ref{prop:range:c} are
\cref{lem:first-stage}\ref{lem:first-stage:a}, \ref{lem:first-stage:b} and
\cref{lem:second-stage}. In \ref{prop:range:b}, $\gcd(d_2,d_Q)=1$ because $d_2=\gcd(r',r'')$,
$d_Q=q$ and $\gcd(r',r'',q)=1$ by \cref{lem:second-stage}\ref{lem:second-stage:a}. The components
of $L$ other than $L_1$ and $L_2$ lie in the linear chains of \ref{prop:range:a} and
\ref{prop:range:b}, so each meets at most two others. The curve $L_2$ meets only the end of $\gQ$
(or $L_1$ if $\gQ$ is empty) and the end of $\gtwo$. The curve $L_1$ meets the two chains of
\ref{prop:range:a} and the branch $\gQ\cup L_2\cup\gtwo$, which are disjoint.
\end{proof}

The following relations are \cite[(8), (9)]{Orevkov2001}. They concern only the range, so they
hold for every branch curve $D$ as in \cref{subsec:range}.

\begin{lemma}\label{lem:range-relations}
Let $D$ have two characteristic pairs at infinity. The determinants of the branches of $L$ at
$L_1$ and $L_2$ satisfy
\begin{gather*}
  \gcd(d_D,d_R)=\gcd(d_2,d_2')=1 , \tag{Or8}\label{eq:O8}\\
  -d_Q=d_2'-d_Rd_Dd_2 . \tag{Or9}\label{eq:O9}
\end{gather*}
\end{lemma}

The equality $\gcd(d_D,d_R)=1$ in \eqref{eq:O8} repeats \eqref{eq:coprime}, so
that \cref{lem:range-relations} lists Orevkov's relation (8) in full.

\begin{proof}[Proof of \cref{lem:range-relations}]
\eqref{eq:O9} By \cref{prop:O-proclaim}\ref{prop:O-proclaim:a}, applied to $X\to\PPr$ and the
line $l$, $\det L=-1$. Apply \cref{lem:det}\ref{lem:det:c} to the vertices $L_1$ and
$L_2$, across the chain $\gQ$ of determinant $d_Q$. The determinants of the branches at $L_1$ are
$1$ (toward $L_2$), $d_R$ and $d_D$. Those at $L_2$ are $d_2'$ (toward $L_1$) and $d_2$. Hence
$-d_Q=1\cdot d_2'-(d_Rd_D)\cdot d_2$.

\eqref{eq:O8} The equality $\gcd(d_D,d_R)=1$ is in \eqref{eq:coprime}. By \eqref{eq:O9},
$d_2'\equiv-d_Q\pmod{d_2}$, so $\gcd(d_2,d_2')=\gcd(d_2,d_Q)=1$ by \eqref{eq:coprime}.
\end{proof}

\begin{remark}[Orevkov's definition]\label{rem:pairs}
A \emph{splice diagram} in the sense of \cite[\S1.1]{Orevkov2001} replaces the linear chains of
a dual graph by single edges and records, at each end of an edge, the determinant of the branch
in the direction of the edge. It is a variant of the splice diagrams of Eisenbud and Neumann
\cite{EisenbudNeumann1985}. In \cite[\S2.4]{Orevkov2001}, that $D$ has two characteristic pairs
at infinity means the following form of the splice diagram near $L$ after the resolution of the singularity of $D$ at
infinity. It consists of two vertices of valency $3$ joined by an edge. The first has two further
edges that end in vertices of valency $1$, and the second has one such edge and an arrow for $D$. By
\cref{lem:first-stage,lem:second-stage}, this holds if $D$ has two characteristic pairs at infinity in the sense of \cref{def:pairs}. In the dual graph of
$L\cup D$, the vertices of valency at least $3$ are $L_1$ (with the twigs $\gR$, $\gD$ and the
branch containing $L_2$) and $L_2$ (with the chain $\gQ$ or $L_1$ itself, the twig $\gtwo$, and
$D$).

Conversely, suppose that $D$ does not have two characteristic pairs at infinity. If it has none,
then $r'=0$, no blow-up is needed and $L=l$. In the other cases, every center of the steps below is a point at which the union of
$D$ and of the total transform of $l$ is not a divisor with normal crossings. So, as in the proof of
\cref{lem:second-stage}\ref{lem:second-stage:b}, $X$ is obtained from the surface of the last step
by blow-ups at points of the total transform of $l$. It is that surface if the union already has normal
crossings there. If $D$ has one characteristic pair, then $r'\ge1$ and $\gcd(r',r'')=1$, and
\cref{lem:toric-step} applies to the
germ of $D$ at $p_\infty$, as it does in the proof of \cref{lem:first-stage}. By
\cref{lem:toric-step}\ref{lem:toric-step:b}, the union has normal crossings after this step. So
this surface is $X$, and $L_1$ is the only vertex of valency at least $3$.

If $D$ has at least three characteristic pairs, then $\gcd(r',r'')\ge2$ and
$\gcd(r',r'',h_2)\ge2$. The first step, $p_Q$, the coordinates
$(\xi_Q,\eta_Q)$ and the curve $\{\eta_Q=0\}$ are as in \cref{lem:first-stage} and in the proof
of \cref{lem:second-stage}\ref{lem:second-stage:a}, which use only $\gcd(r',r'')\ge2$. Then
\cref{lem:toric-step} applies at $p_Q$ with $e=\gcd(r',r'')$ and $h=h_2-(r''-r')$. It creates a
divisor $L_2$ and a non-empty chain between $L_2$ and the proper transform of $\{\eta_Q=0\}$. The
proper transform of $D$ meets $L_2$ with multiplicity $\gcd(r',r'',h_2)$ at a point of no
other component. By \cref{lem:toric-step}\ref{lem:toric-step:d}, the lemma applies once more at
this point and creates a third divisor $L_3$ with a non-empty chain of its own. After these three
steps, each of $L_1$, $L_2$ and $L_3$ meets the other components of the union of the total
transform of $l$ and $D$ in at least three points. A blow-up at a point of the total transform of
$l$ does not lower the number
of points of a component $E$ that lie on other components. Indeed, if the center is one of these
points, then the proper transform of $E$ meets the new exceptional curve in one point over it, and
the other points do not change. On $X$, the union is a divisor with normal crossings whose dual
graph is a tree, so this number is the valency of $E$.
Hence $D$ has two characteristic pairs at infinity if and only if the diagram has the shape
required in \cite[\S2.4]{Orevkov2001}, with the surface $X$ of \cref{subsec:range} as ``the
resolution of the singularity of $D$ at infinity''. In particular, this condition does not
depend on the choice of the coordinates $(u',v')$.
\end{remark}

\subsection{The orders of the \texorpdfstring{$2$}{2}-form}

Let $E$ be a component of $L$, or of the boundary $X'\setminus\Cr$ of a surface $X'$ obtained from $X$ by
blowing up points of $L$. We write $o_X(E)$, respectively $o_{X'}(E)$, for the order of the
$2$-form $du'\wedge dv'$ along $E$, that is, its coefficient in the divisor of $du'\wedge dv'$. As
$du\wedge dv=\pm\,du'\wedge dv'$, these are also the orders of $du\wedge dv$. The number $\kappa$ is defined in
\cref{subsec:range}.

\begin{lemma}\label{lem:orders}
Let $D$ have two characteristic pairs at infinity, and let $X$ be the surface of \cref{subsec:range}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:orders:a} Let $E$ be the divisor of the ray $(i,j)$ of a toric modification with
respect to the coordinates $(\xi_\infty,\eta_\infty)$ at $p_\infty$ \textup{(}so that
$\xi_\infty$ and $\eta_\infty$ have the orders $i$ and $j$ along $E$\textup{)}. Then the order of
$du'\wedge dv'$ along $E$ is $j-2i-1$. In particular, $o_X(L_1)+1=-(d_R+d_D)$. Among $l$ and the
components of $L$ created in the first modification, only $l$ \textup{(}ray $(1,0)$\textup{)} has
$o_X=-3$ and only $E_X$ \textup{(}ray $(1,1)$\textup{)} has $o_X=-2$.
\item\label{lem:orders:b} Let $E$ be the divisor of the ray $(i',j')$ of a toric modification with
respect to the coordinates $(\xi_Q,\eta_Q)$ at $p_Q$ of
\cref{lem:second-stage}\ref{lem:second-stage:a}. Then the order of $du'\wedge dv'$ along $E$ is
$-i'(d_R+d_D)+j'-1$. In particular, $o_X(L_2)+1=\kappa$.
\item\label{lem:orders:c} Let $\varphi$ be a holomorphic map between smooth surfaces that has the
form $(\xi'_y,\eta'_y)\mapsto(\xi_{\varphi(y)},\eta_{\varphi(y)})=(\xi'_y,{\eta'_y}^{n_C})$ in
local coordinates $(\xi'_y,\eta'_y)$ at a point $y$ and $(\xi_{\varphi(y)},\eta_{\varphi(y)})$ at
$\varphi(y)$, where $C=\{\eta'_y=0\}$. Let $\omega$ be a meromorphic $2$-form on the target whose
order along $\{\eta_{\varphi(y)}=0\}$ is $o$. Then the order of $\varphi^*\omega$ along $C$ is
$n_C(o+1)-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
In \ref{lem:orders:a} and \ref{lem:orders:b}, we write $du'\wedge dv'$ in coordinates in which
the modification is toric. For such coordinates $(\xi_y,\eta_y)$, the form
$d\xi_y\wedge d\eta_y/(\xi_y\eta_y)$ has order $-1$ along the divisor of every ray. Item \ref{lem:orders:c} is a computation in local
coordinates.

\ref{lem:orders:a} From $u'=1/\xi_\infty$ and $v'=\eta_\infty/\xi_\infty$, we get
$du'\wedge dv'=-\xi_\infty^{-3}\,d\xi_\infty\wedge d\eta_\infty$. By the first paragraph,
$d\xi_\infty\wedge d\eta_\infty$ has order $i+j-1$ along $E$, so $du'\wedge dv'$ has order
$-3i+i+j-1$. For $L_1$, with the ray $(r'',r''-r')/d_2$, this is
$-(r''+r')/d_2-1=-(d_R+d_D)-1$. The line $l$ has the ray $(1,0)$, and a ray $(i,j)$ of the fan of $X_1$
lies in the cone spanned by $(1,0)$ and $(1,1)$, that is, $0\le j\le i$. Then $j-2i-1=-3$
only for $(1,0)$, and $j-2i-1=-2$ only for $(1,1)$.

\ref{lem:orders:b} Near $p_Q$, the form $du'\wedge dv'$ is the product of
$\xi_Q^{o_X(L_1)}\,d\xi_Q\wedge d\eta_Q$ and of a function without zeros, where $o_X(L_1)$ is
computed on $X_1$. As in \ref{lem:orders:a}, its order along $E$ is
$i'o_X(L_1)+i'+j'-1=-i'(d_R+d_D)+j'-1$. For $L_2$, with the ray $(d_2,d_Q)$, this is
$\kappa-1$.

\ref{lem:orders:c} Write $\omega=\eta_{\varphi(y)}^{\,o}\omega_0$ with a $2$-form $\omega_0$ that has
neither a zero nor a pole along $\{\eta_{\varphi(y)}=0\}$. As
$\varphi^*(d\xi_{\varphi(y)}\wedge d\eta_{\varphi(y)})=n_C\,{\eta'_y}^{n_C-1}\,d\xi'_y\wedge
d\eta'_y$, the form $\varphi^*\omega_0$ has order $n_C-1$ along $C$, and
$\varphi^*\omega$ has order $n_Co+n_C-1$.
\end{proof}
\section{The minimal compactification and the shape of the boundary}\label{sec:shape}

The boundary of the minimal compactification has one shape for all Orevkov maps
\textup{(}\cref{prop:shape}, the full form of \cref{thm:shape}\ref{thm:shape:a}\textup{)}.

\begin{lemma}\label{lem:a-positive}
Let $(\tX,X,f)$ be a compactification of $F$ that satisfies \ref{ass:F1}. Then the determinant
$d_H$ of the chain $H$ is positive.
\end{lemma}

\begin{proof}
If $H$ is empty, then $d_H=1$, the determinant of the empty chain. Otherwise, take a regular
compactification that dominates $\tX$ \textup{(}\cref{lem:common}\ref{lem:common:a}\textup{)}.
The total transform of $H$ there is a connected curve, and it does not contain the proper
transform of the line at infinity, which the extension of $F$ maps into $L$. Its determinant is $d_H$
\textup{(}\cref{lem:det}\ref{lem:det:d}\textup{)}, and it is positive by
\cref{lem:common}\ref{lem:common:d}.
\end{proof}

\subsection{The boundary beyond the dicritical component}

This subsection proves \cref{prop:F1}. Its arguments do not use the condition on the Jacobian
determinant. Here, $P$ and $Q$ may be any non-constant polynomials.

Let $(x_1,x_2)$ be polynomial coordinates of the domain, with line at infinity $\tl$. Let $S$ be a
surface obtained from the projective plane of these coordinates by blow-ups at points of $\tl$ and
at points infinitely near to them. Its boundary $\partial S=S\setminus\Cd$ is a tree of smooth
rational curves with simple normal crossings, and it contains the proper transform of $\tl$, which
is again denoted $\tl$.
For $G=P$ or $G=Q$, let $S_G$ be the support of the polar divisor of the rational function $G$ on
$S$. It is a union of components of $\partial S$, and the points at which $G$ is not a morphism
to $\PP^1$ lie on it. Let
\[
  S_{PQ}=S_P\cup S_Q ,
\]
and let $S_{FC}$ be the union of the components of $\partial S$ that are not contained in
$S_{PQ}$. Suppose that $F$ extends to a morphism $f\colon S\to X$. Then $(S,X,f)$ is a
compactification of $F$ that is regular with respect to $(x_1,x_2)$. At each point of $L$, one of
the functions $u$, $v$ takes the value $\infty$.
Indeed, by \cref{lem:first-stage}\ref{lem:first-stage:c}, the closures of the level curves of
$u'$ meet $L$ only at $q_\infty$, and those of $v'$ only at points of $E_X$, a curve that does not contain $q_\infty$.
So $u'=\infty$ on $L\setminus\{q_\infty\}$ and $v'=\infty$ at $q_\infty$. Hence a component of $\partial S$ is mapped into $L$
if and only if $P$ or $Q$ has a pole along it. As $f^{-1}(L)$ is the support of a divisor, it has
no isolated point. Hence $S_{PQ}=f^{-1}(L)$, and $S_{FC}$ is the curve $\tL_{FC}$ of this
compactification.

\begin{lemma}\label{lem:poles}
For every surface $S$ as above, $S_P$ and $S_Q$ are connected and contain $\tl$. Hence $S_{PQ}$
is connected.
\end{lemma}

\begin{proof}
The polynomial $P$ has a pole along $\tl$, so $\tl\subset S_P$. Suppose first that $P$ is a
morphism from $S$ to $\PP^1$, and let $S\to C\to\PP^1$ be its Stein factorization
\cite[Chapter~III, Corollary~11.5]{Hartshorne1977}. Here, $C$ is a
smooth rational curve, the fibers of $S\to C$ are connected, and $C\to\PP^1$ is finite.
The image of $\Cd$ lies in the complement of the preimage of $\infty$ in $C$. If this preimage contained two
points, the map $\Cd\to C$ would take its values in the complement of two points in $C$, which is isomorphic to
$\C^*$. As a polynomial without zeros on $\Cd$ is constant, the map $\Cd\to C$ would then be
constant, a contradiction. So the preimage of $\infty$ in $C$ is one point, and $S_P=P^{-1}(\infty)$ is
one fiber of $S\to C$, so it is connected. In general, let $S''\to S$ be a composition of blow-ups
at points of the boundary after which $P$ is a morphism \cite[Chapter~V, \S5]{Hartshorne1977}. Then $S''_P$ is connected, and its
image in $S$ is the union of $S_P$ and of finitely many points. This image is connected and
$S_P$ is a non-empty closed set, so the finitely many points lie on $S_P$, and $S_P$ is
connected. The same holds for $Q$.
\end{proof}

\begin{lemma}\label{lem:FC}
Let $S$ be as above, and let $K$ be a connected component of $S_{FC}$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:FC:a} $K$ meets $S_{PQ}$ in exactly one point $z_K$, and exactly one component
$C_K$ of $K$ passes through $z_K$. The polynomials $P$ and $Q$ are constant on each of the other
components of $K$.
\item\label{lem:FC:b} If $P$ and $Q$ are morphisms from $S$ to $\PP^1$, then $P$ and $Q$ are not
both constant on $C_K$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:FC:a} The boundary $\partial S$ is a tree, and $S_{PQ}$ is a connected subtree
\textup{(}\cref{lem:poles}\textup{)}. Hence each connected component of the rest is joined to
$S_{PQ}$ by exactly one edge of the dual graph. This gives $z_K$ and $C_K$. A component of $K$
other than $C_K$ does not meet $S_{PQ}$, so $P$ and $Q$ are regular functions on it, hence
constant. \ref{lem:FC:b} The point $z_K$ lies on $S_P$ or on $S_Q$, so $P$ or $Q$ takes the
value $\infty$ there, whereas both are finite on $C_K\setminus\{z_K\}$.
\end{proof}

\begin{lemma}\label{lem:chain}
Let $S$ be obtained from the projective plane by a sequence of blow-ups, each centered at a point
where $P$ or $Q$ is not a morphism to $\PP^1$. Suppose that $P$ and $Q$ are morphisms from $S$ to
$\PP^1$. Then every connected component $K$ of $S_{FC}$ is a linear chain,
and $C_K$ is one of its ends.
\end{lemma}

\begin{proof}
We follow the blow-ups one by one. The invariant of the induction is that the part of $K$ created
so far is a linear chain, and that exactly one other component of the boundary meets it, at one
end. Neither $P$ nor $Q$ has a pole along $K$, and one of them has a pole along this component.
So a center on the chain can only be the point where this end meets that component.

Let $\PPd=S^0\leftarrow S^1\leftarrow\dots\leftarrow S^r=S$ be the sequence of blow-ups. For
$0\le i\le r$, let $K_P(i)$ be the union of the components of $\partial S^i$ along which $P$ has no
pole, and $K_Q(i)$ the same for $Q$. Whether $P$ has a pole along a component does not change
under later blow-ups.

\emph{The curve $K$ is a connected component of $K_P(r)$ or of $K_Q(r)$.} Let $\Psi_P$ and $\Psi_Q$ be the
connected components of $K_P(r)$ and of $K_Q(r)$ that contain $K$. Each of them is a connected
component of what remains of the tree $\partial S$ after removing a connected subtree
\textup{(}\cref{lem:poles}\textup{)}, hence a subtree that is joined to its complement by a
single edge. If two such subtrees meet, one contains the other or their union is the whole tree.
The latter is excluded, because $\tl$ belongs to neither. If $\Psi_P\subset \Psi_Q$, then $\Psi_P$ is a
connected subset of $S_{FC}$ that contains $K$, so $\Psi_P=K$. Otherwise, $\Psi_Q=K$. We assume
$K=\Psi_P$. By symmetry, the other case is the same. Along the components of $K$,
neither $P$ nor $Q$ has a pole.

\emph{Induction on $i$.} Let $t_0$ be the component of $K$ that is created first, on $S^{i_0}$.
For $i\ge i_0$, let $K(i)$ be the connected component of $K_P(i)$ that contains $t_0$. Thus
$K(r)=K$. If the center of a blow-up is the intersection point of two components along which $P$
has no pole, then $P$ is regular near the center and has no pole along the exceptional curve.
Hence the proper transforms of the components of $K(i)$ belong to $K(i+1)$, and finally to $K$.
In particular, $Q$ has no pole along the components of $K(i)$.
We show by induction on $i$ the following statement.
\begin{quote}
\textup{Claim $(i)$.} The curve $K(i)$ is a linear chain $t_1,\dots,t_k$. Exactly one component $C$ of
$\partial S^i$ outside $K(i)$ meets $K(i)$, it meets only $t_k$, and $P$ has a pole along $C$.
\end{quote}
Let $i=i_0$. One or two components of the boundary pass through the center of the blow-up that
creates $t_0$. If $P$ had no pole along one of them, this component would
belong to $K(i_0)$, so its proper transform would be a component of $K$ created before $t_0$.
Hence $P$ has a pole along each component through this center, and $K(i_0)=t_0$. Suppose that two
components $C_1$, $C_2$ pass through it. A blow-up adds to the dual graph a vertex on an edge or
a vertex joined to one vertex. Hence, in the dual graph of $\partial S$, the path from $C_1$ to $C_2$
passes through $t_0$. But $S_P$ is connected and contains $C_1$ and $C_2$, so there is a path
from $C_1$ to $C_2$ inside $S_P$, which does not pass through $t_0$. This contradicts the
uniqueness of paths in a tree. So exactly one component $C$ passes through the center, and
Claim $(i_0)$ holds.

Let Claim $(i)$ hold, and consider the center of the next blow-up. If
it does not lie on $K(i)$, then $K(i+1)$ is the proper transform of $K(i)$, the exceptional
curve does not meet it, and the only component outside that meets it is the proper transform of
$C$. So Claim $(i+1)$ holds. Let the center lie on a component $t$ of $K(i)$.
The center is a point where $P$ or $Q$ is not a morphism, so it lies on $S^i_P$ or on
$S^i_Q$. Neither $P$ nor $Q$ has a pole along $t$, so the center is the intersection point of $t$ with
another component $C'$ along which $P$ or $Q$ has a pole. Then $C'$ does not belong to $K(i)$,
and by Claim $(i)$ we have $C'=C$, $t=t_k$, and the center is $t_k\cap C$. The exceptional curve $C_*$
lies between $t_k$ and $C$. If $P$ has a pole along $C_*$, then $K(i+1)$ is the proper transform of
$K(i)$, and $C_*$ takes the place of $C$. If not, then $K(i+1)$ is the chain $t_1,\dots,t_k,C_*$,
and $C$ meets only $C_*$. In both cases, Claim $(i+1)$ holds.

For $i=r$, we obtain that $K$ is a linear chain $t_1,\dots,t_k$ and that the only component of
$\partial S$ outside $K$ that meets $K$ meets $t_k$. Hence $C_K=t_k$.
\end{proof}

\begin{proposition}[{\cite[Lemma~2.1]{Orevkov1986}}]\label{prop:F1}
Suppose that $D$ has one place at infinity and two characteristic pairs there, and that $F$ has
exactly one dicritical component. Then, for every choice of polynomial coordinates $(x_1,x_2)$
of the domain, there is a compactification $(\tX,X,f)$ of $F$ that is regular with respect to
$(x_1,x_2)$ and satisfies \ref{ass:F1}.
\end{proposition}

\begin{proof}
Let $S$ be obtained from the projective plane of $(x_1,x_2)$ by blowing up points where $P$ or
$Q$ is not a morphism to $\PP^1$, until both are morphisms. By
\cref{lem:FC}\ref{lem:FC:a},\,\ref{lem:FC:b}, each connected component $K$ of $S_{FC}$ contains
exactly one component on which $P$ and $Q$ are not both constant, the curve $C_K$. The rational map from $S$
to $X$ is a morphism outside $S_{PQ}$, where $P$ and $Q$ are finite. Let $\tX\to S$ be a
composition of blow-ups at points of $S_{PQ}$ and at points infinitely near to them such that
$F$ extends to a morphism $f\colon\tX\to X$. On an exceptional curve over a point of $S_{PQ}$,
the function $P$ or the function $Q$ is identically $\infty$, because it is a morphism from $S$ to $\PP^1$
and takes the value $\infty$ at that point. Hence the new components belong to
$\tL_\infty=f^{-1}(L)$, and $\tL_{FC}$ is the proper transform of $S_{FC}$. So the components
of $\tL_{FC}$ on which $f$ is not constant are the curves $C_K$. By assumption, there is exactly
one, $\tD$. Hence $S_{FC}$ is connected, and by \cref{lem:chain} it is a linear chain with end
$\tD$. Its other components form a connected curve $H$, on each component of which $P$ and $Q$ are
constant. Hence $f$ maps $H$ to one point, which lies in $\Cr$. The chain $\tL_{FC}$ is isomorphic
to $S_{FC}$. Indeed, the only point of $S_{FC}$ on $S_{PQ}$ is the point $z_K$ of $\tD$, and if it is
blown up, the proper transform of $\tD$ meets the exceptional curve over it in one point. So
$\tD$ meets $\tL_\infty$ in exactly one point. The boundary of $\tX$ has simple normal
crossings by \cref{lem:identity}, applied to the morphism from $\tX$ to the projective plane of $(x_1,x_2)$. This
is \ref{ass:F1}.
\end{proof}

\subsection{Coverings along toric chains}

A finite covering of a neighborhood of a toric chain, unramified outside the boundary, is again
toric, with respect to a sublattice of $\Z^2$.

\begin{lemma}\label{lem:toric}
Let $\mathcal F=(\mathbf v_0,\dots,\mathbf v_{r+1})$, $r\ge0$, be a fan that is unimodular with respect to $\Z^2$
\textup{(}\cref{subsec:toric}\textup{)}, $X_{\mathcal F}$
its toric surface and $E_0,\dots,E_{r+1}$ the divisors of its rays. The curves $E_1,\dots,E_r$ form a compact
linear chain of determinant $\mathbf v_0\wedge\mathbf v_{r+1}$
\cite[Proposition~1.5]{Orevkov2001}. Let $V$ be a neighborhood of $E_1\cup\dots\cup E_r$ and of
the points $E_0\cap E_1$, $E_r\cap E_{r+1}$ \textup{(}of the point $E_0\cap E_1$ if
$r=0$\textup{)} that is invariant under the action of the compact torus and meets $E_0$ and
$E_{r+1}$ in connected sets. Suppose that the
inclusion of $V^\circ=V\setminus(E_0\cup\dots\cup E_{r+1})$ into the torus $(\C^*)^2$ induces an
isomorphism of fundamental groups. Let $W$ be a connected normal surface and
$\varphi\colon W\to V$ a finite morphism of degree $N'$, unramified outside
$E_0\cup\dots\cup E_{r+1}$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:toric:a} $W$ is an open subset of the toric surface of the same cones with
respect to a sublattice $\Xi\subset\Z^2$ of index $N'$. Over each $E_i$, there is exactly one
curve $\tilde E_i$ of $W$. The ramification index $n_{\tilde E_i}$ of $\varphi$ along $\tilde E_i$ is
the positive integer for which $n_{\tilde E_i}\mathbf v_i$ generates $\Z\mathbf v_i\cap\Xi$,
and $\tilde E_i\to E_i$ has degree $N'/n_{\tilde E_i}$.
\item\label{lem:toric:d} The singular points of $W$ lie over the points $E_i\cap E_{i+1}$. The
minimal resolution of the singularities of $W$ is an open subset of the toric surface, with
respect to $\Xi$, of the fan obtained by subdividing each cone of $\mathcal F$ minimally with
respect to $\Xi$. In it, the proper transforms of $\tilde E_0,\dots,\tilde E_{r+1}$ are smooth, the
part between $\tilde E_0$ and $\tilde E_{r+1}$ is a linear chain, and the union of $\tilde E_0$,
of this chain and of $\tilde E_{r+1}$ has simple normal crossings.
\item\label{lem:toric:b} Consider a resolution of the singularities of $W$ in which the union of
the curves over $E_1\cup\dots\cup E_r$ and over the points $E_0\cap E_1$ and $E_r\cap E_{r+1}$ is a
linear chain. This chain has determinant
$n_{\tilde E_0}n_{\tilde E_{r+1}}(\mathbf v_0\wedge\mathbf v_{r+1})/N'$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:toric:a} By the assumption on $V$, the restriction of $\varphi$ over $V^\circ$ is the
restriction of the covering of tori that corresponds to a sublattice $\Xi$ of index $N'$
\textup{(}compare \cite[Chapter~III, \S5]{BHPV}\textup{)}. The
toric surface with the lattice $\Xi$ is a normal surface, finite over $X_{\mathcal F}$, which
extends this covering. By the uniqueness of a normal finite covering that extends a
covering of the complement of a curve \cite[Expos\'e~XII, Th\'eor\`eme~5.4]{SGA1}, $W$ is an open
subset of it. The
rest of \ref{lem:toric:a} is a lattice computation
\textup{(}compare \cite[Proposition~1.6\,(a),\,(b)]{Orevkov2001}\textup{)}. The curve over
$E_i$ is the divisor of the ray of $\mathbf v_i$, and there is one for each ray. The
ramification index along it is the positive integer $n_{\tilde E_i}$ for which
$n_{\tilde E_i}\mathbf v_i$ is primitive in $\Xi$.
As $\tilde E_i$ is the only curve over $E_i$, the product of $n_{\tilde E_i}$ and the degree of
$\tilde E_i\to E_i$ is the degree $N'$ of $\varphi$.

\ref{lem:toric:d} The singular points of a toric surface are fixed points of the torus, and those
of $W$ lie over the fixed points $E_i\cap E_{i+1}$ of $V$. Subdividing each cone of $\mathcal F$
minimally with respect to the lattice $\Xi$ \textup{(}\cref{lem:fans}\textup{)}, as in \cite[\S2.6]{Fulton1993}, gives a toric
resolution of $W$ whose exceptional curves have self-intersection at most $-2$. A resolution
without exceptional $(-1)$-curves is the minimal one \cite[Chapter~III, (6.2)]{BHPV}. Its boundary divisors are the divisors of the
rays of a fan
that is unimodular with respect to $\Xi$, taken in their order between $\mathbf v_0$ and
$\mathbf v_{r+1}$. So they are smooth, two of them meet if and only if their rays are neighbors,
and then transversally in one point.

\ref{lem:toric:b} By \ref{lem:toric:d}, the part between $\tilde E_0$ and $\tilde E_{r+1}$ in the
minimal resolution is a linear chain. Its determinant is the exterior product divided by the
covolume of $\Xi$, $(n_{\tilde E_0}\mathbf v_0\wedge n_{\tilde E_{r+1}}\mathbf v_{r+1})/N'$, by
\cite[Proposition~1.5\,(d)]{Orevkov2001} applied to $\Xi$. Every other resolution factors through
the minimal one \cite[Proposition~9.3.32]{Liu2002}. In it, the part between $\tilde E_0$ and $\tilde E_{r+1}$ is the total transform
of the chain of the minimal resolution, or of the point $\tilde E_0\cap\tilde E_{r+1}$ if that
chain is empty. Blow-ups at points of the chain, including the points where it meets
$\tilde E_0$ and $\tilde E_{r+1}$, do not change the determinant
\textup{(}\cref{lem:det}\ref{lem:det:d}\textup{)}. The exceptional curve of the blow-up of the
point $\tilde E_0\cap\tilde E_{r+1}$ has determinant $1$, which is the determinant of the empty
chain.
\end{proof}

Every neighborhood of $E_1\cup\dots\cup E_r$ and of the two points contains a neighborhood $V$
as in \cref{lem:toric}. Take for $V^\circ$ the set of points of the torus at which the
vector of logarithms of the absolute values of two toric coordinates lies in a suitable convex
open subset of the plane. The intersections of such a neighborhood with $E_0$ and $E_{r+1}$ are
connected. The neighborhoods of the following definition are of this kind.

We compute the boundary of the minimal compactification over neighborhoods of the
following parts of $L$, over which $\bar f$ is a covering of toric surfaces.

\begin{definition}[The toric neighborhoods]\label{def:neighborhoods}
Let $\gamma$ be one of the linear chains $\gR$, $\gD$, $\gQ$, $\gtwo$ and $B=\gQ\cup L_2\cup\gtwo$ of
$L$, and $r\ge0$ the number of its components. Let $E_0$ be the curve to which $\gamma$ is attached, that is, $L_2$ for $\gtwo$ and $L_1$ for the
others. Let $E_{r+1}$ be the curve that meets the other end of $\gamma$. It is $L_2$ for $\gQ$. For the
other chains, it is not a component of $L$. It is the proper transform of the line $\{u'=0\}$ or
$\{v'=0\}$ for $\gR$ and $\gD$, and that of the curve $\{\eta_Q=0\}$ of \cref{lem:second-stage}
for $\gtwo$ and $B$. The curve $E_0$, the components of $\gamma$ and $E_{r+1}$ are the divisors of
consecutive rays $\mathbf v_0,\dots,\mathbf v_{r+1}$ of a fan of one of the two toric
modifications of \cref{prop:range}. We write $V_\gamma$ for a neighborhood as in \cref{lem:toric} for
this fan, and $V_R$, $V_D$, $V_Q$, $V_2$ for $V_{\gR}$, $V_{\gD}$, $V_{\gQ}$, $V_{\gtwo}$. We
take $V_R$, $V_D$, $V_Q$ and $V_2$ disjoint from $D$. Finally, $V_p$ is a
neighborhood of $p$ as in \cref{lem:toric} with $r=0$, $E_0=L_2$ and $E_1=D$, for local
coordinates at $p$ whose axes are $L_2$ and $D$.
\end{definition}

The determinant $\mathbf v_0\wedge\mathbf v_{r+1}$ of \cref{lem:toric} is the determinant of $\gamma$
for $V_\gamma$, that is, $d_R$, $d_D$, $d_Q$, $d_2$ and $1$, and it is $1$ for $V_p$. As $F$ is \'etale and the curves of
$\bar X\setminus\Cd$ that do not lie over $L$ lie over $D$, the morphism $\bar f$ is
branched only over $L\cup D$. So \cref{lem:toric} applies to every connected component of
$\bar f^{-1}(V)$ for $V=V_R,V_D,V_Q,V_2,V_p$. The curve $D$ meets $V_B$ but is not one of its
toric divisors, so over $V_B$ the lemma applies only to the connected components of
$\bar f^{-1}(V_B)$ that contain no curve along which $\bar f$ ramifies over $D$.

\begin{lemma}[From $(\ast)$ to \ref{ass:F2}]\label{lem:derived}
Let $E$ be $L_1$ or a component of one of the two twigs of $L$ at $L_1$. If $E$ is unsplit
under $F$, then so is $L_1$.
\end{lemma}

\begin{proof}
Let $E$ be a component of $\gR$. Every connected component $W$ of $\bar f^{-1}(V_R)$ is a surface
as in \cref{lem:toric}. By \cref{lem:toric}\ref{lem:toric:a}, it contains exactly one curve over
$E$ and exactly one curve over the germ $L_1\cap V_R$ of $L_1$ at $p_R$. A curve over $E$ is
connected and lies in one connected component $W$, so the number of curves over $E$ is the number
of the connected components $W$. Every curve of $\bar X$ over $L_1$ has a point over $p_R$, and
two of them do not pass through the same $W$. Hence the number of curves over $E$ is at least the
number of curves over $L_1$. The same holds for $\gD$, and for $E=L_1$ there is nothing to prove.
\end{proof}

\begin{remark}[Orevkov's assumptions]\label{rem:orevkov-assumptions}
Orevkov's class \cite[\S2.4]{Orevkov2001} is defined, for a Keller map and a regular
compactification, by three assumptions. They are that
$\tL$ has a single dicritical component $\tD$, that the branch curve $D$, whose closure is
$f(\tD)$, has two characteristic pairs at infinity, and that
\begin{quote}
$(\ast)$ there exists an irreducible component of $L$ whose preimage has only one irreducible
component which is not contractible by $f$ into a single point.
\end{quote}
He then writes, ``Under these assumptions, the splice diagrams of $\tD$ near $\tL_\infty$, of
$D$ near $L$, and of $\tL$ have the form depicted in Fig.~4, Fig.~5 and Fig.~6,'' without a
proof.
Condition \ref{ass:class:D} of \cref{ass:class} includes Orevkov's second assumption, and
condition \ref{ass:class:dic} is his first. For the third, see
\cref{thm:star,cor:star-compactifications}. His derivation of the relations (12) and
(14) \cite[\S2.4]{Orevkov2001} uses \ref{ass:class:L1}, and that exactly one curve of the
dicritical branch lies over $L_2$, namely $\tL_2$. The other curves over $L_2$ lie in the copies
of $B$ \textup{(}\cref{lem:canonical}\ref{lem:canonical:copies}\textup{)}. The relation (12)
reads the ramification indices over $L_1$ and over $L_2$ on $\tL_1$ and $\tL_2$, and (14) applies
\cref{prop:O-det-ratio} to $L$ with the component $L_1$ and to the branch $\gQ\cup L_2\cup\gtwo$
with the component $L_2$. Orevkov also states \cite[Proposition~2.1]{Orevkov2001}, for every
regular compactification, that each connected component of $\tL_{FC}$ is a linear chain with a
dicritical component at one end. This fails in general. Blowing up two points of a dicritical
component that lie on no other component of $\tL$ gives a regular compactification in which that
component is not an end of a linear chain. \Cref{prop:F1} proves that a map with one dicritical
component has, for all polynomial coordinates, a regular compactification with this property.
\end{remark}

\subsection{The minimal compactification}

The following lemma describes the boundary of the minimal
compactification locally, without \cref{ass:class}\ref{ass:class:L1}. \Cref{lem:canonical} rests on it.

\begin{lemma}\label{lem:local-boundary}
Let $F$ be a Keller map with exactly one dicritical component whose branch curve $D$ has one place
at infinity and two characteristic pairs there, and let $(\hX,X,\hf)$ be its minimal
compactification. For a curve $C$ of $\bar X$ over a component of $L$, let $n_C$ be the
ramification index of $\bar f$ along $C$. For a point $z$ of $C$, let $\iota_z$ be the
ramification index at $z$ of the restriction of $\bar f$ to $C$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:local-boundary:a} Let $\tD$ be the proper transform in $\hX$ of the curve of
$\bar X\setminus\Cd$ that does not lie over $L$, $n$ the ramification index of $\hf$ along
$\tD$, and $m$ the degree of $\hf|_{\tD}$. The closure of $\hL\setminus\hf^{-1}(L)$ is $\tD\cup
H$, where $H$ is empty or the fiber of $\hX\to\bar X$ over a point of $\bar X$ that does not lie
over $L$. The curve $H$ is a linear chain, possibly empty, attached to $\tD$ at one of its ends, and $\hf$
maps it to a point of $\Cr$. Every compactification of $F$ that satisfies \ref{ass:F1} has a
chain $H$ of the same determinant $d_H$. Near $\tD\cup H$ and outside $\hf^{-1}(L)$, the curve
$\hL$ has simple normal crossings. The curve $\tD$ has exactly one point over $p$, which is its
only point on $\hf^{-1}(L)$, and the restriction of $\hf$ to $\tD$ has ramification index $m$
there.
\item\label{lem:local-boundary:b} Let $p'$ be a point of $L$ that lies on only one component of
$L$ and is different from $p$. Then $\bar X$ is smooth over $p'$, and no curve of $\hX$ is
contracted to a point over $p'$. Each point of $\bar X$ over $p'$ lies on exactly one curve of
$\bar X$ over $L$, which is smooth there, and the restriction of $\bar f$ to this curve is
unramified there.
\item\label{lem:local-boundary:c} Every connected component $W$ of $\bar f^{-1}(V_R)$ contains
exactly one curve over the germ of $L_1$ at $p_R$. It is the germ of a curve $C$ of $\bar X$
over $L_1$ at a point $z$ over $p_R$, which is the only point of $W$ over $p_R$. Each point over
$p_R$ of a curve over $L_1$ lies in exactly one $W$. The degree of $W\to V_R$ is $n_C\iota_z$. The curves of $\hX$ over the components
of $\gR$ in $W$ and the exceptional curves of $\hX\to\bar X$ over the singular points of $W$ form
a non-empty linear chain of determinant $d_R/\iota_z$. It is attached to $C$ at $z$ by one of its
ends, and its other end meets no other component of $\hL$. It is the only connected component of
$\hL\setminus C$ whose closure meets $C$ at a point over $z$. The same holds for $p_D$, $V_D$,
$\gD$ and $d_D$, and for the curves of $\bar X$ over $L_2$, $q_2$, $V_2$, $\gtwo$ and $d_2$.
\item\label{lem:local-boundary:d} Let $W_p$ be the connected component of $\bar f^{-1}(V_p)$ that
contains the point of $\tD$ over $p$. It contains the germ of $\tD$ and the germ of exactly one
curve $C_p$ of $\bar X$ over $L_2$, at a point $z_p$ over $p$. The degree of $W_p\to V_p$ is
$n_{C_p}\iota_{z_p}=nm$. In $\hX$, the part between $C_p$ and $\tD$ over $W_p$ is a linear chain
$\Lambda$, possibly empty, which is the fiber of $\hX\to\bar X$ over $z_p$, and
$\det\Lambda=n/\iota_{z_p}=n_{C_p}/m$. If $\Lambda$ is empty, $\bar X$ is smooth at $z_p$. The
other connected components of $\bar f^{-1}(V_p)$ are smooth, and at their points $z$ over $p$ on
a curve over $L_2$, $\iota_z=1$ and no curve of $\hX$ is contracted to $z$.
\item\label{lem:local-boundary:e} Let $W$ be a connected component of $\bar f^{-1}(V_Q)$, and $N'$
the degree of $W\to V_Q$. Then $W$ contains exactly one point $z$ over $p_Q$ and exactly one
point $z'$ over $q_Q$. It contains the germ at $z$ of exactly one curve $C$ of $\bar X$ over
$L_1$, and the germ at $z'$ of exactly one curve $C'$ over $L_2$, and $N'=n_C\iota_z=n_{C'}\iota_{z'}$.
The curves of $\hX$ over the components of $\gQ$ in $W$ and the exceptional curves of
$\hX\to\bar X$ over the singular points of $W$ form a linear chain, possibly empty, between $C$
and $C'$, of determinant $n_Cn_{C'}d_Q/N'$.
\end{enumerate}
\end{lemma}

\begin{proof}
The idea is that, away from the closure of $D$, the morphism $\bar f$ is a covering of toric
surfaces over each toric neighborhood of \cref{def:neighborhoods}, and \cref{lem:toric} describes
each connected component of it \textup{(}paragraph after \cref{def:neighborhoods}\textup{)}.

Let $(\tX,X,f)$ be a compactification of $F$ that satisfies \ref{ass:F1}. Such a compactification
exists by \cref{prop:F1}. By \cref{lem:domination}, $f=\hf\circ\pi$ with $\pi\colon\tX\to\hX$ a
composition of blow-ups. Equivalently, $\hX$ is obtained from $\tX$ by contracting successively
$(-1)$-curves that are contracted by $f$. By \cref{lem:common}\ref{lem:common:b}, $\tL$ is a tree
of smooth rational curves.

\ref{lem:local-boundary:a} By \ref{ass:F1}, $\tL_{FC}=\tD\cup H$ is a linear
chain with end $\tD$, the curve $H$ is mapped to a point of $\Cr$, and $H$ does not meet
$\tL_\infty$. Hence $H$ is contracted to a point $z_H$ of $\bar X$. Let $z$ be a point of the
image of $\tD$ in $\bar X$ that does not lie over $L$ and is different from $z_H$. The fiber of
$\tX\to\bar X$ over $z$ lies in $\tL$, not in $\tL_\infty$, and it does not meet $H$. So it does
not contain a curve. Only finitely many curves are contracted by $\tX\to\bar X$, and $z$ is not
the image of any of them, so this morphism is quasi-finite over a neighborhood of $z$. It is
birational and $\bar X$ is normal, so it is an isomorphism over a neighborhood of $z$ by Zariski's
Main Theorem \cite[Corollary~4.4.6]{Liu2002}, and near $z$
the surface $\bar X$ and the image of $\tD$ are smooth. The fiber over $z_H$ is $H$, because it is
connected \cite[Chapter~III, Corollary~11.4]{Hartshorne1977}, it lies in $\tL_{FC}$, and it does not contain $\tD$. The $(-1)$-curves in $H$ that
are contracted on the way from $\tX$ to $\hX$ have valency at most $2$ in $\tL$. So each
contraction leaves a linear chain with end $\tD$ and with simple normal crossings, and $\tD$
remains smooth. Hence the fiber of $\hX\to\bar X$ over $z_H$ is a linear chain \textup{(}possibly
empty\textup{)}, which we again call $H$, attached at one of its ends to $\tD$. Near $\tD\cup H$
and outside $\hf^{-1}(L)$, the curve $\hL$ has simple normal crossings. The determinant of $H$ is
the same in $\tX$ and in $\hX$ \textup{(}\cref{lem:det}\ref{lem:det:d}, or the value $1$ if $H$ is
empty in $\hX$\textup{)}. The points of $\tD$ over $p$ are the points of $\tD\cap\tL_\infty$. Hence
$\tD$ has exactly one point over $p$, in $\tX$ and in $\bar X$, and so in $\hX$. As $D$ is
smooth at $p$ \textup{(}\cref{lem:second-stage}\ref{lem:second-stage:c}\textup{)} and $\hf|_{\tD}$
has degree $m$, its ramification index at this point is $m$.

\ref{lem:local-boundary:b} Near such a point, $\bar f$ is branched only along a smooth curve,
because $D$ meets $L$ only at $p$. The complement of a smooth germ of a curve in a ball has
fundamental group $\Z$, so over a small ball around $p'$ each connected component of the preimage
is a cyclic covering branched along the germ of $L$. Such a covering is smooth, and it contains
exactly one curve over the germ of $L$, which is smooth and mapped onto it with degree $1$. This
gives \ref{lem:local-boundary:b}.

\ref{lem:local-boundary:c} By \cref{lem:toric}\ref{lem:toric:a}, $W$ contains exactly one curve
over the germ of $L_1$ at $p_R$, which is the germ of a curve $C$ over $L_1$, at a point $z$ over
$p_R$. As in the proof of \ref{lem:local-boundary:e}, $W\to V_R$ is surjective and maps only the
fixed point of the cone onto $p_R$, so $z$ is the only point of $W$ over $p_R$. Conversely, each
point over $p_R$ of a curve over $L_1$ lies in exactly one $W$. In
\cref{lem:toric}, $\tilde E_0$ is the germ of $C$, so $n_{\tilde E_0}=n_C$, and $n_{\tilde E_{r+1}}=1$, because
$\bar f$ is not branched along the divisor of $\mathbf v_{r+1}$, which is not a component of $L$.
Let $N'$ be the degree of $W\to V_R$. By \cref{lem:toric}\ref{lem:toric:a}, the germ of $C$ in $W$
is mapped onto the germ of $L_1$ with degree $N'/n_C$. This map is the restriction of a toric
morphism of curves, which is totally ramified at the fixed point $z$. Hence its degree is
$\iota_z$, and $N'=n_C\iota_z$. By \cref{lem:toric}\ref{lem:toric:d},\,\ref{lem:toric:b}, the
curves of $\hX$ over the components of $\gR$ in $W$ and the exceptional curves over the singular
points of $W$ form a linear chain of determinant $n_Cd_R/N'=d_R/\iota_z$. It is attached to $C$ at
$z$ by one of its ends. Its other end meets no other component of $\hL$, because the divisor of
$\mathbf v_{r+1}$ is not a component of $L$. The chain is not empty, because $\gR$ is not empty.
A component of $\hL$ that meets $C$ at a point over $z$ is a compact curve over $W$ other than
$C$. Indeed, $V_R$ does not meet $D$, so the curves of $\hL$ over $W$ lie over components of
$L$, and $C$ is the only curve of $W$ over $L_1$. So such a component lies over a component of $\gR$ in $W$
or over a singular point of $W$, and it belongs to the chain. Hence the chain is the only connected
component of $\hL\setminus C$ whose closure meets $C$ over $z$.
The same argument applies over $V_D$ and over $V_2$.

\ref{lem:local-boundary:d} Apply \cref{lem:toric}\ref{lem:toric:a} to $W_p$, with $E_0=L_2$ and
$E_1=D$. The component $W_p$ contains exactly one curve over the germ of $L_2$, the germ of a
curve $C_p$ over $L_2$, and exactly one curve over the germ of $D$, the germ of $\tD$.
It has exactly one point $z_p$ over $p$, the fixed point of the cone. The degree of $W_p\to V_p$
is $n_{C_p}\iota_{z_p}$, computed from $C_p$ as in \ref{lem:local-boundary:c}, and $nm$, computed
from $\tD$, whose ramification index at its only point over $p$ is $m$ by
\ref{lem:local-boundary:a}. By \cref{lem:toric}\ref{lem:toric:d}, in $\hX$, the part between $C_p$
and $\tD$ is a linear chain $\Lambda$, which is the fiber of $\hX\to\bar X$ over $z_p$. If
$\Lambda$ is empty, $\bar X$ is smooth at $z_p$. By \cref{lem:toric}\ref{lem:toric:b}, applied
with $n_{\tilde E_0}=n_{C_p}$, $n_{\tilde E_1}=n$ and $\mathbf v_0\wedge\mathbf v_1=1$, we get
$\det\Lambda=n_{C_p}n/(n_{C_p}\iota_{z_p})=n/\iota_{z_p}$ and
$\det\Lambda=n_{C_p}n/(nm)=n_{C_p}/m$.

Let $W$ be another connected component of $\bar f^{-1}(V_p)$, and $N'$ the degree of $W\to V_p$.
The only curve of $\bar X$ over $D$ along which $\bar f$ ramifies is $\tD$, because $F$ is
\'etale. So $W\to V_p$ is unramified outside $L_2$, and in \cref{lem:toric}\ref{lem:toric:a} the
ramification index $n_{\tilde E_1}$ along the curve over $D$ is $1$. Hence $\mathbf v_1$ is primitive
in the sublattice $\Xi$ of index $N'$. As $(\mathbf v_0,\mathbf v_1)$ is a basis of $\Z^2$, the
lattice $\Xi$ has the basis $(N'\mathbf v_0,\mathbf v_1)$, and the cone of $\mathbf v_0$ and
$\mathbf v_1$ is unimodular with respect to $\Xi$. So $W$ is smooth, and no curve of $\hX$ is
contracted to a point of $W$. The ramification index along the curve over $L_2$ is $n_{\tilde E_0}=N'$,
so this curve is mapped onto the germ of $L_2$ with degree $1$, and $\iota_z=1$ at its point $z$
over $p$.

\ref{lem:local-boundary:e} The neighborhood $V_Q$ is disjoint from $D$, so \cref{lem:toric}
applies to $W$. The point $p_Q$ is the fixed point of the cone of $\mathbf v_0$, $\mathbf v_1$,
and $q_Q$ that of the cone of $\mathbf v_r$, $\mathbf v_{r+1}$. By
\cref{lem:toric}\ref{lem:toric:a}, $W$ is an open subset of the toric surface of the same cones
with respect to a sublattice $\Xi$, and $W\to V_Q$ is the restriction of the toric morphism. This
morphism maps the orbit of each cone onto the orbit of the same cone, so the only point over the
fixed point of a cone is the fixed point of that cone. The map $W\to V_Q$ is surjective. Indeed,
it is finite, so its image is closed, and over $V_Q^\circ$, which is connected and dense in $V_Q$,
it is a finite unramified covering of positive degree. So $W$ has exactly one point $z$ over $p_Q$
and exactly one point $z'$ over $q_Q$. By \cref{lem:toric}\ref{lem:toric:a}, $W$ contains exactly
one curve over the germ of $L_1$, which is the germ of a curve $C$ over $L_1$ at $z$. In the same
way, it contains the germ at $z'$ of exactly one curve $C'$ over $L_2$. As in
\ref{lem:local-boundary:c}, $N'=n_C\iota_z=n_{C'}\iota_{z'}$. By
\cref{lem:toric}\ref{lem:toric:d},\,\ref{lem:toric:b}, applied with $n_{\tilde E_0}=n_C$,
$n_{\tilde E_{r+1}}=n_{C'}$ and $\mathbf v_0\wedge\mathbf v_{r+1}=d_Q$, the curves listed form a linear chain of determinant
$n_Cn_{C'}d_Q/N'$ between $C$ and $C'$.
\end{proof}

For a point $z$ of $\tL_1$ or of $\tL_2$, we write $\iota_z$ for the ramification index at $z$ of
the restriction of $\hf$ to $\tL_1$ or to $\tL_2$.

\begin{lemma}\label{lem:canonical}
Let $F$ be an Orevkov map, with minimal compactification $(\hX,X,\hf)$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:canonical:a}\label{lem:canonical:H} The boundary $\hL$ has simple normal
crossings, so that $(\hX,X,\hf)$ is a compactification of $F$, and it satisfies \ref{ass:F1} and
\ref{ass:F2}. The chain $H$ of \ref{ass:F1} is the fiber of $\hX\to\bar X$ over a point of
$\bar X$ that does not lie over $L$. Every compactification of $F$ that satisfies \ref{ass:F1}
has a chain $H$ of the same determinant $d_H$.
\item\label{lem:canonical:b}\label{lem:canonical:leaves} \emph{The twigs.} The branches of $\hL$
at $\tL_1$ are attached at the points of $\tL_1$ over $p_R$, $p_D$ and $p_Q$, exactly one at each
of these points. Let $z$ be a point of $\tL_1$ over $p_R$. It lies over exactly one connected
component $W$ of $\bar f^{-1}(V_R)$, and $W\to V_R$ has degree $n_1\iota_z$. The branch of $\hL$
at $z$ consists of the curves of $\hX$ over the components of $\gR$ in $W$ and of the exceptional
curves of $\hX\to\bar X$ over the singular points of $W$. It is a non-empty linear chain of
determinant $d_R/\iota_z$, attached to $\tL_1$ at one of its ends. The same holds for $p_D$,
$V_D$, $\gD$ and $d_D$.
\item\label{lem:canonical:copies} \emph{The copies of $B$.} Exactly one point $z_Q$ of $\tL_1$
over $p_Q$ carries a branch that contains $\tD$, the dicritical branch. Let $\iota_Q=\iota_{z_Q}$.
Let $z\ne z_Q$ be a point of $\tL_1$ over $p_Q$, and $W$ the connected component of
$\bar f^{-1}(V_B)$ over which it lies. Then $\iota_z=1$, and $W\to V_B$ has degree $n_1$. The
branch of $\hL$ at $z$ consists of the curves of $\hX$ over the components of $B$ in $W$ and of
the exceptional curves of $\hX\to\bar X$ over the singular points of $W$. It is a linear chain of
determinant $1$, attached to $\tL_1$ at one of its ends. There are $m_1-\iota_Q$ such points $z$. If
$n_1=1$, then $\bar f$ maps $W$ isomorphically onto $V_B$.
\item\label{lem:canonical:c}\label{lem:canonical:main} \emph{Over $L_2$.} Let $W_Q$ be the
connected component of $\bar f^{-1}(V_Q)$ over which $z_Q$ lies. It has degree $n_1\iota_Q=n_2m_2$
over $V_Q$. Exactly one component $\tL_2$ of the dicritical branch is mapped onto $L_2$, and $W_Q$
contains the germ of $\tL_2$ at its only point over $q_Q$. The part $\tilde\gamma_Q$ of $\hL$
between $\tL_1$ and $\tL_2$ is a linear chain. It consists of the curves of $\hX$ over the
components of $\gQ$ in $W_Q$ and of the exceptional curves over the singular points of $W_Q$.
\item\label{lem:canonical:d} \emph{The branches at $\tL_2$.} The branches of $\hL$ at $\tL_2$ are
the following three kinds. The first is the branch $\Psi_T$ that contains $\tL_1$. Next, there is
one branch at each point $z$ of $\tL_2$ over $q_2$, as in \ref{lem:canonical:leaves} with $V_2$,
$\gtwo$, $n_2$ and $d_2$ in place of $V_R$, $\gR$, $n_1$ and $d_R$. Last, there is one branch
$\Psi_A=\Lambda\cup\tD\cup H$, attached at a point of $\tL_2$ over $p$, where $\Lambda$ is a
linear chain \textup{(}possibly empty\textup{)} that joins $\tL_2$ to $\tD$.
\item\label{lem:canonical:p} \emph{Over $p$.} Let $W_p$ be the connected component of
$\bar f^{-1}(V_p)$ that contains the point of $\tD$ over $p$. It contains a germ of $\tL_2$ and
the germ of $\tD$, and $\Lambda$ is the fiber of $\hX\to\bar X$ over the point of $W_p$ over $p$.
Hence $\hf(\Lambda)=\{p\}$, and if $\Lambda$ is empty, no curve contracted by $\hf$ passes
through the point $\tL_2\cap\tD$. At the other points $z$ of $\tL_2$ over $p$, the surface
$\bar X$ is smooth, $\iota_z=1$, and no branch of $\hL$ is attached.
\item\label{lem:canonical:e} The only components of $\hL$ of valency at least $3$ are $\tL_1$ and
$\tL_2$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of \cref{lem:canonical}]
The part of $\hL$ outside $\hf^{-1}(L)$, and the parts over the toric neighborhoods of
\cref{def:neighborhoods} other than the neighborhood of $B$, are described by
\cref{lem:local-boundary}. Condition \ref{ass:class:L1} enters through \ref{ass:F2}, which matches
the connected components of the preimages of these neighborhoods with the points of $\tL_1$ or
$\tL_2$ over them. The component that contains $\tD$ is unique because $\tD$ has one point over
$p$, and, as $\hL$ is a tree, it meets $\tL_1$ in one point.

Let $(\tX,X,f)$ and $\pi$ be as in the proof of \cref{lem:local-boundary}. The compactification
$(\tX,X,f)$ satisfies \ref{ass:F2} by \cref{ass:class}\ref{ass:class:L1} and
\cref{lem:determined}. By \ref{ass:F2}, the curve of $\bar X$ over $L_1$ is the image of
$\tL_1$, with $n_C=n_1$ in \cref{lem:local-boundary}. So
\cref{lem:local-boundary}\ref{lem:local-boundary:c} describes the branches at the points of
$\tL_1$ over $p_R$ and over $p_D$.

\emph{Step 1. The copies of $B$.} The branch $B$ can be contracted to the smooth point $p_Q$ of
$X_1$ \textup{(}\cref{lem:second-stage}\ref{lem:second-stage:d}\textup{)}. The normalization of
$X_1$ in $\C(x_1,x_2)$ is finite over $X_1$. So it has finitely many points over $p_Q$, and, as a
finite morphism is closed, the preimage of a small enough polydisc centered at $p_Q$ lies in a
disjoint union of neighborhoods, one of each of these points. Let $\mathbb B$ be such a polydisc
in the coordinates $(\xi_Q,\eta_Q)$, small enough that its preimage in $X$ is a
neighborhood $V_B$ as in \cref{def:neighborhoods}.
As $V_B$ is a neighborhood of $B$ and of the points where $\gQ$ and $\gtwo$ meet the next curves, we
may shrink $V_Q$, $V_2$ and $V_p$ so that they lie in $V_B$, and \cref{lem:local-boundary} still applies
to them. Thus $\mathbb B$ is the image of $V_B$, a
neighborhood of $p_Q$ in which the images of $L$ and $D$ are the germ of $L_1$ and the germ
of the proper transform of $D$. Let $W$ be a connected component of $\bar f^{-1}(V_B)$, and
$W_{\mathbb B}$ the normal surface obtained from $W$ by contracting $\bar f^{-1}(B)\cap W$. The surface
$W_{\mathbb B}$ is a connected component of the preimage of $\mathbb B$ in the normalization of $X_1$.
Hence $W_{\mathbb B}$ contains at most one point over $p_Q$.
It contains one, because $W_{\mathbb B}\to\mathbb B$ is surjective, by the argument for
$W\to V_Q$ in the proof of \cref{lem:local-boundary}\ref{lem:local-boundary:e}, with the
complement of the images of $L$ and $D$ in $\mathbb B$ in place of $V_Q^\circ$. The curve $\bar f^{-1}(B)\cap W$ is the fiber of
$W\to W_{\mathbb B}$ over this point, and it is connected because
$W_{\mathbb B}$ is normal. The only curve of $\bar X$ over $D$ along which $\bar f$ ramifies is
$\tD$, because $F$ is \'etale. As $\tD$ has exactly one point over $p$
\textup{(}\cref{lem:local-boundary}\ref{lem:local-boundary:a}\textup{)}, exactly one connected
component, $W_0$, contains the germ of $\tD$ at this point. Let $W\ne W_0$. Then
$W_{\mathbb B}\to\mathbb B$ is unramified outside the germ of $L_1$.
As in the proof of \cref{lem:local-boundary}\ref{lem:local-boundary:b}, with the polydisc
$\mathbb B$ in place of the ball, $W_{\mathbb B}$ is smooth and contains one curve over the germ of
$L_1$.
By \ref{ass:F2}, it is a germ of $\tL_1$ at a point $z$ over $p_Q$, and its map to $L_1$ has degree
$1$. So $\iota_z=1$, and $W\to V_B$ has degree $n_1$. If $n_1=1$, this finite morphism of degree
$1$ onto the normal surface $V_B$ is an isomorphism. The covering is toric with respect to
$(\xi_Q,\eta_Q)$, and \cref{lem:toric} applies to $W\to V_B$ with $n_{\tilde E_0}=N'$,
$n_{\tilde E_{r+1}}=1$ and $\mathbf v_0\wedge\mathbf v_{r+1}=1$. So the curves of $\hX$ over the components of $B$ in $W$ and the exceptional
curves over the singular points of $W$ form a linear chain of determinant $1$. It is attached to
$\tL_1$ by one of its ends, and its other end meets no other component of $\hL$.

\emph{Step 2. The component $W_0$.} The connected curve $\bar f^{-1}(B)\cap W_0$ meets the image
of $\tL_1$ in the points of $\tL_1$ over $p_Q$ that lie over $W_0$. There is at least one, as
$W_0\to V_B$ is surjective. If there were two of them, the dual graph of $\tL$ would contain a
cycle. Indeed, in $\tX$, the preimage of $\bar f^{-1}(B)\cap W_0$ is a connected union of components of
$\tL$ other than $\tL_1$, and it would meet $\tL_1$ in two points. So $W_0$ contains exactly one
point $z_Q$ of $\tL_1$ over $p_Q$. Every point of $\tL_1$ over $p_Q$ lies over some connected
component of $\bar f^{-1}(V_B)$, so by Step~1 the other points over $p_Q$ have index $1$, and
their number is $m_1-\iota_{z_Q}$.

Let $W$ be a connected component of $\bar f^{-1}(V_Q)$ that is contained in $W_0$. By
\cref{lem:local-boundary}\ref{lem:local-boundary:e}, it contains exactly one curve over the germ
of $L_1$ at $p_Q$, which is the germ of $\tL_1$ at $z_Q$, and exactly one curve over the germ of
$L_2$ at $q_Q$. Hence there is only one such connected component, $W_Q$. Every curve of $W_0$ mapped onto $L_2$ has a point over
$q_Q$, and its germ there lies in $W_Q$. Hence exactly one curve of $W_0$, which we call $\tL_2$,
is mapped onto $L_2$, and it has exactly one point over $q_Q$. The ramification index of
$\hf|_{\tL_2}$ at this point is therefore the degree $m_2$. By
\cref{lem:local-boundary}\ref{lem:local-boundary:e}, the degree of $W_Q\to V_Q$ is
$n_1\iota_{z_Q}=n_2m_2$, and in $\hX$ the part between $\tL_1$ and $\tL_2$ over $V_Q$ is a linear
chain.

The connected component $W_p$ of \cref{lem:local-boundary}\ref{lem:local-boundary:d} lies in
$W_0$, so its curve $C_p$ over $L_2$ is $\tL_2$. Hence
\cref{lem:local-boundary}\ref{lem:local-boundary:c}, for $\tL_2$ and $V_2$, and
\cref{lem:local-boundary}\ref{lem:local-boundary:d} describe the branches at the points of
$\tL_2$ over $q_2$ and over $p$.

The points of $B$ are covered by $V_Q$, $V_2$, $V_p$ and the points of
\cref{lem:local-boundary}\ref{lem:local-boundary:b}. Hence the curves of $\hX$ over $W_0$ and over
$L$ are $\tL_2$, the chain between $\tL_1$ and $\tL_2$, the chains over $V_2$, and $\Lambda$.

\emph{Conclusion.} By \cref{lem:local-boundary}, Steps~1 and~2, and
\cref{lem:toric}\ref{lem:toric:d}, $\hL$ has simple normal crossings near $\hf^{-1}(L)$. With
\cref{lem:local-boundary}\ref{lem:local-boundary:a}, this gives \ref{lem:canonical:a}. Property
\ref{ass:F2} holds because the curves over $L_1$ are curves of $\bar X$. Every curve of $\hX$ over
$L$ other than $\tL_1$ lies over $V_R$, $V_D$ or $V_B$, by
\cref{lem:local-boundary}\ref{lem:local-boundary:b}. So the branches at $\tL_1$ are the chains of
\cref{lem:local-boundary}\ref{lem:local-boundary:c}, those of Step~1 and the branch that contains
the curves over $W_0$, which contains $\tD$ and $H$. With \cref{lem:local-boundary} and Steps~1 and~2, this proves
\ref{lem:canonical:leaves}--\ref{lem:canonical:p}. The components of $\hL$ other than $\tL_1$
and $\tL_2$ are components of linear chains attached by an end, components of $\tilde\gamma_Q$ and
of $\Lambda$, the curve
$\tD$, which meets only $\Lambda$ \textup{(}or $\tL_2$\textup{)} and $H$, and components of $H$.
This gives \ref{lem:canonical:e}.
\end{proof}

\begin{proposition}[The shape of the boundary]\label{prop:shape}
Let $F$ be an Orevkov map. Then the boundary $\hL$ of the minimal compactification
$(\hX,X,\hf)$ has simple normal crossings, so that $(\hX,X,\hf)$ is a compactification of $F$.
It satisfies \ref{ass:F1} and \ref{ass:F2}. For a suitable labeling $\gR$, $\gD$ of the two twigs
of $L$ at $L_1$, it satisfies \ref{ass:F3}--\ref{ass:F6} and
\ref{ass:F7prime}.
\end{proposition}

This is the full statement of \cref{thm:shape}\ref{thm:shape:a}. \Cref{fig:domain} shows the boundary.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  v/.style={circle,fill,inner sep=0pt,minimum size=4pt},
  br/.style={decorate,decoration={brace,amplitude=4pt,raise=#1}},
  br/.default=3pt,
  sm/.style={font=\scriptsize},
  grp/.style={font=\scriptsize,align=center,inner sep=1pt},
  leaf/.style={dashed},
]
\coordinate (T1) at (0,0);
\coordinate (T2) at (4.7,0);
\coordinate (D)  at (7.4,0);
\coordinate (H)  at (8.7,0);

\coordinate (r1) at (-2.0,0.9);
\coordinate (r2) at (-1.3,1.5);
\coordinate (dd) at (0.55,1.7);
\coordinate (d1) at (-2.0,-0.9);
\coordinate (d2) at (-1.3,-1.5);
\coordinate (q1) at (0.1,-1.75);
\coordinate (q2) at (0.85,-1.6);
\foreach \c in {r1,r2,dd,d1,d2,q1,q2}{
  \draw (T1) -- ($(T1)!0.3!(\c)$);
  \draw[leaf] ($(T1)!0.3!(\c)$) -- (\c);
  \node[v] at (\c) {};
}
\node[sm,rotate=54] at ($(T1)!0.72!($(r1)!0.5!(r2)$)$) {$\cdots$};
\node[sm,rotate=-54] at ($(T1)!0.72!($(d1)!0.5!(d2)$)$) {$\cdots$};
\node[sm,rotate=16] at ($(T1)!0.72!($(q1)!0.5!(q2)$)$) {$\cdots$};

\node[grp,above] at ($(r1)!0.5!(r2)+(-0.35,0.35)$)
  {$k_R$ twigs over $p_R$\\ $\det 1$, index $d_R$};
\node[grp,above] at ($(dd)+(0.25,0.05)$)
  {twig over $p_D$\\ $\det\tilde d_D$, index $\iota_D$};
\node[grp,below] at ($(d1)!0.5!(d2)+(-0.35,-0.35)$)
  {$k_D$ twigs over $p_D$\\ $\det 1$, index $d_D$};
\node[grp,below] at ($(q1)!0.5!(q2)+(0.35,-0.12)$)
  {$k_Q$ twigs over $p_Q$\\ $\det 1$, index $1$};

\draw (T1) -- ($(T1)!0.15!(T2)$);
\draw[dashed] ($(T1)!0.15!(T2)$) -- ($(T1)!0.85!(T2)$);
\draw ($(T1)!0.85!(T2)$) -- (T2);
\draw (T2) -- ($(T2)!0.22!(D)$);
\draw[dashed] ($(T2)!0.22!(D)$) -- ($(T2)!0.78!(D)$);
\draw ($(T2)!0.78!(D)$) -- (D);
\draw (D) -- ($(D)!0.3!(H)$);
\draw[dashed] ($(D)!0.3!(H)$) -- (H);

\coordinate (e0) at ($(T2)+(-1.0,1.5)$);
\coordinate (e1) at ($(T2)+(0.4,1.7)$);
\coordinate (e2) at ($(T2)+(1.2,1.4)$);
\foreach \c in {e0,e1,e2}{
  \draw (T2) -- ($(T2)!0.3!(\c)$);
  \draw[leaf] ($(T2)!0.3!(\c)$) -- (\c);
  \node[v] at (\c) {};
}
\node[sm,rotate=-27] at ($(T2)!0.72!($(e1)!0.5!(e2)$)$) {$\cdots$};
\node[grp,above] at ($(e0)+(-0.2,0.05)$) {twig over $q_2$\\ $\det\tilde d_2$, index $\iota_2$};
\node[grp,above] at ($(e1)!0.5!(e2)+(0.2,0.25)$) {$k_2$ twigs over $q_2$\\ $\det 1$, index $d_2$};

\node[v] at (T1) {};
\node[v] at (T2) {};
\node[v] at (D) {};
\node at ($(T1)+(0.5,0.45)$) {$\tL_1$};
\node[below=3pt] at (T2) {$\tL_2$};
\node[above=1pt] at (D) {$\tD$};
\node[sm] at ($(T1)+(1.05,0.18)$) {$\iota_Q$};
\node[sm] at ($(T2)+(-0.55,0.18)$) {$m_2$};
\node[sm] at ($(T2)+(0.55,0.18)$) {$\iota_\Lambda$};
\node[sm] at ($(T1)+(1.0,-0.22)$) {$\tilde d_1'$};
\node[sm] at ($(T2)+(-0.55,-0.2)$) {$d_T$};
\node[sm] at ($(T2)+(0.55,-0.2)$) {$d_A$};

\draw[br=12pt] ($(T2)!0.2!(T1)$) -- ($(T2)!0.8!(T1)$)
  node[midway,below=15pt,grp] {$\tilde\gamma_Q$, $\det\tilde d_Q$};
\draw[br=12pt] ($(D)!0.18!(T2)$) -- ($(D)!0.82!(T2)$)
  node[midway,below=15pt,grp] {$\Lambda$, $\det d_\Lambda$};
\draw[br=12pt] (H) -- ($(D)!0.25!(H)$)
  node[midway,below=15pt,grp] {$H$, $\det d_H$};
\end{tikzpicture}
\caption{The boundary $\hL$ of the minimal compactification of an Orevkov map
\textup{(}\cref{prop:shape}\textup{)}. It agrees with \cite[Fig.~6]{Orevkov2001} without the vertex of the
line at infinity. Vertices, edges and dashed segments are as in \cref{fig:range}. The twigs are not empty. The chains
$\tilde\gamma_Q$, $\Lambda$ and $H$ may be empty. Two twigs with dots between them stand for a
group of $k\ge1$ twigs \textup{(}\cref{lem:positive}\textup{)}. Each twig or group of twigs is
labeled by the point of $L_1$ or $L_2$ under its points of attachment, its determinant, and the
ramification index there of the restriction of $\hf$ to $\tL_1$ or $\tL_2$. Above the axis are
the ramification indices $\iota_Q$, $m_2$, $\iota_\Lambda$, and below it the determinants $\tilde d_1'$, $d_T$, $d_A$
\textup{(}\cref{def:data} and the text after it\textup{)}.
Here, $\tilde d_1'$ is the determinant of the branch at $\tL_1$ in $\hL_\infty$, not in $\hL$.}
\label{fig:domain}
\end{figure}
\subsection{Notation and relations}\label{subsec:shape-notation}

In this subsection and the next, $F$ is an Orevkov map with arbitrary polynomial coordinates of the
domain, and $\tl$ is the proper transform of the line at infinity. At a vertex other than $\tl$, at
most one of the branches that do not contain $\tl$ has determinant different from $1$
\textup{(}\cref{lem:common}\ref{lem:common:e}\textup{)}. With the relations between the
determinants derived below, this fact shows that $\tl$ lies in the branch at $\tL_2$ that contains
$\tD$, and that the twigs have the pattern of Orevkov's figures \textup{(}\cref{prop:shape}\textup{)}.

All curves are curves of the minimal compactification $(\hX,X,\hf)$, which satisfies
\ref{ass:F1} and \ref{ass:F2} by \cref{lem:canonical}\ref{lem:canonical:a}. Let $I_R$ and $I_D$ be
the sets of the points of $\tL_1$ over $p_R$ and over $p_D$, and $I_2$ the set of the points of
$\tL_2$ over $q_2$. Let $n_2$ be the ramification index of $\hf$ along $\tL_2$ and $m_2$ the degree
of $\hf|_{\tL_2}$. Thus, with $\iota_z$ as in \cref{lem:canonical},
\[
  \sum_{z\in I_R}\iota_z=\sum_{z\in I_D}\iota_z=m_1,\qquad \sum_{z\in I_2}\iota_z=m_2 .
\]
By \cref{lem:canonical}\ref{lem:canonical:leaves},\,\ref{lem:canonical:d}, the determinants of
the twigs at these points are positive integers. We write $\tilde d_z$ for the determinant of
the twig attached at $z$, so that
\[
  \tilde d_z=d_R/\iota_z\ \ (z\in I_R),\quad \tilde d_z=d_D/\iota_z\ \ (z\in I_D),\quad
  \tilde d_z=d_2/\iota_z\ \ (z\in I_2) .
\]
Let
\begin{gather*}
  \Pi_1=\prod_{z\in I_R}\tilde d_z\cdot\prod_{z\in I_D}\tilde d_z,\qquad
  \Pi_2=\prod_{z\in I_2}\tilde d_z,\\
  \fu=\Pi_1\Bigl(1-\sum_{z\in I_R}\bigl(1-\tfrac1{\tilde d_z}\bigr)
    -\sum_{z\in I_D}\bigl(1-\tfrac1{\tilde d_z}\bigr)\Bigr),\\
  \fw=\Pi_2\sum_{z\in I_2}\bigl(1-\tfrac1{\tilde d_z}\bigr),\qquad \fc=\frac{\Pi_1m_1}{d_Rd_D} .
\end{gather*}
Let $d_T=\det \Psi_T$ and $d_A=\det \Psi_A$ \textup{(}\cref{lem:canonical}\ref{lem:canonical:d}\textup{)},
and let $d_{\mathrm{dic}}$ be the determinant of the dicritical branch. Let $\tilde d_Q=\det\tilde\gamma_Q$,
$d_\Lambda=\det\Lambda$, $\tilde d_1'$ the determinant of the branch of $\hL_\infty$ at $\tL_1$ that
contains $\tL_2$, $d_\infty=\det\hL_\infty$ and $d_H=\det H$. Let $\iota_\Lambda$ be the ramification index of
$\hf|_{\tL_2}$ at the point where $\Psi_A$ is attached. Once \cref{prop:shape} is proved, these are
the numbers of \cref{def:data}.

\begin{lemma}\label{lem:count}
Let $F$ be an Orevkov map, with the notation of \cref{subsec:shape-notation}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:count:a} $|I_R|+|I_D|=\iota_Q+1$ and $|I_2|=\iota_\Lambda$.
\item\label{lem:count:b} $\fu=\Pi_1\bigl(m_1/d_R+m_1/d_D-\iota_Q\bigr)$ and
$\fw=\Pi_2\bigl(\iota_\Lambda-m_2/d_2\bigr)$.
\item\label{lem:count:c} If at most one of the twigs at $\tL_1$ over $p_R$ and $p_D$ has
determinant different from $1$, then $\fu=1$ and $\fc\le \iota_Q$. If at least two of them have
determinant different from $1$, then $\fu\le0$. If there are exactly two, attached at $z$ and
$z'$, then $\Pi_1=\tilde d_z\tilde d_{z'}$ and $\fu=1-(\tilde d_z-1)(\tilde d_{z'}-1)$.
\item\label{lem:count:d} If no twig at $\tL_2$ has determinant different from $1$, then $\fw=0$
and $\Pi_2=1$. If exactly one has, the twig attached at $z_0\in I_2$, then $\fw=\tilde d_{z_0}-1$ and
$\Pi_2=\tilde d_{z_0}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:count:a} By \cref{lem:local-boundary}\ref{lem:local-boundary:b}, $\hf|_{\tL_1}\colon\tL_1\to L_1$
is unramified outside $p_R$, $p_D$, $p_Q$. Over $p_Q$, there are $1+m_1-\iota_Q$ points
\textup{(}\cref{lem:canonical}\ref{lem:canonical:copies}\textup{)}. The Riemann--Hurwitz formula
\cite[Chapter~IV, Corollary~2.4]{Hartshorne1977} for this map of degree $m_1$ between rational
curves gives
\[
  -2=-2m_1+(m_1-|I_R|)+(m_1-|I_D|)+(\iota_Q-1) .
\]
By the same lemma, $\hf|_{\tL_2}$ is unramified outside $q_Q$, $q_2$ and $p$. Over $q_Q$, there is one
point, and over $p$ one point of index $\iota_\Lambda$ and points of index $1$
\textup{(}\cref{lem:canonical}\ref{lem:canonical:main},\,\ref{lem:canonical:p}\textup{)}. Hence
$-2=-2m_2+(m_2-1)+(m_2-|I_2|)+(\iota_\Lambda-1)$.

\ref{lem:count:b} We have $\sum_{z\in I_R}1/\tilde d_z=m_1/d_R$, $\sum_{z\in I_D}1/\tilde d_z=m_1/d_D$ and
$\sum_{z\in I_2}1/\tilde d_z=m_2/d_2$. Then use \ref{lem:count:a}.

\ref{lem:count:c} If all the determinants are $1$, then $\fu=\Pi_1=1$, $m_1=|I_R|d_R=|I_D|d_D$ and
$\fc=|I_R|/d_D\le|I_R|\le \iota_Q$, the last by \ref{lem:count:a}. If only the twig at a point $z_0$
over $p_R$ has determinant $\tilde d_{z_0}=d_R/\iota_{z_0}\ne1$, then $\Pi_1=\tilde d_{z_0}$,
$\fu=\tilde d_{z_0}(1-(1-1/\tilde d_{z_0}))=1$, $m_1=|I_D|d_D$ and $\fc=m_1/(\iota_{z_0}d_D)=|I_D|/\iota_{z_0}\le
|I_D|\le \iota_Q$. The case of a point over $p_D$ is the same. A twig at a point $z$ with
$\tilde d_z\ge2$ contributes $1-1/\tilde d_z\ge1/2$ to the sum in $\fu$, so two such twigs give
$\fu\le0$. If there are exactly two, at $z$ and $z'$,
$\fu=\tilde d_z\tilde d_{z'}(1/\tilde d_z+1/\tilde d_{z'}-1)$.

\ref{lem:count:d} If $\tilde d_z=1$ for all $z\in I_2$, then $\Pi_2=1$ and every term
$1-1/\tilde d_z$ is $0$, so $\fw=0$. If exactly one is different from $1$, say $\tilde d_{z_0}$, then
$\Pi_2=\tilde d_{z_0}$ and the sum is $1-1/\tilde d_{z_0}$, so $\fw=\tilde d_{z_0}(1-1/\tilde d_{z_0})=\tilde d_{z_0}-1$.
\end{proof}

\begin{lemma}\label{lem:general}
Let $F$ be an Orevkov map, with the notation of \cref{subsec:shape-notation}. The following
relations hold.
\begin{gather}
  d_\Lambda=\frac{n}{\iota_\Lambda}=\frac{n_2}{m},\qquad \frac{\tilde d_Q}{d_Q}=\frac{n_1}{m_2}=\frac{n_2}{\iota_Q} ;
  \label{eq:g1}\\
  \tilde d_1'=\frac{n_1\Pi_2}{md_2},\qquad
  -d_\infty=\frac{\Pi_1\Pi_2m_1}{md_Rd_Dd_2}=\frac{\fc\,\Pi_2}{md_2}>0 ; \label{eq:g2}\\
  d_\infty\tilde d_Q=\tilde d_1'\,d_T-\Pi_1\Pi_2d_\Lambda ; \label{eq:g3}\\
  n=-d_\infty-d_H\Pi_2\fu+d_Hd_T\fw ; \label{eq:g4}\\
  -d_\infty d_A=d_\Lambda-d_T\Pi_2d_H ; \label{eq:g5}\\
  n_2\kappa=-d_A\Pi_2\fu+d_A d_T\fw-d_T\Pi_2 ; \label{eq:g6}\\
  -n_1(d_R+d_D)=-d_{\mathrm{dic}}\fu+\Pi_1d_A\fw-\Pi_1\Pi_2 ; \label{eq:g7}\\
  m_2d_T=-d_2\fu-\fc\kappa ; \label{eq:g8}\\
  \text{if } d_A\fw-\Pi_2=-1,\ \text{then}\ \fc-n_1\iota_Q=d_Hmd_2\Pi_2\,\fu . \label{eq:g9}
\end{gather}
In particular, $d_\Lambda\le n$, by \eqref{eq:g1}. Moreover, $\det\hL=-1$.
\end{lemma}

\begin{proof}
Each relation computes the determinant of a part of the tree $\hL$ in two ways. The relations
\eqref{eq:g1} come from the toric neighborhoods $V_Q$ and $V_p$
\textup{(}\cref{lem:toric}\ref{lem:toric:b}\textup{)}, and \eqref{eq:g2} from the ratio of
determinants at $L_1$ and at $L_2$ \textup{(}\cref{prop:O-det-ratio}\textup{)}. The relations
\eqref{eq:g3} and \eqref{eq:g5} come from the edge formula
\textup{(}\cref{lem:det}\ref{lem:det:c}\textup{)}, and \eqref{eq:g4}, \eqref{eq:g6}, \eqref{eq:g7}
from the canonical divisor of $dx_1\wedge dx_2$ \textup{(}\cref{lem:dual}\textup{)}. The relations
\eqref{eq:g8} and \eqref{eq:g9} are algebraic consequences.

By \cref{lem:canonical}\ref{lem:canonical:a} and \cref{lem:common}\ref{lem:common:b}, $\hL$ is a
tree of smooth rational curves with $\det\hL=-1$. The curve $\hL_\infty$ is what remains of $\hL$
after removing $\tD$ and $H$. It is connected, because $\tD\cup H$ meets it in one point
\textup{(}\cref{rem:independence}\textup{)}.

\emph{\eqref{eq:g1}.} By \cref{lem:canonical}\ref{lem:canonical:main},
\cref{lem:local-boundary}\ref{lem:local-boundary:e} applies to $W_Q$ with $C=\tL_1$,
$C'=\tL_2$ and $N'=n_1\iota_Q=n_2m_2$, and its chain is $\tilde\gamma_Q$. Hence
$\tilde d_Q=n_1n_2d_Q/(n_1\iota_Q)=n_1n_2d_Q/(n_2m_2)$, that is,
$\tilde d_Q/d_Q=n_2/\iota_Q=n_1/m_2$. By \cref{lem:canonical}\ref{lem:canonical:p}, the curve
$C_p$ of \cref{lem:local-boundary}\ref{lem:local-boundary:d} is $\tL_2$, and the chain $\Lambda$
there is the chain $\Lambda$ of $\Psi_A$. So $\Psi_A$ is attached at $z_p$, and
$\iota_{z_p}=\iota_\Lambda$. That lemma gives $d_\Lambda=n/\iota_\Lambda=n_2/m$.

\emph{\eqref{eq:g2}.} We use \cref{prop:O-det-ratio}. First, take $\hf\colon\hX\to X$, the curve
$L$ and its component $L_1$. Then $\hf^{-1}(L)=\hL_\infty$, and the only component mapped onto
$L_1$ is $\tL_1$ by \ref{ass:F2}. We have $\det(\hL_\infty\setminus\tL_1)=\Pi_1\tilde d_1'$,
$\det\hL_\infty=d_\infty$, $\det(L\setminus L_1)=d_Rd_D$ and $\det L=-1$
\textup{(}\cref{prop:O-proclaim}\ref{prop:O-proclaim:a}\textup{)}. So
\begin{equation}\label{eq:g2a}
  -\frac{\Pi_1\tilde d_1'}{d_\infty}=\frac{n_1}{m_1}\cdot d_Rd_D ,
\end{equation}
and $d_\infty\ne0$. Next, let $W_0'$ be the preimage in $\hX$ of the connected component $W_0$ of
$\bar f^{-1}(V_B)$ that contains the point of $\tD$ over $p$. Then $\hf\colon W_0'\to V_B$ is proper. The curve
$\hf^{-1}(B)\cap W_0'$ is the branch $\tilde B$ of $\hL_\infty$ at $\tL_1$ that contains $\tL_2$.
Indeed, $\tilde B$ is connected, contains no component mapped onto $L_1$ and contains a point
over $p_Q$, so its image lies in $B$. Conversely, $\hf^{-1}(B)\cap W_0'$ is connected and does not
contain $\tL_1$, so it lies in one branch. The only component of $\tilde B$ mapped onto $L_2$ is
$\tL_2$ \textup{(}\cref{lem:canonical}\ref{lem:canonical:main}\textup{)}. We have
$\det(\tilde B\setminus\tL_2)=\tilde d_Q\Pi_2d_\Lambda$, $\det\tilde B=\tilde d_1'$,
$\det(B\setminus L_2)=d_Qd_2$ and $\det B=1$. So
\begin{equation}\label{eq:g2b}
  \frac{\tilde d_Q\Pi_2d_\Lambda}{\tilde d_1'}=\frac{n_2}{m_2}\cdot d_Qd_2 .
\end{equation}
With \eqref{eq:g1}, \eqref{eq:g2b} gives $\tilde d_1'=n_1\Pi_2/(md_2)$, and then \eqref{eq:g2a} gives
the formula for $d_\infty$.

\emph{\eqref{eq:g3} and \eqref{eq:g5}.} Apply \cref{lem:det}\ref{lem:det:c} to the vertices
$\tL_1$ and $\tL_2$ of $\hL_\infty$, across the chain $\tilde\gamma_Q$. The determinants of the
branches of $\hL_\infty$ at $\tL_1$ are $\tilde d_1'$ \textup{(}toward $\tL_2$\textup{)} and those of
the twigs, with product $\Pi_1$. Those at $\tL_2$ are $d_T$ \textup{(}toward $\tL_1$, because the branch
$\Psi_T$ lies in $\hL_\infty$\textup{)}, those of the twigs, with product $\Pi_2$, and $d_\Lambda$.
This gives \eqref{eq:g3}. Next, apply \cref{lem:det}\ref{lem:det:c} to the vertices $\tL_2$ and
$\tD$ of $\hL$, across the chain $\Lambda$. The determinants of the branches at $\tL_2$ are $d_A$
\textup{(}the branch containing $\Lambda$\textup{)}, $d_T$ and those of the twigs. Those at $\tD$
are $d_\infty$ \textup{(}the branch containing $\Lambda$ is $\hL_\infty$\textup{)} and $d_H$. As
$\det\hL=-1$, we get $-d_\Lambda=d_Ad_\infty-d_T\Pi_2d_H$, which is \eqref{eq:g5}. Both formulas also
hold when $\Lambda$ or $H$ is empty.

\emph{\eqref{eq:g4}, \eqref{eq:g6} and \eqref{eq:g7}.} Let $K_{\hX}$ be the divisor on $\hX$ of the
$2$-form $dx_1\wedge dx_2$. It is supported on $\hL$, so $K_{\hX}=\sum o(C)C$, where $o(C)$ is the
order of $dx_1\wedge dx_2$ along $C$. For a component $C$ of
$\hL$, $(K_{\hX}+\hL)\cdot C=(-2-C^2)+(C^2+\operatorname{val}C)=\operatorname{val}C-2$, by the adjunction
formula \cite[Chapter~V, Proposition~1.5]{Hartshorne1977}. So
$K_{\hX}+\hL=\sum_C(\operatorname{val}C-2)\,C^*$, and by \cref{lem:dual} the coefficient at a component
$C'$ is
\[
  o(C')+1=\sum_C(\operatorname{val}C-2)\,\ell(C,C').
\]
By \cref{prop:O-canonical} and \cref{lem:orders}, the left-hand side is $n$ for $C'=\tD$,
$n_2(o_X(L_2)+1)=n_2\kappa$ for $C'=\tL_2$, and $n_1(o_X(L_1)+1)=-n_1(d_R+d_D)$ for $C'=\tL_1$. By
\cref{lem:canonical}, the components of valency different from $2$ are the following. The curve
$\tL_1$ has valency $|I_R|+|I_D|+k_Q+1=m_1+2$, where $k_Q=m_1-\iota_Q$
\textup{(}\cref{lem:canonical}\ref{lem:canonical:c}\textup{)}.
The curve $\tL_2$ has valency $|I_2|+2=\iota_\Lambda+2$. The ends of the $m_1+1$ twigs at $\tL_1$ and of the $|I_2|$ twigs at
$\tL_2$ have valency $1$, and so has the end of $\Psi_A$, which is the end of $H$, or $\tD$ if $H$
is empty. The values of $\ell$ are given in the table below, counting a twig of
determinant $1$ at a point $z$ over $p_Q$ among the twigs at $\tL_1$, with $\tilde d_z=1$.
\begin{center}
\begin{tabular}{lccc}
\toprule
$C$ & $\ell(C,\tD)$ & $\ell(C,\tL_2)$ & $\ell(C,\tL_1)$\\
\midrule
$\tL_1$ & $\Pi_1\Pi_2d_H$ & $\Pi_1\Pi_2d_A$ & $\Pi_1d_{\mathrm{dic}}$\\
$\tL_2$ & $d_T\Pi_2d_H$ & $d_T\Pi_2d_A$ & $\Pi_1\Pi_2d_A$\\
end of the twig at $z\in\tL_1$ & $\Pi_1\Pi_2d_H/\tilde d_z$ &
$\Pi_1\Pi_2d_A/\tilde d_z$ & $\Pi_1d_{\mathrm{dic}}/\tilde d_z$\\
end of the twig at $z\in I_2$ & $d_T\Pi_2d_H/\tilde d_z$ &
$d_T\Pi_2d_A/\tilde d_z$ & $\Pi_1\Pi_2d_A/\tilde d_z$\\
end of $\Psi_A$ & $d_\infty$ & $d_T\Pi_2$ & $\Pi_1\Pi_2$\\
\bottomrule
\end{tabular}
\end{center}
If $H$ is empty, the end of $\Psi_A$ is $\tD$, and $\ell(\tD,\tD)=\det(\hL\setminus\tD)=d_\infty$. The sum
of $1/\tilde d_z$ over the points $z$ of $\tL_1$ where a twig is attached is $m_1/d_R+m_1/d_D+k_Q$, and $m_1-k_Q=\iota_Q$. The sum
of $1/\tilde d_z$ over $z\in I_2$ is $m_2/d_2$. With \cref{lem:count}\ref{lem:count:b}, the
three sums are
\begin{align*}
  o(\tD)+1&=\Pi_1\Pi_2d_H\bigl(\iota_Q-\tfrac{m_1}{d_R}-\tfrac{m_1}{d_D}\bigr)
     +d_T\Pi_2d_H\bigl(\iota_\Lambda-\tfrac{m_2}{d_2}\bigr)-d_\infty\\
     &=-d_H\Pi_2\fu+d_Hd_T\fw-d_\infty,\\
  o(\tL_2)+1&=-d_A\Pi_2\fu+d_A d_T\fw-d_T\Pi_2,\\
  o(\tL_1)+1&=-d_{\mathrm{dic}}\fu+\Pi_1d_A\fw-\Pi_1\Pi_2 .
\end{align*}

\emph{\eqref{eq:g8}.} Substitute \eqref{eq:g1} and \eqref{eq:g2} in \eqref{eq:g3} and multiply
the result by $md_2\iota_Q/(n_2\Pi_2)$. This gives $m_2d_T=\Pi_1d_2\iota_Q-\fc d_Q$. Now put
$d_Q=\kappa+d_2(d_R+d_D)$ and use \cref{lem:count}\ref{lem:count:b} and
\[
  \fc d_2(d_R+d_D)=d_2\Pi_1(m_1/d_R+m_1/d_D) .
\]

\emph{\eqref{eq:g9}.} Write \eqref{eq:g4} as $-d_\infty=n+d_H\Pi_2\fu-d_Hd_T\fw$. Multiply it by $\Pi_2$ and
\eqref{eq:g5} by $\fw$, and subtract the second from the first:
\[
  -d_\infty(\Pi_2-d_A\fw)=\Pi_2n-\fw d_\Lambda+d_H\Pi_2^2\fu .
\]
By assumption, $\Pi_2-d_A\fw=1$. By \eqref{eq:g1}, $n=d_\Lambda \iota_\Lambda$, and by
\cref{lem:count}\ref{lem:count:b}, $\Pi_2\iota_\Lambda-\fw=\Pi_2m_2/d_2$. Hence
$-d_\infty=d_\Lambda\Pi_2m_2/d_2+d_H\Pi_2^2\fu$. By \eqref{eq:g2}, $-d_\infty=\fc\Pi_2/(md_2)$, and by \eqref{eq:g1}
and \cref{lem:canonical}\ref{lem:canonical:main}, $d_\Lambda m_2=n_2m_2/m=n_1\iota_Q/m$. Substituting
and multiplying by $md_2/\Pi_2$ gives \eqref{eq:g9}.
\end{proof}

\subsection{The line at infinity and the branches at \texorpdfstring{$\tL_2$}{L2}}\label{subsec:line-branch}

Let $(x_1,x_2)$ be polynomial coordinates of the domain. Compactifications of $F$ that are regular
with respect to $(x_1,x_2)$ exist by \cref{lem:common}\ref{lem:common:a}. By
\cref{lem:domination}, each of them is obtained from $\hX$ by blow-ups at points of the boundary,
so \cref{lem:common}\ref{lem:common:c}--\ref{lem:common:e} apply to it with $\hX$ in place of
$\tX$.

\begin{proposition}\label{prop:line-branch}
Let $F$ be an Orevkov map, $(x_1,x_2)$ polynomial coordinates of the domain, and
$(\tX',X,f')$ a compactification of $F$ that is regular with respect to $(x_1,x_2)$. Then the
proper transform $\tl$ of the line at infinity lies in the branch of $\tL'$ at $\tL_2$ that
contains $\tD$, that is, in the total transform of $\Psi_A$.
\end{proposition}

\begin{proof}
The idea is that each of the other positions of $\tl$ forces enough twigs of determinant $1$,
by \cref{lem:common}\ref{lem:common:e}, to contradict the relations of \cref{lem:general}.
Suppose that $\tl$ does not lie in the total transform of $\Psi_A$. This total transform is a branch
at $\tL_2$ of determinant $d_A$ \textup{(}\cref{lem:common}\ref{lem:common:c}\textup{)}, so $d_A\ge1$
by \cref{lem:common}\ref{lem:common:d}. By \cref{lem:common}\ref{lem:common:c}, there are three
possible positions of $\tl$. In case \textup{(P1)}, $\tl$ lies in the total transform of a twig
at $\tL_2$. In case \textup{(P2)}, $\tl=\tL_2$, or $\tl$ lies in a branch at $\tL_2$ that
consists of exceptional curves over a point of $\tL_2$. In case \textup{(P3)}, $\tl$ lies in the
total transform of $\Psi_T$.

\emph{Cases \textup{(P1)} and \textup{(P2)}.} Here, $\tl$ lies in the total transform of the dicritical
branch. So no twig at $\tL_1$ contains $\tl$, and by \cref{lem:common}\ref{lem:common:e} at most
one of them has determinant different from $1$. Hence $\fu=1$
\textup{(}\cref{lem:count}\ref{lem:count:c}\textup{)}. The total transform of $\Psi_T$ does not
contain $\tl$, so $d_T\ge1$. By \eqref{eq:g4}, $-d_\infty=n+d_H\Pi_2-d_Hd_T\fw$. By \eqref{eq:g5}, $d_A\ge1$,
$d_\infty<0$ by \eqref{eq:g2}, and $d_\Lambda\le n$, we have $-d_\infty\le-d_\infty d_A=d_\Lambda-d_T\Pi_2d_H\le n-d_T\Pi_2d_H$.
Together, as $d_H>0$ \textup{(}\cref{lem:a-positive}\textup{)},
$\Pi_2(1+d_T)\le d_T\fw$, that is,
\begin{equation}\label{eq:P12}
  \sum_{z\in I_2}\Bigl(1-\frac1{\tilde d_z}\Bigr)\ge1+\frac1{d_T}>1 .
\end{equation}
Apply \cref{lem:common}\ref{lem:common:e} at $\tL_2$. If $\tl=\tL_2$, all branches at $\tL_2$
have determinant $1$. Otherwise, at most one of the branches at $\tL_2$ that do not contain $\tl$
has determinant different from $1$. These branches are $\Psi_T$, $\Psi_A$ and all the twigs except, in case
\textup{(P1)}, the one that contains $\tl$. So either at most one $\tilde d_z$ with $z\in I_2$ is different from $1$,
or exactly two are and $d_T=1$. In the first case, the left-hand side of \eqref{eq:P12} is less than
$1$. In the second, it is less than $2=1+1/d_T$. Both are contradictions.

\emph{Case \textup{(P3)}.} The twigs at $\tL_2$ and $\Psi_A$ do not contain $\tl$, so at most one of
their determinants is different from $1$. Either $d_A=1$ and at most one twig has determinant
different from $1$, or $d_A\ge2$ and all the twigs have determinant $1$. In both cases,
$d_A\fw-\Pi_2=-1$ by \cref{lem:count}\ref{lem:count:d}, and \eqref{eq:g9} gives
\begin{equation}\label{eq:star}
  \fc-n_1\iota_Q=d_Hmd_2\Pi_2\,\fu .
\end{equation}

If $\fu=1$, the right-hand side of \eqref{eq:star} is positive, as $d_H>0$
\textup{(}\cref{lem:a-positive}\textup{)}, so $\fc>n_1\iota_Q\ge \iota_Q$. This
contradicts \cref{lem:count}\ref{lem:count:c}, by which $\fu=1$ holds only if at most one twig at
$\tL_1$ over $p_R$ and $p_D$ has determinant different from $1$, and then $\fc\le \iota_Q$.

Let $\fu\ne1$. By \cref{lem:count}\ref{lem:count:c}, at least two of the twigs at $\tL_1$ over
$p_R$ and $p_D$ have determinant different from $1$. By \cref{lem:common}\ref{lem:common:e},
$\tl\ne\tL_1$, and at most one of the branches at $\tL_1$ that do not contain $\tl$ has
determinant different from $1$. Hence $\tl$ lies in the total transform of the twig attached at a
point $z$ over $p_R$ or $p_D$ with $\tilde d_z\ge2$, and exactly one other twig, attached at $z'$,
has $\tilde d_{z'}\ge2$. The dicritical branch, which does not contain $\tl$, has determinant
$d_{\mathrm{dic}}=1$. By \cref{lem:count}\ref{lem:count:c}, $\Pi_1=\tilde d_z\tilde d_{z'}$ and
$\fu=\tilde d_z+\tilde d_{z'}-\tilde d_z\tilde d_{z'}$. By \eqref{eq:g7} and $d_A\fw-\Pi_2=-1$,
$d_{\mathrm{dic}}\fu=n_1(d_R+d_D)-\Pi_1$. With $d_{\mathrm{dic}}=1$, this gives
\[
  \tilde d_z+\tilde d_{z'}=n_1(d_R+d_D) .
\]
The determinant of a twig over $p_R$ divides $d_R$, and that of a twig over $p_D$ divides $d_D$.
Suppose that both twigs lie over $p_R$. Then $\tilde d_z+\tilde d_{z'}\le2d_R<2(d_R+d_D)$, so $n_1=1$
and $\tilde d_z+\tilde d_{z'}=d_R+d_D$. If one of the two is $d_R$, the other is $d_D$. Then $d_D$
divides $d_R$, and $\gcd(d_R,d_D)=1$ \eqref{eq:coprime} gives $d_D=1$, which contradicts
$\tilde d_z,\tilde d_{z'}\ge2$. If neither is $d_R$, each is at most $d_R/2$, and their sum is less than
$d_R+d_D$. The same argument excludes that both lie over $p_D$. So one lies over $p_R$ and one
over $p_D$, and $\tilde d_z+\tilde d_{z'}\le d_R+d_D\le n_1(d_R+d_D)$ with equality. Hence $n_1=1$,
$\{\tilde d_z,\tilde d_{z'}\}=\{d_R,d_D\}$ and $d_R,d_D\ge2$. Then $\fc=m_1$, and
$\fu=1-(d_R-1)(d_D-1)<0$, because $d_R=d_D=2$ is excluded by $\gcd(d_R,d_D)=1$. Now,
\eqref{eq:star} gives $m_1-\iota_Q=d_Hmd_2\Pi_2\fu<0$, which contradicts $m_1-\iota_Q\ge0$
\textup{(}\cref{lem:canonical}\ref{lem:canonical:copies}\textup{)}.
\end{proof}

\begin{corollary}\label{cor:leaves}
Let $F$ be an Orevkov map.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{cor:leaves:a} At most one of the twigs of $\hL$ at $\tL_1$ over $p_R$ and $p_D$ has
determinant different from $1$. Hence $\fu=1$ and $\fc\le \iota_Q$.
\item\label{cor:leaves:b} Exactly one of the twigs of $\hL$ at $\tL_2$ has determinant different
from $1$, and $d_T=1$.
\end{enumerate}
\end{corollary}

\begin{proof}
Choose polynomial coordinates of the domain and a compactification $(\tX',X,f')$ that is regular
with respect to them. By \cref{prop:line-branch}, $\tl$ lies in the total transform of $\Psi_A$.

\ref{cor:leaves:a} The curve $\tl$ lies in the total transform of the dicritical branch, and
$\tl\ne\tL_1$. Apply \cref{lem:common}\ref{lem:common:e} at $\tL_1$ and
\cref{lem:count}\ref{lem:count:c}.

\ref{cor:leaves:b} The total transform of $\Psi_T$ and the twigs at $\tL_2$ do not contain $\tl$, and
$\tl\ne\tL_2$. So $d_T\ge1$ \textup{(}\cref{lem:common}\ref{lem:common:d}\textup{)}, and at most one
of the numbers $d_T$ and $\tilde d_z$ \textup{(}$z\in I_2$\textup{)} is different from $1$
\textup{(}\cref{lem:common}\ref{lem:common:e}\textup{)}. Suppose that $\tilde d_z=1$ for all $z\in I_2$.
Then $\Pi_2=1$ and $\fw=0$, so $d_A\fw-\Pi_2=-1$, and \eqref{eq:g9} and \ref{cor:leaves:a} give
$\fc-n_1\iota_Q=d_Hmd_2>0$, since $d_H\ge1$ \textup{(}\cref{lem:a-positive}\textup{)}. This contradicts
$\fc\le \iota_Q\le n_1\iota_Q$. So exactly one $\tilde d_z$ with $z\in I_2$ is different from $1$, and then $d_T=1$.
\end{proof}

\begin{proof}[Proof of \cref{prop:shape}]
By \cref{lem:canonical}\ref{lem:canonical:a}, $(\hX,X,\hf)$ is a compactification of $F$ that
satisfies \ref{ass:F1} and \ref{ass:F2}. By \cref{cor:leaves}\ref{cor:leaves:a}, we can choose the
names $\gR$ and $\gD$ so that the twig at $\tL_1$ of determinant different from $1$, if there is
one, lies over $p_D$. Then all the points of $\tL_1$ over $p_R$ have the index $d_R$. Let
$k_R=|I_R|$ be their number. Over $p_D$, all the points but at most one have the index $d_D$. Let
$\iota_D$ be the index of the remaining point, or of any of the points if there is none. Let $\tilde d_D=d_D/\iota_D$ be the determinant of the twig at this point, and let $k_D=|I_D|-1$.
With \cref{lem:canonical}\ref{lem:canonical:leaves},\,\ref{lem:canonical:copies}, this gives
\ref{ass:F3} and \ref{ass:F4}. Item \ref{ass:F5} is
\cref{lem:canonical}\ref{lem:canonical:main}. The ramification index at the point over $q_Q$ is
$m_2$, because this is the only point of $\tL_2$ over $q_Q$. By
\cref{cor:leaves}\ref{cor:leaves:b}, exactly one point of $\tL_2$ over $q_2$ has an index $\iota_2$
different from $d_2$. The twig there has the determinant $\tilde d_2=d_2/\iota_2\ge2$, and the other
points, $k_2=|I_2|-1$ in number, have the index $d_2$ and carry twigs of determinant $1$.
With \cref{lem:canonical}\ref{lem:canonical:d},\,\ref{lem:canonical:p}, this gives \ref{ass:F6}.
Item \ref{ass:F7prime} is \cref{lem:canonical}\ref{lem:canonical:d},\,\ref{lem:canonical:e}.
\end{proof}

From now on, for an Orevkov map, the labeling $\gR$, $\gD$ is chosen as in \cref{prop:shape}, and the
coordinates $(u,v)$ of the range, hence $P$ and $Q$, accordingly
\textup{(}\cref{subsec:range}\textup{)}.

\begin{definition}\label{def:data}
The \emph{numerical data} of an Orevkov map are the topological degree $N$ and the following
integers, attached to the minimal compactification $(\hX,X,\hf)$.
\begin{itemize}
\item $n$, $m$, $d_H$ in \ref{ass:F1}; $n_1$, $m_1$ in \ref{ass:F2}; $k_R$, $\iota_D$, $k_D$, $\iota_Q$,
$k_Q$ in \ref{ass:F3}; $n_2$, $m_2$ in \ref{ass:F5}; $\iota_2$, $k_2$, $\iota_\Lambda$ in \ref{ass:F6}.
\item The determinants $d_R$, $d_D$, $d_2'$, $d_2$, $d_Q$ of $\gR$, of $\gD$, of the branch of
$L$ at $L_2$ containing $L_1$, of $\gtwo$, and of $\gQ$ (\cref{subsec:range}).
\item The determinants $\tilde d_D$, $\tilde d_2$, $\tilde d_Q$ in \ref{ass:F4}, \ref{ass:F6}, \ref{ass:F5}.
\item The determinant $\tilde d_1'$ of the branch of $\hL_\infty$ at $\tL_1$ that contains $\tL_2$,
and the determinant $d_\Lambda$ of the chain $\Lambda$ between $\tL_2$ and $\tD$, both in
\ref{ass:F7prime}.
\item The determinant $d_\infty=\det\hL_\infty$.
\end{itemize}
\end{definition}

\Cref{tab:orevkov-names} gives Orevkov's names, which the relations below follow in their numbering.

\begin{table}[tbp]
\small
\begin{tabular}{@{}ll@{}}
\toprule
This paper & Orevkov \cite{Orevkov2001}\\\midrule
$d_R$ & $R_1$\\
$d_D$ & $D_1$\\
$d_2'$ & $R_2$\\
$d_2$ & $D_2$\\
$d_Q$ & $Q_2$\\
$\tilde d_D$ & $\widetilde{D}_1$\\
$\tilde d_2$ & $\widetilde{D}_2$\\
$\tilde d_Q$ & $\widetilde{Q}_2$\\
$\tilde d_1'$ & $\widetilde{S}_1^\infty$\\
$d_\Lambda$ & $\widetilde{S}_2^\infty$\\
$d_H$ & $a$\\
$-d_\infty$ & $x$\\
$\iota_D$ & $d_1$\\
$\iota_2$ & $d_2$\\
$\iota_Q$ & $m_1'$\\
$\iota_\Lambda$ & $m_2'$\\
$k_R$ & $k_0$\\
$k_D$ & $k_1$\\
$k_Q$ & $k_1'$\\
\bottomrule
\end{tabular}
\caption{The numerical data and Orevkov's names for them.}
\label{tab:orevkov-names}
\end{table}

In \cite[Fig.~6]{Orevkov2001}, the determinants $d_T$ and $d_A$ of \cref{subsec:shape-notation} are printed at $\tL_2$ on the edges toward $\tL_1$
and toward $\tD$. They are not part of the numerical data, and \cref{prop:relations} shows that
$d_T=1$ and $d_A\le0$.

\begin{lemma}\label{lem:dictionary}
Let $F$ be an Orevkov map, with the labeling $\gR$, $\gD$ of \cref{prop:shape}. Then the
numbers of \cref{subsec:shape-notation} and the numerical data satisfy $|I_R|=k_R$, $|I_D|=k_D+1$,
$|I_2|=k_2+1$ and
\begin{equation}\label{eq:dictionary}
  \Pi_1=\tilde d_D,\qquad \Pi_2=\tilde d_2,\qquad \fu=1,\qquad \fw=\tilde d_2-1,\qquad \fc=\frac{k_R}{\iota_D} .
\end{equation}
\end{lemma}

\begin{proof}
By \ref{ass:F3}, $\tL_1$ has $k_R$ points over $p_R$ and $k_D+1$ points over $p_D$, and by
\ref{ass:F6}, $\tL_2$ has $k_2+1$ points over $q_2$. By \ref{ass:F4}, the twigs at these points
of $\tL_1$ have determinant $1$, except one of determinant $\tilde d_D$. Hence $\Pi_1=\tilde d_D$, and
$\fu=1$ by \cref{lem:count}\ref{lem:count:c}. By \ref{ass:F6}, the twigs at $\tL_2$ have
determinant $1$, except one of determinant $\tilde d_2$. Hence $\Pi_2=\tilde d_2$ and $\fw=\tilde d_2-1$ by
\cref{lem:count}\ref{lem:count:d}, also when $\tilde d_2=1$. Finally, $m_1=k_Rd_R$ by \ref{ass:F3},
since the indices over $p_R$ add up to $m_1$, and $d_D=\iota_D\tilde d_D$
\textup{(}\cref{lem:canonical}\ref{lem:canonical:leaves}\textup{)}. Hence
$\fc=\tilde d_Dk_Rd_R/(d_Rd_D)=k_R/\iota_D$.
\end{proof}

\begin{remark}[The choice of the compactification]\label{rem:independence}
The first sentence of \ref{ass:F1} is condition
\ref{ass:class:dic} of \cref{ass:class}, and the first sentence of \ref{ass:F2} is condition
\ref{ass:class:L1}. Indeed, the components of $\tL$ on which $f$ is not constant are the proper transforms
of the curves of $\bar X\setminus\Cd$ \textup{(}\cref{lem:Xbar}\textup{)}. So these two
sentences hold for one compactification of $F$ if and only if they hold for all. The rest of
\ref{ass:F1} depends on the compactification. For instance, if $H$ is not empty and a point of
$\tD$ that lies on no other component of $\tL$ is blown up, then $\tD$ is no longer an end of
$\tL_{FC}$. If \ref{ass:F1} and \ref{ass:F7prime} hold, then $\tL$ consists of $\tL_\infty$, of
$\tD$ and of $H$. The curve $\tL_\infty$ is connected, because $\tL$ is a tree
\textup{(}\cref{lem:common}\ref{lem:common:b}\textup{)} and $\tD\cup H$ meets $\tL_\infty$ in one
point. The branch of $\tL$ at $\tL_2$ that contains $\tD$ is $\Lambda\cup\tD\cup H$.

Let $(\tX,X,f)$ be any compactification of $F$ that satisfies \ref{ass:F1}--\ref{ass:F6} and
\ref{ass:F7prime}, with the labeling $\gR$, $\gD$ of \cref{prop:shape}. Then the numbers computed on
$\tX$ as in \cref{def:data} are the numerical data, which \cref{def:data} attaches to $\hX$. The
ramification indices and the degrees are those of curves of
$\bar X$ \textup{(}\cref{subsec:domain}\textup{)}. By \cref{lem:domination}, $\tX$ is
obtained from $\hX$ by blow-ups at points of the boundary. The determinants of the twigs, of
$\tilde\gamma_Q$ and of $\Lambda$ are given by \cref{lem:toric}\ref{lem:toric:b}, in which the
resolution is arbitrary. The determinant of $H$ is the same in $\tX$ and in $\hX$
\textup{(}\cref{lem:canonical}\ref{lem:canonical:H}\textup{)}. Finally, $\tL_\infty$ is the total
transform of $\hL_\infty$. As \ref{ass:F4} allows no further branches at $\tL_1$, the branch of
$\tL_\infty$ at $\tL_1$ that contains $\tL_2$ is the total transform of the corresponding branch of
$\hL_\infty$. So $d_\infty$ and $\tilde d_1'$ are the same, by \cref{lem:det}\ref{lem:det:d}. The same
argument shows that the determinants $d_T$ and $d_A$ of the branches $\Psi_T$ and $\Psi_A$
\textup{(}\cref{lem:canonical}\ref{lem:canonical:d}\textup{)} can be computed on $\tX$.
\end{remark}

\begin{remark}[The labeling of the two twigs]\label{rem:naming}
By \cref{prop:shape}, at most one of the twigs of $\hL$ at $\tL_1$ over the two twigs of $L$ at
$L_1$ has determinant different from $1$. If there is one, \ref{ass:F3} and \ref{ass:F4} require
that the twig of $L$ under it is called $\gD$. Then the names, the coordinates $(u,v)$ and the
numerical data are determined by $F$, and $\tilde d_D\ge2$. If there is none, then $\tilde d_D=1$, both
choices of the names satisfy \ref{ass:F3} and \ref{ass:F4}, and $\iota_D=d_D$ for both choices. The
two choices give numerical data that differ by
\[
  (d_R,d_D,k_R,k_D)\longleftrightarrow(d_D,d_R,k_D+1,k_R-1)
\]
and by the exchange of $u$ and $v$, hence of $P$ and $Q$. The other numbers are the same. The
statements of this paper hold for either choice.
\end{remark}
\section{Orevkov's relations}\label{sec:relations}

Orevkov derives the following
relations between the numerical data from the shape of the boundary.

\begin{proposition}\label{prop:relations}
Let $F$ be an Orevkov map.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:relations:a} The numerical data satisfy the relations
\cite[(8)--(15)]{Orevkov2001}: the relations \eqref{eq:O8} and \eqref{eq:O9} of
\cref{lem:range-relations}, and
\begin{gather}
  d_\infty\tilde d_Q=\tilde d_1'-d_\Lambda\tilde d_D\tilde d_2 , \tag{Or10}\label{eq:O10}\\
  d_D=\iota_D\tilde d_D,\quad d_2=\iota_2\tilde d_2,\quad
  \frac{\tilde d_Q}{d_Q}=\frac{n_1}{m_2}=\frac{n_2}{\iota_Q},\quad
  d_\Lambda=\frac{n_2}{m}=\frac{n}{\iota_\Lambda} , \tag{Or11}\label{eq:O11}\\
  k_Rd_R=\iota_D+k_Dd_D=\iota_Q+k_Q=m_1,\qquad \iota_2+k_2d_2=m_2 , \tag{Or12}\label{eq:O12}\\
  \iota_Q=k_D+k_R;\qquad \iota_\Lambda=k_2+1 , \tag{Or13}\label{eq:O13}\\
  -\frac{\tilde d_D\tilde d_1'}{d_\infty}=\frac{n_1}{m_1}\cdot\frac{d_Rd_D}{1},\qquad
  \frac{\tilde d_2\tilde d_Qd_\Lambda}{\tilde d_1'}=\frac{n_2}{m_2}\cdot\frac{d_Qd_2}{1} , \tag{Or14}\label{eq:O14}\\
  -d_\infty=d_H+n . \tag{Or15}\label{eq:O15}
\end{gather}
\item\label{prop:relations:D2} $\tilde d_2\ge2$.
\item\label{prop:relations:T} The branch of $\hL$ at $\tL_2$ that contains $\tL_1$ has
determinant $d_T=1$.
\item\label{prop:relations:kappa} $\kappa=d_Q-d_2(d_R+d_D)\le-1$. The determinant $d_A$ of the
branch of $\hL$ at $\tL_2$ that contains $\tD$ is
\[
  d_A=-\tilde d_2-n_2\kappa=\frac{d_\Lambda-d_H\tilde d_2}{n+d_H}\le0 .
\]
\end{enumerate}
\end{proposition}

With \cref{lem:range-relations}, this is the full statement of \cref{thm:shape}\ref{thm:shape:b}.

\begin{lemma}\label{lem:positive}
The numerical data of an Orevkov map other than $d_\infty$ are positive integers, and $d_\infty$ is a
negative integer. Moreover, $k_D\ge1$, $k_Q\ge1$, $k_2\ge1$, $d_R\ge2$, $d_D\ge2$ and $d_\infty\le-2$.
\end{lemma}

The relations follow from those of \cref{lem:general} through the dictionary of \cref{lem:dictionary},
once \cref{cor:leaves} has fixed the pattern of the twigs.

\begin{proof}[Proof of \cref{prop:relations}]
\ref{prop:relations:D2} and \ref{prop:relations:T} are \cref{cor:leaves}\ref{cor:leaves:b}, which says that the
twig at $\tL_2$ of determinant different from $1$ is the one of determinant $\tilde d_2$.

\ref{prop:relations:a} In \eqref{eq:O11}, the equalities $d_D=\iota_D\tilde d_D$ and $d_2=\iota_2\tilde d_2$
are the determinants of the twigs in
\cref{lem:canonical}\ref{lem:canonical:leaves},\,\ref{lem:canonical:d}, and the others are
\eqref{eq:g1}. For \eqref{eq:O12}, the ramification indices of $\hf|_{\tL_1}$ at the points over
one point of $L_1$ add up to the degree $m_1$. By \ref{ass:F3}, $k_Rd_R=\iota_D+k_Dd_D=\iota_Q+k_Q=m_1$.
In the same way, \ref{ass:F6} gives $\iota_2+k_2d_2=m_2$. The relation \eqref{eq:O13} is
\cref{lem:count}\ref{lem:count:a} with $|I_R|=k_R$, $|I_D|=k_D+1$ and $|I_2|=k_2+1$, and \eqref{eq:O14} consists of \eqref{eq:g2a} and
\eqref{eq:g2b}. By \eqref{eq:dictionary}, the relations \eqref{eq:g3} and \eqref{eq:g4} are
\begin{equation}\label{eq:withT}
  d_\infty\tilde d_Q=\tilde d_1'\,d_T-\tilde d_D\tilde d_2d_\Lambda,\qquad -d_\infty=d_H+n-d_H(d_T-1)(\tilde d_2-1) ,
\end{equation}
and $d_T=1$ gives \eqref{eq:O10} and \eqref{eq:O15}.

\ref{prop:relations:kappa} By \eqref{eq:dictionary} and $d_T=1$, \eqref{eq:g8} is
$k_R\kappa=-\iota_D(d_2+m_2)$, so $\kappa<0$. The relation \eqref{eq:g6} is
$n_2\kappa=-d_A\tilde d_2+d_A(\tilde d_2-1)-\tilde d_2=-d_A-\tilde d_2$, and \eqref{eq:g5} with \eqref{eq:O15} is
$(n+d_H)d_A=d_\Lambda-d_H\tilde d_2$. As $d_\Lambda\le n$ by \eqref{eq:g1} and $\tilde d_2\ge2$, we get
$(n+d_H)d_A\le n-2d_H<n+d_H$, and $d_A\le0$ because $d_A$ is an integer.
\end{proof}

\begin{proof}[Proof of \cref{lem:positive}]
The numbers $n$, $m$, $n_j$, $m_j$, $\iota_Q$, $\iota_\Lambda$, $\iota_D$, $\iota_2$ are ramification indices and degrees, and $k_R$
is the number of the points of $\tL_1$ over $p_R$. These numbers are at least $1$. The numbers $k_D$,
$k_Q$, $k_2$ are numbers of points, hence at least $0$. We have $d_H\ge1$
\textup{(}\cref{lem:a-positive}\textup{)}, and $d_R,d_D,d_Q\ge1$, $d_2\ge2$ by \eqref{eq:coprime}.
The numbers $\tilde d_D$, $\tilde d_2$, $\tilde d_Q$, $\tilde d_1'$, $d_\Lambda$ and $d_\infty$ are determinants, hence integers. The number $d_\infty$ is
negative and the others are positive, by \eqref{eq:O11} and by the formulas
\begin{equation}\label{eq:closed}
  \tilde d_1'=\frac{n_1}{m\iota_2},\qquad -d_\infty=\frac{k_R}{m\iota_D\iota_2}
\end{equation}
of \eqref{eq:g2} and \eqref{eq:dictionary}. By \eqref{eq:O15}, $-d_\infty=d_H+n\ge2$.

If $k_D=0$, then $\iota_D=k_Rd_R\ge k_R=-d_\infty m\iota_D\iota_2\ge2\iota_D$ by \eqref{eq:O12} and
\eqref{eq:closed}, a contradiction. Hence $k_D\ge1$.

If $d_R=1$, then $k_R=m_1$ by \eqref{eq:O12}, and $\iota_Q=k_R+k_D>m_1$ by \eqref{eq:O13}, which
contradicts $\iota_Q+k_Q=m_1$. Hence $d_R\ge2$.

If $d_D=1$, then $\iota_D=1$ and $m_1=1+k_D$ by \eqref{eq:O11} and \eqref{eq:O12}. So
$k_Q=m_1-\iota_Q=1-k_R$ by \eqref{eq:O13}, which forces $k_R=1$. Then $-d_\infty=1/(m\iota_2)\le1$ by
\eqref{eq:closed}, a contradiction. Hence $d_D\ge2$.

If $k_Q=0$, then $k_R+k_D=m_1=k_Rd_R$, so $k_D=k_R(d_R-1)$ and
$\iota_D=m_1-k_Dd_D=k_R\bigl(d_R-(d_R-1)d_D\bigr)$. As $d_D\ge2$ and $\iota_D\ge1$, this forces $d_R=1$,
which is excluded. Hence $k_Q\ge1$.

If $k_2=0$, then $\iota_\Lambda=1$ and $m_2=\iota_2$ by \eqref{eq:O13} and \eqref{eq:O12},
so $n=d_\Lambda=n_2/m$ and $n_2=n_1\iota_Q/m_2=n_1(k_R+k_D)/\iota_2$ by \eqref{eq:O11} and \eqref{eq:O13}.
Hence $n=n_1(k_R+k_D)/(m\iota_2)\ge n_1k_R/(m\iota_2)=-n_1\iota_Dd_\infty\ge-d_\infty=d_H+n$, a contradiction. So
$k_2\ge1$.

Finally, $d_2'\ge1$. By \eqref{eq:O10}, $-d_\infty\tilde d_Q<d_\Lambda\tilde d_D\tilde d_2$. Substituting \eqref{eq:closed}
and \eqref{eq:O11} gives $d_Q<d_Dd_2\iota_Q/k_R=d_Rd_Dd_2\cdot \iota_Q/m_1\le d_Rd_Dd_2$, and
$d_2'=d_Rd_Dd_2-d_Q$ by \eqref{eq:O9}.
\end{proof}

\begin{remark}[Comparison with the sources]\label{rem:sources}
The relations of \cref{prop:relations} are those printed in \cite[\S2.4]{Orevkov2001}. There, (9)
and (10) are attributed to the edge determinant formula \cite[Proposition~1.1]{Orevkov2001}, and
(11) to \cite[Proposition~1.6 and Corollary~1.7]{Orevkov2001}. The relation (12) is attributed to
the list of ramification indices read off Orevkov's figures, (13) to (12) and the Riemann--Hurwitz
formula, (14) to \cite[Proposition~1.2]{Orevkov2001}, and (15) to \cite[Propositions~1.4
and~2.2]{Orevkov2001}. The relation (8) is printed without a reference. The inequality $\tilde d_2\ge2$ and the
reason for the determinant $d_T=1$, which is printed in \cite[Fig.~4 and~6]{Orevkov2001}, are not given
there.

The numerical data of \cref{def:data} are Orevkov's numbers \cite[\S2.4]{Orevkov2001}.
He defines
$m_1'$ and $m_2'$ as the ramification index \textup{(}his ``branching
order''\textup{)} of $f|_{\tL_j}$ for $j=1,2$ at the point where $\tL_j$ meets the branch at $\tL_j$ that
contains $\tl$. He defines $\iota_D$ and $\iota_2$ in the same way, at the points of $\tL_1$ and
$\tL_2$ where the branches of determinants $\tilde d_D$ and $\tilde d_2$ are attached. He defines $\tilde d_Q$ as
the determinant of the part of $\tL\setminus(\tL_1\cup\tL_2)$ between $\tL_1$ and $\tL_2$. In every
regular compactification, the branch at $\tL_j$ that contains $\tl$ is the one that contains $\tD$
\textup{(}\cref{prop:line-position}\textup{)}. He reads the numbers from a
regular compactification that has the shape of Orevkov's figures. By \cref{rem:independence}, this gives
the same numbers. In \cite[Fig.~6]{Orevkov2001}, the proper transform of the line at infinity is
drawn as a vertex of the chain between $\tL_2$ and $\tD$. This is \ref{ass:F7}.

Orevkov \cite[Lemma~2.1]{Orevkov1986} states \cref{prop:F1} with the range compactified to
$\PP^1\times\PP^1$, and only indicates the proof of the linearity of the chain. Domrina
\cite[\S3, Statement~2]{Domrina2006} proves, without \ref{ass:F2}, that the ramification index is
$1$ at the points of $\tL_1$ over $p_Q$ other than $z_Q$
\textup{(}\cref{lem:canonical}\ref{lem:canonical:copies}\textup{)}, for meromorphic immersions of
$(+1)$-pairs with one dicritical component. The statement number is that of the Russian original.
\end{remark}

\begin{remark}[Coprimality at the twigs]\label{rem:leaf-coprime}
The numerical data of an Orevkov map satisfy $\gcd(n_1,\tilde d_D)=\gcd(n_2,\tilde d_2)=1$. Indeed, let $z$
be the point of $\tL_1$ of index $\iota_D$ over $p_D$ \ref{ass:F3}, and $W$ the
connected component of $\bar f^{-1}(V_D)$ over which it lies. By
\cref{lem:canonical}\ref{lem:canonical:leaves}, $W\to V_D$ has degree $n_1\iota_D$. We apply
\cref{lem:toric} to the fan $\mathbf v_0,\dots,\mathbf v_{r+1}$ of $V_D$
\textup{(}\cref{def:neighborhoods}\textup{)}, where $\mathbf v_0\wedge\mathbf v_{r+1}=d_D$. The map
ramifies with index $n_1$ along the curve of $W$ over $L_1$ \ref{ass:F2}, and
it is unramified along the curve over $E_{r+1}$, which lies neither in $L$ nor in $D$. So
$n_1\mathbf v_0$ generates $\Z\mathbf v_0\cap\Xi$, and $\mathbf v_{r+1}\in\Xi$. Choose
$\mathbf e\in\Z^2$ with $\Z^2=\Z\mathbf e\oplus\Z\mathbf v_{r+1}$. Then $\Xi=\Z n_1\iota_D\mathbf
e\oplus\Z\mathbf v_{r+1}$, as $\Xi$ has index $n_1\iota_D$, and the coefficient of $\mathbf e$ in
$\mathbf v_0$ is $\pm\mathbf v_0\wedge\mathbf v_{r+1}=\pm\iota_D\tilde d_D$. Hence, for an integer
$j$, $j\mathbf v_0\in\Xi$ if and only if $n_1$ divides $j\tilde d_D$. The
least such $j\ge1$ is $n_1/\gcd(n_1,\tilde d_D)$, and it equals $n_1$. The same argument at the point of
$\tL_2$ of index $\iota_2$ over $q_2$, with $V_2$, $n_2$ \ref{ass:F5} and
$d_2=\iota_2\tilde d_2$, gives $\gcd(n_2,\tilde d_2)=1$.

These conditions do not follow from the relations of \cref{prop:relations}. Among the solutions
of \eqref{eq:O8}--\eqref{eq:O15} in integers, positive except $d_\infty<0$, with $N\le120$, seven have degrees below
$125$ \textup{(}\cref{prop:degrees}\textup{)}, by the list of the solutions in
\cite[\S\PBtable]{PaperIV}. The conditions exclude three of them, with degrees
$(72,48)$, $(96,72)$ and $(108,24)$, and leave $(64,48)$, $(99,66)$, $(72,108)$ and $(112,80)$.

By the relations, the conditions are the first two of the coprimality theorem
\cite[Theorem~\PBcoprime]{PaperIV}, which proves them by another argument, on the determinants of
branches of a smaller compactification. In the notation of \cref{prop:relations}, these two conditions are
$\gcd(\tilde d_2,d_A)=\gcd(\tilde d_D,\tilde d_D\tilde d_2d_A-\tilde d_Q)=1$. By \cref{prop:relations}\ref{prop:relations:kappa},
$d_A=-\tilde d_2-n_2\kappa$, and $\kappa\equiv d_Q\equiv-d_2'\pmod{d_2}$ by \eqref{eq:O9}. As
$\gcd(d_2,d_2')=1$ by \eqref{eq:O8}, we get $\gcd(\tilde d_2,d_A)=\gcd(\tilde d_2,n_2)$. Multiplying
\eqref{eq:O10} by $m\iota_2$ and using \eqref{eq:O11} and \eqref{eq:closed} gives
$-d_\infty m\iota_2\tilde d_Q=n_2\iota_2\tilde d_D\tilde d_2-n_1$. By \eqref{eq:O12} and \eqref{eq:closed},
$-d_\infty m\iota_2d_R=1+k_D\tilde d_D$, so $d_\infty m\iota_2$ is prime to $\tilde d_D$. Hence
$\gcd(\tilde d_D,\tilde d_D\tilde d_2d_A-\tilde d_Q)=\gcd(\tilde d_D,\tilde d_Q)=\gcd(\tilde d_D,n_1)$.
\end{remark}
\section{Orevkov's assumption}\label{sec:star}

The following theorem shows that, for Keller maps and given the other two conditions of
\cref{ass:class}, Orevkov's assumption that some component of $L$ is unsplit is equivalent to
condition \ref{ass:class:L1}.

\begin{theorem}[Orevkov's assumption]\label{thm:star}
Let $F$ be a Keller map with exactly one dicritical component whose branch curve has one place
at infinity and two characteristic pairs there. Then every component of $L$ other than $L_1$ and
the components of the two twigs $\gR$ and $\gD$ of $L$ at $L_1$ is split under $F$. In particular, $F$ is an Orevkov map if and only if some component of $L$ is
unsplit under $F$.
\end{theorem}

This section proves \cref{thm:star} and \cref{cor:star-compactifications}. The main step is that
$L_2$ is split.

\subsection{Unsplit curves and the curves next to them}\label{subsec:star-curves}

We show that a curve that is unsplit forces the curves of $L$ that meet it, or its image, to be
unsplit.

\begin{lemma}\label{lem:blowup-unsplit}
Let $F$ be a Keller map whose branch curve $D$ has one place at infinity and two characteristic
pairs there. Let $X'\to X$ be a composition of blow-ups at points of $L$ and at points infinitely
near to them, and $L'=X'\setminus\Cr$. We say that a component $E$ of $L'$ is unsplit if exactly
one curve of the normalization of $X'$ in the function field of the domain lies over $E$. If a
component $E$ of $L'$ is unsplit, then every component of $L$ that contains the image of $E$ in
$X$ is unsplit under $F$.
\end{lemma}

\begin{proof}
The idea is that of \cref{lem:derived}. Near the exceptional curve of one blow-up, the
normalization is a covering of toric surfaces. Each of its connected components contains one
curve over the exceptional curve and one germ over each component of the complement of $\Cr$
through the center.

For a smooth projective surface $J$ that contains the range $\Cr$ as an open subset, let $\bar J$
be the normalization of $J$ in $\C(x_1,x_2)$. We say that a component of $J\setminus\Cr$ is
unsplit if exactly one curve of $\bar J$ lies over it. For $J=X$, this is the notion of
\cref{subsec:class}, and for $J=X'$ that of the statement.

\emph{Claim 1 \textup{(}proper transforms\textup{)}.} Let $J'\to J$ be a morphism of such surfaces
that is the identity on $\Cr$, let $E_J$ be a component of $J\setminus\Cr$, and let $E_{J'}$ be its
proper transform in $J'$. Then $E_J$ is unsplit if and only if $E_{J'}$ is unsplit. Indeed, by
\cref{lem:identity}, the morphism $J'\to J$ is a composition of blow-ups at points of
$J\setminus\Cr$ and at points infinitely near to them.
So it is an isomorphism outside
finitely many points of $J$. As the normalization is local over the base, $\bar J'$ and
$\bar J$ are isomorphic over the complement of these points in $J$. The curves over $E_J$ and over
$E_{J'}$ are the closures of the curves over the complement of these points in $E_J$.

Write $X'=X_k\to X_{k-1}\to\dots\to X_0=X$, where $X_{i+1}\to X_i$ is the blow-up of a point
$y_i$ of $X_i\setminus\Cr$. Let $\bar f_i\colon\bar X_i\to X_i$ be the normalization of $X_i$ in
$\C(x_1,x_2)$. As the normalization is
local over the base, $\bar X_i$ and $\bar X$ agree over $\Cr$. Hence $\bar f_i$ is unramified
over the complement of $(X_i\setminus\Cr)\cup D$ \textup{(}\cref{subsec:domain}\textup{)}.
The union of $L$ and $D$ has simple normal crossings near $L$ \textup{(}\cref{prop:range}\textup{)}, so
the union of $X_i\setminus\Cr$ and $D$ has simple normal crossings near $X_i\setminus\Cr$.

\emph{Claim 2 \textup{(}one blow-up\textup{)}.} Let $E_*$ be the exceptional curve of
$X_{i+1}\to X_i$. If $E_*$ is unsplit, then so is every component $E_0$ of $X_i\setminus\Cr$
through $y_i$.

Let $E_1$ be the other component of $X_i\setminus\Cr$ through $y_i$ if there is one, otherwise
$D$ if it passes through $y_i$, and otherwise a smooth curve through $y_i$ transversal to
$E_0$. As the union of $X_i\setminus\Cr$ and $D$ has simple normal crossings near $y_i$,
no curve of this union other than $E_0$ and $E_1$ passes through $y_i$. In local coordinates at
$y_i$ whose axes are $E_0$ and $E_1$, the blow-up of $y_i$ is the toric modification that
subdivides the cone of the rays $\mathbf v_0$, $\mathbf v_1$ of $E_0$, $E_1$ by the ray of
$\mathbf v_0+\mathbf v_1$. Let $V$ be a neighborhood of $E_*$ as in \cref{lem:toric} for the fan
$(\mathbf v_0,\mathbf v_0+\mathbf v_1,\mathbf v_1)$ \textup{(}see the text after
\cref{lem:toric}\textup{)}. We can take $V$
so small that the union of $X_{i+1}\setminus\Cr$ and $D$ meets it only in $E_*$ and
in the proper transforms of $E_0$ and $E_1$. Then \cref{lem:toric} applies to every connected
component $W$ of $\bar f_{i+1}^{-1}(V)$.

Let $E_0'$ be the proper transform of $E_0$. The argument of the proof of \cref{lem:derived}
applies, with $V$, $E_*$, $E_0'$ and the point $E_0'\cap E_*$ in place of $V_R$, $E$, $L_1$ and
$p_R$. So the number of the curves of $\bar X_{i+1}$ over $E_0'$ is at most the number of the
curves over $E_*$, which is $1$. It is at least $1$, as $\bar f_{i+1}$ is surjective. So $E_0$ is
unsplit by Claim~1.

\emph{Claim 3 \textup{(}induction\textup{)}.} We prove the lemma by induction on $k$. For $k=0$,
there is nothing to prove. Let $k\ge1$, and let $E$ be unsplit.
If $E$ is the proper transform of
a component of $L$, then its image is this component, which is unsplit by Claim~1. Otherwise, $E$ is
the proper transform of the exceptional curve $E_*$ of $X_{i+1}\to X_i$ for some $i<k$, and $E_*$
is unsplit by Claim~1. Let $y$ be the image of $y_i$ in $X$, which is the image of $E$. By
Claim~2, every component of $X_i\setminus\Cr$ through $y_i$ is unsplit.

If $y$ is not the image of an earlier center, then $X_i\to X$ is an isomorphism over a
neighborhood of $y$. The components through $y_i$ are then the proper transforms of the
components of $L$ through $y$, which are therefore unsplit by Claim~1. Otherwise, the fiber of
$X_i\to X$ over $y$ is a connected curve \cite[Chapter~III, Corollary~11.4]{Hartshorne1977} that
contains $y_i$. A component $E'$ of this fiber passes through $y_i$, so it is unsplit, and the
induction hypothesis, applied to $X_i\to X$ and $E'$, shows that every component of $L$ through
$y$ is unsplit.
\end{proof}

\begin{lemma}\label{lem:chain-unsplit}
Let $F$ be a Keller map whose branch curve $D$ has one place at infinity and two characteristic
pairs there.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:chain-unsplit:a} If a component of $\gQ$ is unsplit under $F$, then $L_1$ and
$L_2$ are unsplit under $F$.
\item\label{lem:chain-unsplit:b} If a component of $\gtwo$ is unsplit under $F$, then $L_2$ is
unsplit under $F$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:chain-unsplit:a} Let $E$ be an unsplit component of $\gQ$. The argument of the proof of
\cref{lem:derived}, with $V_Q$ and $E$ in place of $V_R$ and a component of $\gR$, shows that at
most one curve of $\bar X$ lies over $L_1$, because each of them has a point over $p_Q$. The same
argument, with the germ of $L_2$ at $q_Q$ in place of that of $L_1$ at $p_Q$, applies to $L_2$,
the divisor of the last ray of the fan of $V_Q$ \textup{(}\cref{def:neighborhoods}\textup{)}. As
$\bar f$ is surjective, at least one curve lies over each of $L_1$ and $L_2$.

\ref{lem:chain-unsplit:b} The argument of \ref{lem:chain-unsplit:a}, with $V_2$ and $q_2$ in place
of $V_Q$ and $q_Q$, applies to $L_2$.
\end{proof}

By \cref{lem:derived,lem:chain-unsplit}, \cref{thm:star} reduces to the following proposition,
which the rest of this section proves.

\begin{proposition}\label{prop:L2-split}
Let $F$ have exactly one dicritical component, and let $D$ have one place at infinity and two
characteristic pairs there. Then $L_2$ is split under $F$.
\end{proposition}

\subsection{The boundary if \texorpdfstring{$L_2$}{L2} is unsplit}\label{subsec:star-L2}

This subsection describes the boundary of the minimal compactification if $L_2$ is unsplit, a
case that \cref{prop:L2-split} excludes, and derives relations between its determinants. The boundary of the
minimal compactification is that of \cref{lem:canonical}, except that several curves may lie over
$L_1$, each of them totally ramified over $p_Q$.
The following definition fixes the hypotheses and the notation. Its items that are facts follow from \cref{lem:local-boundary}\ref{lem:local-boundary:c},
\ref{lem:local-boundary:e}.

\begin{definition}[The setting of \cref{subsec:star-L2}]\label{def:star-setting}
Let $F$ be a Keller map with exactly one dicritical component whose branch curve $D$ has one place
at infinity and two characteristic pairs there, and suppose that $L_2$ is unsplit under $F$. Let
$(\hX,X,\hf)$ be the minimal compactification of $F$. We use the following notation.
\begin{itemize}
\item The curve $\tL_2$ is the curve of $\hX$ over $L_2$, that is, the proper transform of the
curve of $\bar X$ over $L_2$. Let $n_2$ be the ramification index of $\hf$ along $\tL_2$ and $m_2$
the degree of $\hf|_{\tL_2}$.
\item The curve $\tD$ is the proper transform of the curve of $\bar X\setminus\Cd$ that does not
lie over $L$. Let $n$ be the ramification index of $\hf$ along $\tD$ and $m$ the degree of
$\hf|_{\tD}$.
\item For a point $z$ of $\tL_2$, $\iota_z$ is the ramification index at $z$ of $\hf|_{\tL_2}$. For
a point $z$ of a curve of $\hX$ over $L_1$ that does not lie on $\tL_2$, $\iota_z$ is the
ramification index at $z$ of the restriction of $\hf$ to that curve.
\item Let $z_1,\dots,z_{k_T}$ be the points of $\tL_2$ over $q_Q$. Thus
$\iota_{z_1}+\dots+\iota_{z_{k_T}}=m_2$. Let $W_j$ be the connected
component of $\bar f^{-1}(V_Q)$ that contains the image of $z_j$ in $\bar X$.
\item The component $W_j$ contains the germ of exactly one curve of $\bar X$ over $L_1$
\textup{(}\cref{lem:local-boundary}\ref{lem:local-boundary:e}\textup{)}, and $\tL_{1,j}$ is its
proper transform in $\hX$. Let $n_{1,j}$ be the ramification index of $\hf$ along $\tL_{1,j}$ and
$m_{1,j}$ the degree of $\hf|_{\tL_{1,j}}$.
\item Let $I_{R,j}$ and $I_{D,j}$ be the sets of the points of $\tL_{1,j}$ over $p_R$ and over
$p_D$, and $I_2$ the set of the points of $\tL_2$ over
$q_2$. We put $\tilde d_z=d_R/\iota_z$ for $z\in I_{R,j}$,
$\tilde d_z=d_D/\iota_z$ for $z\in I_{D,j}$, $\tilde d_z=d_2/\iota_z$ for $z\in I_2$, and
\begin{gather*}
  \Pi_{1,j}=\prod_{z\in I_{R,j}}\tilde d_z\cdot\prod_{z\in I_{D,j}}\tilde d_z,\qquad
  \fu_j=\Pi_{1,j}\Bigl(1-\sum_{z\in I_{R,j}}\bigl(1-\tfrac1{\tilde d_z}\bigr)
    -\sum_{z\in I_{D,j}}\bigl(1-\tfrac1{\tilde d_z}\bigr)\Bigr) ,\\
  \Pi_2=\prod_{z\in I_2}\tilde d_z,\qquad \fw=\Pi_2\sum_{z\in I_2}\bigl(1-\tfrac1{\tilde d_z}\bigr) .
\end{gather*}
\item If $\hL$ has simple normal crossings, it is a tree of smooth rational curves as in
\cref{subsec:trees} with $\det\hL=-1$ \textup{(}\cref{lem:common}\ref{lem:common:b}\textup{)}, and
we write further the following. Let $d_\infty=\det\hL_\infty$. Let $H$ be the closure of
$\hL\setminus(\hL_\infty\cup\tD)$ and $d_H=\det H$. Let $\Psi_A$ be the branch of $\hL$ at $\tL_2$ that
contains $\tD$ and $d_A=\det \Psi_A$. Let $\Lambda$ be the union of the components of $\hL$ on the path
from $\tL_2$ to $\tD$ other than these two, and $d_\Lambda=\det\Lambda$. Let $\Psi_{T,j}$ be the branch
of $\hL$ at $\tL_2$ that contains $\tL_{1,j}$, $d_{T,j}=\det \Psi_{T,j}$,
$\vartheta=d_{T,1}\cdots d_{T,k_T}$, $\vartheta^{(j)}=\prod_{i\ne j}d_{T,i}$, and
\[
  \varepsilon=\sum_{j=1}^{k_T}\vartheta^{(j)}-(k_T-1)\,\vartheta .
\]
\end{itemize}
\end{definition}

\begin{lemma}\label{lem:canonical-split}
In the setting of \cref{def:star-setting}, the following hold.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:canonical-split:a} The boundary $\hL$ has simple normal crossings, so that
$(\hX,X,\hf)$ is a compactification of $F$, and it satisfies \ref{ass:F1}, with the curves $\tD$
and $H$ and the numbers $n$, $m$ and $d_H$ of \cref{def:star-setting}. The curve $\tD$ has exactly
one point over $p$, and the restriction of $\hf$ to $\tD$ has ramification index $m$ there.
\item\label{lem:canonical-split:b} Let $C$ be a curve of $\hX$ over $L_1$, and $z$ a point of $C$
over $p_R$. Exactly one branch of $\hL$ at $C$ is attached at $z$. It is a non-empty linear chain
of determinant $d_R/\iota_z$, attached to $C$ at one of its ends. The same holds for $p_D$ and
$d_D$, and for the points of $\tL_2$ over $q_2$ and $d_2$.
\item\label{lem:canonical-split:c} Let $W_p$ be the connected component of $\bar f^{-1}(V_p)$
that contains the point of $\tD$ over $p$. It contains the germ of $\tL_2$ at a point $z_p$. Let
$\iota_\Lambda=\iota_{z_p}$. The branch $\Psi_A$ is $\Lambda\cup\tD\cup H$, where $\Lambda$ is a linear chain,
possibly empty, that joins $\tL_2$ to $\tD$, and $d_\Lambda=\det\Lambda=n/\iota_\Lambda=n_2/m$. At the other
points $z$ of $\tL_2$ over $p$, the surface $\bar X$ is smooth, $\iota_z=1$, and no branch of
$\hL$ is attached.
\item\label{lem:canonical-split:d} Let $p'$ be a point of $L$ that lies on only one component of
$L$ and is different from $p$. Then $\bar X$ is smooth over $p'$, each point of $\hX$ over $p'$ lies
on exactly one component of $\hL$, and the restriction of $\hf$ to this component is unramified
there.
\item\label{lem:canonical-split:e} Let $W$ be a connected component of $\bar f^{-1}(V_Q)$, and
$N'$ the degree of $W\to V_Q$. Then $W$ contains exactly one point over $p_Q$ and exactly one
point over $q_Q$. It contains the germ at the first point of a curve $C$ of $\hX$ over $L_1$ and
the germ at the second point of $\tL_2$. The curves of $\hX$ over the components of $\gQ$ in $W$
and the exceptional curves of $\hX\to\bar X$ over the singular points of $W$ form a linear chain,
possibly empty, between $C$ and $\tL_2$. If $n_C$ is the ramification index of $\hf$ along $C$,
the determinant of this chain is $n_Cn_2d_Q/N'$.
\item\label{lem:canonical-split:f} The components of $\hL$ are $\tD$, the components of $H$, the
curves over $L_1$, the curve $\tL_2$, and the components of the chains of
\ref{lem:canonical-split:b}, \ref{lem:canonical-split:c} and \ref{lem:canonical-split:e}.
\end{enumerate}
\end{lemma}

\begin{proof}
The parts are those of \cref{lem:local-boundary}, which does not use
\cref{ass:class}\ref{ass:class:L1}. As $L_2$ is unsplit, every curve over $L_2$ that it names is
the image of $\tL_2$ in $\bar X$.

\ref{lem:canonical-split:a} The statements on $\tD$ and $H$ are
\cref{lem:local-boundary}\ref{lem:local-boundary:a}. They give \ref{ass:F1} once $\hL$ has simple
normal crossings, which is proved after \ref{lem:canonical-split:f}.

\ref{lem:canonical-split:d} This is \cref{lem:local-boundary}\ref{lem:local-boundary:b}.

\ref{lem:canonical-split:b} This is \cref{lem:local-boundary}\ref{lem:local-boundary:c}, applied
to the curves over $L_1$ and to the curve over $L_2$, which is the image of $\tL_2$.

\ref{lem:canonical-split:c} By \cref{lem:local-boundary}\ref{lem:local-boundary:d}, in which $C_p$
is the image of $\tL_2$ and $n_{C_p}=n_2$, the part of $\hL$ between $\tL_2$ and $\tD$ over $W_p$
is a linear chain of determinant $n/\iota_{z_p}=n_2/m$. At the other points $z$ of $\tL_2$ over
$p$, the surface $\bar X$ is smooth and $\iota_z=1$, and no branch is attached, since no curve of
$\hX$ is contracted to $z$. By \ref{ass:F1}, the curve $\tD$ meets
$\hL_\infty$ in one point, which lies on this chain, or on $\tL_2$ if the chain is empty, and $H$
meets only $\tD$. So the chain is $\Lambda$, and the branch of $\hL$ at $\tL_2$ that contains $\tD$
is $\Lambda\cup\tD\cup H$.

\ref{lem:canonical-split:e} This is \cref{lem:local-boundary}\ref{lem:local-boundary:e}, in which
the curve over $L_2$ is the image of $\tL_2$.

\ref{lem:canonical-split:f} The neighborhoods $V_R$, $V_D$, $V_Q$, $V_2$, $V_p$ and neighborhoods
of the points of \ref{lem:canonical-split:d} cover $L$. Over the latter, $\bar X$ is smooth, so
no curve of $\hX$ is contracted to a point over them. So every curve of $\hX$ over $L$ is a curve
over $L_1$, the curve $\tL_2$, or a component of one of the chains of \ref{lem:canonical-split:b}, \ref{lem:canonical-split:c},
\ref{lem:canonical-split:e}. With \ref{lem:canonical-split:a}, this proves \ref{lem:canonical-split:f}.

It remains to show that $\hL$ has simple normal crossings near $\hf^{-1}(L)$. Near the points over
the points of \ref{lem:canonical-split:d}, this is \ref{lem:canonical-split:d}. Over $V_R$,
$V_D$, $V_Q$, $V_2$ and $V_p$, it follows from \cref{lem:toric}\ref{lem:toric:d}. Two curves
over $L_1$ do not meet, because a common point would lie over a point of $L_1$. Over each point of
$L_1$, either \ref{lem:canonical-split:d} applies or a connected component of the preimage of
$V_R$, $V_D$ or $V_Q$ contains only one curve over the germ of $L_1$.
\end{proof}

\begin{proposition}\label{prop:L1-curves}
In the setting of \cref{def:star-setting}, the following hold.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:L1-curves:a} Exactly $k_T$ curves of $\hX$ lie over $L_1$, namely
$\tL_{1,1},\dots,\tL_{1,k_T}$. The curve $\tL_{1,j}$ has exactly one point over $p_Q$, so
$\hf|_{\tL_{1,j}}$ is totally ramified there.
\item\label{prop:L1-curves:b} The curve $L_1$ is unsplit under $F$ if and only if $k_T=1$.
\item\label{prop:L1-curves:c} The degree of $W_j\to V_Q$ is $n_{1,j}m_{1,j}=n_2\iota_{z_j}$. The branches
of $\hL$ at $\tL_{1,j}$ are the twigs of
\cref{lem:canonical-split}\ref{lem:canonical-split:b} at its points over $p_R$ and $p_D$, and the
branch that contains $\tL_2$, attached at its point over $p_Q$. The branches of $\hL$ at $\tL_2$
are the twigs at its points over $q_2$, the branch $\Psi_A$, and, for each $j$, the branch $\Psi_{T,j}$,
attached at $z_j$. The branch $\Psi_{T,j}$ consists of $\tL_{1,j}$, of the twigs at $\tL_{1,j}$ and
of a linear chain $\tilde\gamma_{Q,j}$, possibly empty, between $\tL_{1,j}$ and $\tL_2$, of
determinant $n_2d_Q/m_{1,j}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{prop:L1-curves:a} By \cref{lem:canonical-split}\ref{lem:canonical-split:e}, each connected
component of $\bar f^{-1}(V_Q)$ has exactly one point over $q_Q$, which lies on $\tL_2$. Hence
these components are $W_1,\dots,W_{k_T}$, and they are distinct. Each $W_j$ has exactly one point
over $p_Q$, and it contains the germ there of exactly one curve over $L_1$. Suppose that a curve $C$ over $L_1$ has
two points over $p_Q$. They lie in two different components $W_j$ and $W_{j'}$. By
\cref{lem:canonical-split}\ref{lem:canonical-split:e}, there are linear chains between $C$ and
$\tL_2$ over $W_j$ and over $W_{j'}$, and they are disjoint. If both are empty, $C$ meets $\tL_2$
in two points. Otherwise, $C$, the two chains and $\tL_2$ form a cycle of the dual graph. Both
contradict the fact that $\hL$ is a tree as in \cref{subsec:trees}. So every curve over $L_1$,
which has a point over $p_Q$ because it is mapped onto $L_1$, has exactly one, and its germ there
lies in exactly one $W_j$. As $W_j$ contains the germ of only one curve over $L_1$, the curves over
$L_1$ correspond to the components $W_1,\dots,W_{k_T}$, and they are the distinct curves
$\tL_{1,1},\dots,\tL_{1,k_T}$.

\ref{prop:L1-curves:b} This follows from \ref{prop:L1-curves:a}.

\ref{prop:L1-curves:c} By \cref{lem:local-boundary}\ref{lem:local-boundary:e}, the degree of
$W_j\to V_Q$ is $n_2\iota_{z_j}$, and it is also $n_{1,j}$ times the ramification index of
$\hf|_{\tL_{1,j}}$ at its only point over $p_Q$. This index is $m_{1,j}$ by
\ref{prop:L1-curves:a}. Hence the degree is $n_2\iota_{z_j}=n_{1,j}m_{1,j}$. By
\cref{lem:canonical-split}\ref{lem:canonical-split:e}, the chain $\tilde\gamma_{Q,j}$ over $W_j$
has determinant $n_{1,j}n_2d_Q/(n_{1,j}m_{1,j})=n_2d_Q/m_{1,j}$.

By \cref{lem:canonical-split}\ref{lem:canonical-split:b},\,\ref{lem:canonical-split:d}, the
branches at $\tL_{1,j}$ at its points over $p_R$ and $p_D$ are the twigs, and no branch is
attached at its points over the other points of $L_1$ except $p_Q$. At its point over $p_Q$, the
chain $\tilde\gamma_{Q,j}$ is attached, or $\tL_2$ if the chain is empty. The twigs meet no other
component of $\hL$, and $\tilde\gamma_{Q,j}$ meets only $\tL_{1,j}$ and $\tL_2$
\textup{(}\cref{lem:canonical-split}\ref{lem:canonical-split:f}\textup{)}. So the branch of $\hL$
at $\tL_2$ attached at $z_j$ is $\Psi_{T,j}$, as described. The other branches at $\tL_2$ are those
at its points over $q_2$ and $p$, given by
\cref{lem:canonical-split}\ref{lem:canonical-split:b},\,\ref{lem:canonical-split:c}. By
\cref{lem:canonical-split}\ref{lem:canonical-split:d}, no branch is attached at the other points
of $\tL_2$.
\end{proof}

By \cref{lem:canonical-split}\ref{lem:canonical-split:b}, the number $\tilde d_z$ of
\cref{def:star-setting} is the determinant of the twig attached at $z$, for every point $z$ of
$\tL_{1,j}$ or $\tL_2$ where a twig is attached.

\begin{lemma}\label{lem:L1-leaves}
In the setting of \cref{def:star-setting}, let $(\tX',X,f')$ be a compactification of $F$ that is
regular with respect to some polynomial coordinates of the domain, $\pi\colon\tX'\to\hX$ the
morphism of \cref{lem:domination}, and $\tl$ the proper transform of the line at infinity.
Suppose that, for some $j$, the curve $\tl$ does not lie in the total transform
\textup{(}\cref{lem:common}\ref{lem:common:c}\textup{)} of any twig at $\tL_{1,j}$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:L1-leaves:a} One of $d_R$ and $d_D$ is $1$.
\item\label{lem:L1-leaves:b} If $d_R=1$, then, for every $j$, the restriction of $\hf$ to
$\tL_{1,j}$ is unramified over $p_R$ and has exactly one point over $p_D$, the twig at this point
has determinant $d_D/m_{1,j}$, and $\fu_j=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{lem:canonical-split}\ref{lem:canonical-split:a} and \cref{lem:domination}, $\pi$ is a
composition of blow-ups at points of the boundary of the compactification $(\hX,X,\hf)$, so
\cref{lem:common}\ref{lem:common:c}--\ref{lem:common:e} apply with $\hX$ in the place of $\tX$.
Let $1\le j\le k_T$. The restriction of $\hf$ to $\tL_{1,j}$ is a morphism of degree $m_{1,j}$
between smooth rational curves. It is unramified outside the points over $p_R$, $p_D$ and $p_Q$
\textup{(}\cref{lem:canonical-split}\ref{lem:canonical-split:d}\textup{)}, and it has one point
over $p_Q$ \textup{(}\cref{prop:L1-curves}\ref{prop:L1-curves:a}\textup{)}. The Riemann--Hurwitz
formula \cite[Chapter~IV, Corollary~2.4]{Hartshorne1977} gives
\[
  -2=-2m_{1,j}+(m_{1,j}-|I_{R,j}|)+(m_{1,j}-|I_{D,j}|)+(m_{1,j}-1) ,
\]
that is, $|I_{R,j}|+|I_{D,j}|=m_{1,j}+1$. As $\sum_{z\in I_{R,j}}1/\tilde d_z=\sum_{z\in
I_{R,j}}\iota_z/d_R=m_{1,j}/d_R$, and likewise over $p_D$, this gives
\begin{equation}\label{eq:split-fu}
  \fu_j=\Pi_{1,j}\Bigl(1-|I_{R,j}|-|I_{D,j}|+\frac{m_{1,j}}{d_R}+\frac{m_{1,j}}{d_D}\Bigr)
  =\Pi_{1,j}\,m_{1,j}\Bigl(\frac1{d_R}+\frac1{d_D}-1\Bigr) .
\end{equation}

\ref{lem:L1-leaves:a} Let $j$ be as in the hypothesis. By \cref{lem:common}\ref{lem:common:c}, the
total transforms of the twigs at $\tL_{1,j}$ are branches of $\tL'$ at $\tL_{1,j}$ with the same
determinants, and they do not contain $\tl$. By \cref{lem:common}\ref{lem:common:e}, applied at
$\tl$ if $\tl=\tL_{1,j}$ and at $\tL_{1,j}$ otherwise, at most one of them has determinant
different from $1$. The computation of $\fu$ in the proof of \cref{lem:count}\ref{lem:count:c},
with $\Pi_{1,j}$, $I_{R,j}$ and $I_{D,j}$ in place of $\Pi_1$, $I_R$ and $I_D$, gives $\fu_j=1$,
and \eqref{eq:split-fu} gives $1/d_R+1/d_D>1$. Hence $d_R=1$ or $d_D=1$.

\ref{lem:L1-leaves:b} Let $d_R=1$, and let $j$ be arbitrary. The twig at a point $z\in I_{R,j}$
has the determinant $1/\iota_z$. This determinant is a positive integer, so $\iota_z=1$. Hence
$|I_{R,j}|=m_{1,j}$, and $|I_{D,j}|=1$ by the Riemann--Hurwitz formula above. The index at the point
over $p_D$ is then $m_{1,j}$, and the twig there has the determinant $d_D/m_{1,j}$. Thus
$\Pi_{1,j}=d_D/m_{1,j}$, and \eqref{eq:split-fu} gives $\fu_j=1$.
\end{proof}

If $d_D=1$, then \cref{lem:L1-leaves}\ref{lem:L1-leaves:b} holds with $\gR$ and $\gD$ exchanged.
Either twig of $L$ at $L_1$ may be called $\gR$ \textup{(}see the text after
\cref{prop:range}\textup{)}, and in this section we label them so that $d_R=1$ when
\cref{lem:L1-leaves} applies. If $F$ is an Orevkov map, this labeling may differ from that of
\cref{prop:shape}. The only result on Orevkov maps used in this section, \cref{prop:line-branch},
does not depend on the labeling.

\begin{proposition}\label{prop:L2-relations}
In the setting of \cref{def:star-setting}, suppose that $d_R=1$ and that, for every $j$, the
restriction of $\hf$ to $\tL_{1,j}$ is unramified over $p_R$ and has exactly one point over $p_D$.
Let $\iota_\Lambda$ be as in \cref{lem:canonical-split}\ref{lem:canonical-split:c}. Then
\begin{gather}
  \kappa=-d_2-d_2' , \label{eq:split-kappa}\\
  d_{T,j}=\frac{d_2'}{\iota_{z_j}}\quad\text{for every $j$} , \label{eq:split-arm}\\
  -d_\infty d_A=d_\Lambda-d_H\vartheta\Pi_2 , \label{eq:split-edge}\\
  n_2\kappa=d_A\bigl(\vartheta\fw-\Pi_2\varepsilon\bigr)-\vartheta\Pi_2 , \label{eq:split-L2}\\
  n=-d_\infty+d_H\bigl(\vartheta\fw-\Pi_2\varepsilon\bigr) , \label{eq:split-D}\\
  \iota_\Lambda d_A=1-d_Hm(d_2+d_2') . \label{eq:split-A}
\end{gather}
\end{proposition}

\begin{proof}
The relation \eqref{eq:split-arm} compares determinants over the branch of $L$ at $L_2$ that
contains $L_1$, the relations \eqref{eq:split-edge}--\eqref{eq:split-D} compute determinants on
$\hL$ as in \cref{lem:general}, and \eqref{eq:split-A} combines them.
As at the end of the proof of \cref{lem:L1-leaves}\ref{lem:L1-leaves:b}, the hypotheses give
$\Pi_{1,j}=d_D/m_{1,j}$ and $\fu_j=1$.

\emph{\eqref{eq:split-kappa}.} With $d_R=1$, \eqref{eq:O9} gives $d_2'=d_Dd_2-d_Q$, so
$\kappa=d_Q-d_2(1+d_D)=-d_2-d_2'$.

\emph{\eqref{eq:split-arm}.} Let $Z$ be the branch of $L$ at $L_2$ that contains $L_1$. Its
determinant is $d_2'$, and the closure of $Z\setminus L_1$ consists of the chains $\gQ$, $\gR$ and
$\gD$, of determinant $d_Qd_Rd_D$. By \cref{lem:canonical-split}\ref{lem:canonical-split:f} and
\cref{prop:L1-curves}\ref{prop:L1-curves:c}, the components of $\hL$ that $\hf$ maps into $Z$ are
the curves $\tL_{1,j}$, the twigs at them and the components of the chains
$\tilde\gamma_{Q,j}$. The points of $\tL_2$ over $Z$ are the points $z_j$. So $\hf^{-1}(Z)$ is
the disjoint union of the branches $\Psi_{T,1},\dots,\Psi_{T,k_T}$. Choose disjoint open neighborhoods
$\Omega_j$ of the branches $\Psi_{T,j}$. As $\hf$ is proper, $Z$ has a neighborhood $V(Z)$ with
$\hf^{-1}(V(Z))\subset\Omega_1\cup\dots\cup\Omega_{k_T}$. Put $U_j=\hf^{-1}(V(Z))\cap\Omega_j$.
Then $\hf|_{U_j}\colon U_j\to V(Z)$ is a proper map of smooth surfaces, the preimage of $Z$ in
$U_j$ is $\Psi_{T,j}$, and $\tL_{1,j}$ is the only component of the preimage of $L_1$ in $U_j$ that
is not contracted to a point. The closure of $\Psi_{T,j}\setminus\tL_{1,j}$ consists of
$\tilde\gamma_{Q,j}$ and of the twigs at $\tL_{1,j}$, so its determinant is
$(n_2d_Q/m_{1,j})\Pi_{1,j}$ \textup{(}\cref{prop:L1-curves}\ref{prop:L1-curves:c}\textup{)}. By
\cref{prop:O-det-ratio},
\[
  \frac{n_2d_Q\Pi_{1,j}}{m_{1,j}d_{T,j}}=\frac{n_{1,j}}{m_{1,j}}\cdot\frac{d_Qd_Rd_D}{d_2'}
\]
if $d_2'\ne0$, and $d_{T,j}=0$ if $d_2'=0$. With $d_R=1$, $\Pi_{1,j}=d_D/m_{1,j}$ and
$n_{1,j}m_{1,j}=n_2\iota_{z_j}$ \textup{(}\cref{prop:L1-curves}\ref{prop:L1-curves:c}\textup{)}, this
gives $d_{T,j}=n_2\Pi_{1,j}d_2'/(n_{1,j}d_D)=d_2'/\iota_{z_j}$ in both cases.

\emph{\eqref{eq:split-edge}.} By \cref{lem:canonical-split}\ref{lem:canonical-split:a}, $\hL$ is a
tree as in \cref{def:star-setting}, with $\det\hL=-1$, and \ref{ass:F1} holds. So $\hL_\infty$ is
what remains of $\hL$ after removing $\tD$ and $H$, and it is connected, because $\tD\cup H$ meets
it in one point. The proof of \eqref{eq:g5} in \cref{lem:general} applies, with the product
$\vartheta\Pi_2$ of the determinants of the branches $\Psi_{T,j}$ and of the twigs at $\tL_2$
\textup{(}\cref{prop:L1-curves}\ref{prop:L1-curves:c}\textup{)} in place of $d_T\Pi_2$.

\emph{\eqref{eq:split-L2} and \eqref{eq:split-D}.} As in the proof of \cref{lem:general}, the
divisor of $dx_1\wedge dx_2$ on $\hX$ is $\sum_Co(C)C$, summed over the components $C$ of $\hL$,
and the adjunction formula and \cref{lem:dual} give
\[
  o(C')+1=\sum_C(\operatorname{val}C-2)\,\ell(C,C')
\]
for every component $C'$ of $\hL$. By \cref{prop:O-canonical} and
\cref{lem:orders}\ref{lem:orders:b}, the left-hand side is $n_2\kappa$ for $C'=\tL_2$ and $n$ for
$C'=\tD$. By \cref{prop:L1-curves}\ref{prop:L1-curves:c} and
\cref{lem:canonical-split}\ref{lem:canonical-split:c}, the components of valency different from
$2$ are among the following. The curve $\tL_2$ has valency $k_T+|I_2|+1$, and $\tL_{1,j}$ has
valency $|I_{R,j}|+|I_{D,j}|+1$. The ends of the twigs at the curves $\tL_{1,j}$ and $\tL_2$ have
valency $1$, and so has the end of $\Psi_A$, which is the end of $H$, or $\tD$ if $H$ is empty.
The following table gives, for each of these components $C$, the number $\ell(C,C')$
\textup{(}the definition before \cref{lem:dual}\textup{)} for $C'=\tL_2$ and $C'=\tD$, with the
determinants of the branches of \cref{prop:L1-curves}\ref{prop:L1-curves:c}.
\begin{center}
\begin{tabular}{lcc}
\toprule
$C$ & $\ell(C,\tL_2)$ & $\ell(C,\tD)$\\
\midrule
$\tL_2$ & $\vartheta\Pi_2d_A$ & $\vartheta\Pi_2d_H$\\
$\tL_{1,j}$ & $\Pi_{1,j}\vartheta^{(j)}\Pi_2d_A$ & $\Pi_{1,j}\vartheta^{(j)}\Pi_2d_H$\\
end of the twig at $z\in I_{R,j}\cup I_{D,j}$ &
$\Pi_{1,j}\vartheta^{(j)}\Pi_2d_A/\tilde d_z$ & $\Pi_{1,j}\vartheta^{(j)}\Pi_2d_H/\tilde d_z$\\
end of the twig at $z\in I_2$ & $\vartheta\Pi_2d_A/\tilde d_z$ &
$\vartheta\Pi_2d_H/\tilde d_z$\\
end of $\Psi_A$ & $\vartheta\Pi_2$ & $d_\infty$\\
\bottomrule
\end{tabular}
\end{center}
If $H$ is empty, the end of $\Psi_A$ is $\tD$, and $\ell(\tD,\tD)=\det(\hL\setminus\tD)=d_\infty$. For each
$j$, the contributions of $\tL_{1,j}$ and of the ends of its twigs add up to
\[
  \Pi_{1,j}\Bigl(|I_{R,j}|+|I_{D,j}|-1-\sum_{z\in I_{R,j}\cup I_{D,j}}\frac1{\tilde d_z}\Bigr)\vartheta^{(j)}\Pi_2d_A=
  -\fu_j\,\vartheta^{(j)}\Pi_2d_A=-\vartheta^{(j)}\Pi_2d_A
\]
for $C'=\tL_2$, and to
$-\vartheta^{(j)}\Pi_2d_H$ for $C'=\tD$. As $|I_2|-\sum_{z\in I_2}1/\tilde d_z=\sum_{z\in
I_2}(1-1/\tilde d_z)$, the sums are
\begin{align*}
  n_2\kappa&=d_A\Bigl((k_T-1)\vartheta\Pi_2-\Pi_2\sum_j\vartheta^{(j)}
     +\vartheta\Pi_2\sum_{z\in I_2}\bigl(1-\tfrac1{\tilde d_z}\bigr)\Bigr)-\vartheta\Pi_2\\
   &=d_A\bigl(\vartheta\fw-\Pi_2\varepsilon\bigr)-\vartheta\Pi_2,\\
  n&=d_H\Bigl((k_T-1)\vartheta\Pi_2-\Pi_2\sum_j\vartheta^{(j)}
     +\vartheta\Pi_2\sum_{z\in I_2}\bigl(1-\tfrac1{\tilde d_z}\bigr)\Bigr)-d_\infty
   =d_H\bigl(\vartheta\fw-\Pi_2\varepsilon\bigr)-d_\infty .
\end{align*}

\emph{\eqref{eq:split-A}.} By \eqref{eq:split-L2},
$d_A(\vartheta\fw-\Pi_2\varepsilon)=n_2\kappa+\vartheta\Pi_2$, and by \eqref{eq:split-D},
$n+d_\infty=d_H(\vartheta\fw-\Pi_2\varepsilon)$. With \eqref{eq:split-edge},
\[
  nd_A=-d_\infty d_A+d_Hd_A(\vartheta\fw-\Pi_2\varepsilon)=d_\Lambda-d_H\vartheta\Pi_2+d_H\bigl(n_2\kappa+\vartheta\Pi_2\bigr)=d_\Lambda+d_Hn_2\kappa .
\]
By \cref{lem:canonical-split}\ref{lem:canonical-split:c}, $d_\Lambda=n/\iota_\Lambda$ and $n_2=md_\Lambda=mn/\iota_\Lambda$.
Multiplying by $\iota_\Lambda/n$ gives $\iota_\Lambda d_A=1+d_Hm\kappa$, and \eqref{eq:split-kappa} gives
\eqref{eq:split-A}.
\end{proof}

\subsection{The proofs}\label{subsec:star-proof}

\begin{proof}[Proof of \cref{prop:L2-split}]
The idea is that, if $L_2$ were unsplit, each curve over $L_1$ would be totally ramified over
$p_Q$. In a regular compactification, the line at infinity misses the total transform of some
branch $\Psi_{T,j}$ at $\tL_2$. This gives $d_R=1$, and then \cref{prop:L2-relations} makes the
determinant $d_A$ of $\Psi_A$ negative, whereas the position of the line at infinity makes it positive.

Suppose that $L_2$ is unsplit under $F$, and use the setting of \cref{def:star-setting}. By
\cref{lem:canonical-split}\ref{lem:canonical-split:a}, $(\hX,X,\hf)$ is a compactification of $F$.
Choose polynomial coordinates of the domain and a compactification $(\tX',X,f')$ of $F$ that is
regular with respect to them, with $\pi\colon\tX'\to\hX$ as in
\cref{lem:common}\ref{lem:common:a}. Let $\tl$ be the proper transform of the line at infinity.

\emph{A branch $\Psi_{T,j}$ without $\tl$.} The total transforms of the branches of $\hL$ at $\tL_2$
are disjoint branches of $\tL'$ at $\tL_2$ \textup{(}\cref{lem:common}\ref{lem:common:c}\textup{)},
so $\tl$ lies in at most one of them. If $k_T\ge2$, the total transform of some branch $\Psi_{T,j}$
does not contain $\tl$. If $k_T=1$, then $L_1$ is unsplit
\textup{(}\cref{prop:L1-curves}\ref{prop:L1-curves:b}\textup{)}, so $F$ is an Orevkov map, and
$\tL_2$ is the curve $\tL_2$ of \cref{lem:canonical}\ref{lem:canonical:c}. By
\cref{prop:line-branch}, $\tl$ lies in the total transform of the branch $\Psi_A$ at $\tL_2$ that
contains $\tD$, so not in that of $\Psi_{T,1}$, and we put $j=1$.

\emph{The sign of $d_A$.} As $\tl$ does not lie in the total transform of $\Psi_{T,j}$, it is
different from $\tL_{1,j}$ and does not lie in the total transform of a twig at $\tL_{1,j}$. By
\cref{lem:L1-leaves}, we may label the twigs so that $d_R=1$, and then \cref{prop:L2-relations}
applies. The total transform of $\Psi_{T,j}$ is a connected curve that does not contain $\tl$, of
determinant $d_{T,j}$, so $d_{T,j}>0$ by \cref{lem:common}\ref{lem:common:d}. By \eqref{eq:split-arm},
$d_2'=\iota_{z_j}d_{T,j}>0$. As $d_H\ge1$ \textup{(}\cref{lem:a-positive}\textup{)}, $m\ge1$ and $d_2\ge2$,
\eqref{eq:split-A} gives $\iota_\Lambda d_A\le1-3<0$, so $d_A<0$.

Suppose first that $\tl$ does not lie in the total transform of $\Psi_A$. This total transform is a
connected curve that does not contain $\tl$, of determinant $d_A$, so $d_A>0$ by
\cref{lem:common}\ref{lem:common:c},\,\ref{lem:common:d}. This is a contradiction.

Suppose now that $\tl$ lies in the total transform of $\Psi_A$. Then $\tl\ne\tL_2$, and the total
transforms of the other branches at $\tL_2$, which are the branches $\Psi_{T,i}$ and the twigs, do
not contain $\tl$. By \cref{lem:common}\ref{lem:common:c}--\ref{lem:common:e}, the determinants
$d_{T,i}$ and $\tilde d_z$ \textup{(}$z\in I_2$\textup{)} are positive, and at most one of them is different from $1$. If all the $d_{T,i}$
are $1$, then $\varepsilon=k_T-(k_T-1)=1$. If exactly one is different from $1$, then $\vartheta$
is this determinant, and $\varepsilon=(k_T-1)\vartheta+1-(k_T-1)\vartheta=1$. By
\eqref{eq:split-arm}, $d_{T,i}=d_2'/\iota_{z_i}\le d_2'$,
and $\tilde d_z=d_2/\iota_z\le d_2$ for $z\in I_2$. If $\tilde d_z=1$ for all $z\in I_2$, then
$\Pi_2=1$ and $\fw=0$, and \eqref{eq:split-L2} gives $n_2\kappa=-d_A-\vartheta$. With
\eqref{eq:split-kappa} and $\vartheta\le d_2'$, we get $d_A=n_2(d_2+d_2')-\vartheta\ge d_2>0$. If
exactly one $\tilde d_{z'}$ with $z'\in I_2$ is different from $1$, then $\vartheta=1$, $\Pi_2=\tilde d_{z'}$ and
$\fw=\tilde d_{z'}(1-1/\tilde d_{z'})=\tilde d_{z'}-1$, and \eqref{eq:split-L2} gives
$n_2\kappa=-d_A-\tilde d_{z'}$. Hence $d_A=n_2(d_2+d_2')-\tilde d_{z'}\ge d_2'>0$. Both contradict $d_A<0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:star}]
By \cref{prop:range}, the components of $L$ are $L_1$, $L_2$ and the components of the chains
$\gR$, $\gD$, $\gQ$ and $\gtwo$. By \cref{prop:L2-split}, $L_2$ is split under $F$. By
\cref{lem:chain-unsplit}, so are the components of $\gQ$ and of $\gtwo$. This proves the first
statement. If $F$ is an Orevkov map, then $L_1$ is unsplit. Conversely, suppose that some
component of $L$ is unsplit under $F$. By the first statement, it is $L_1$ or a component of $\gR$
or $\gD$, and $L_1$ is unsplit by \cref{lem:derived}. Hence $F$ is an Orevkov map.
\end{proof}

Orevkov does not fix the compactification of the range \textup{(}\cref{rem:orevkov-assumptions}\textup{)}.
The following corollary reads his assumption $(\ast)$ on another compactification.

\begin{corollary}\label{cor:star-compactifications}
Let $F$ be a Keller map with exactly one dicritical component whose branch curve has one place
at infinity and two characteristic pairs there. Let $X_O$ be a smooth projective surface that
contains the range $\Cr$ as an open subset, with $L_O=X_O\setminus\Cr$, and call a component
of $L_O$ unsplit if exactly one curve of the normalization of $X_O$ in the function field of the
domain lies over it.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{cor:star-compactifications:a} If some component of $L_O$ is unsplit, then $F$ is an
Orevkov map.
\item\label{cor:star-compactifications:b} If $F$ is an Orevkov map and the center of the valuation
$\ord_{L_1}$ on $X_O$ is a curve, then this curve is unsplit.
\end{enumerate}
\end{corollary}

\begin{proof}
The identity of $\Cr$ is a birational map from $X$ to $X_O$, and its points of indeterminacy lie
on $L$. Blowing up these points and the successive points of indeterminacy
\cite[Chapter~V, proof of Theorem~5.5]{Hartshorne1977}, we get a smooth projective surface $J$
that contains $\Cr$ as an open subset and morphisms $J\to X$ and $J\to X_O$ that are the identity
on $\Cr$. By \cref{lem:identity}, $J\to X$ is a composition of blow-ups at points of $L$ and at
points infinitely near to them, and $J\setminus\Cr$ is the preimage of $L$ and of $L_O$. We use
Claim~1 of the proof of \cref{lem:blowup-unsplit}, on proper transforms, for $J\to X$ and for
$J\to X_O$.

\ref{cor:star-compactifications:a} Let $E_O$ be an unsplit component of $L_O$ and $E$ its proper
transform in $J$, a component of $J\setminus\Cr$. By Claim~1 for $J\to X_O$, the curve $E$ is
unsplit. Its image in $X$ lies in $L$, so it lies on some component of $L$. By
\cref{lem:blowup-unsplit}, applied to $J\to X$ and $E$, this component is unsplit under $F$. By
\cref{thm:star}, $F$ is an Orevkov map.

\ref{cor:star-compactifications:b} Let $E_O$ be the center of $\ord_{L_1}$ on $X_O$. As this
center is a curve, $\ord_{L_1}=\ord_{E_O}$. The valuation along the proper transform of $L_1$ in
$J$ is $\ord_{L_1}$, and that along the proper transform of $E_O$ is $\ord_{E_O}$. So the two
proper transforms are the same curve. It is a component of $J\setminus\Cr$, because it lies
over $L_1$, so $E_O$ is a component of $L_O$. As $F$ is an Orevkov
map, $L_1$ is unsplit under $F$. By Claim~1 for $J\to X$, this curve is unsplit, and by Claim~1
for $J\to X_O$, so is $E_O$.
\end{proof}

The compactification of the range in the example of \cite[\S3, Fig.~7]{Orevkov2001}, whose
branch curve has $(r',r'')=(9,60)$, is not obtained from $X$ by blow-ups. Its twig at $v_1$ that
ends with $u_1$ has three components, $[3,1,3]$, whereas the corresponding twig of $X$, which ends
with $l$, has seven, $[2,3,2,2,2,2,1]$ \textup{(}\cref{lem:first-stage}\textup{)}. Both contract
to $[2,2]$. \Cref{cor:star-compactifications} applies to this compactification, and $L_1$ is the
curve $v_1$ there.
\section{The line at infinity and the degrees}\label{subsec:line}

This section describes the position of the line at infinity of the domain in the
compactifications of an Orevkov map, and computes $\deg P$ and $\deg Q$.

In this section, $(x_1,x_2)$ are polynomial coordinates of the domain, and $\tl$ is the line at
infinity of the corresponding projective plane $\PPd$. We keep the notation $\tl$ for its
proper transform in a compactification
that is regular with respect to $(x_1,x_2)$ \textup{(}\cref{subsec:domain}\textup{)}. As a
valuation of $\C(x_1,x_2)$, $\ord_{\tl}$ is minus the degree with respect to $(x_1,x_2)$. It
depends on the coordinates.

Let $G\in\C[x_1,x_2]$ be a non-constant polynomial. The \emph{points at infinity} of $G$ with
respect to $(x_1,x_2)$ are the points in which the closure in $\PPd$ of a fiber of $G$ meets
$\tl$. They are the zeros on $\tl$ of the homogeneous part of highest degree of $G$, so they do not
depend on the fiber. Thus $G$ has \emph{two points at infinity} if its part of highest degree is
a product of powers of two linear forms that are not proportional, and \emph{one point at
infinity} if it is a power of a linear form. This is the terminology of
\cite[(11.22), (18.14)]{Abhyankar1977}.

\begin{theorem}[The line at infinity]\label{thm:coordinates}
Let $F=(P,Q)$ be an Orevkov map and $(x_1,x_2)$ polynomial coordinates of the domain.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{thm:coordinates:a} Every compactification of $F$ that is regular with respect to
$(x_1,x_2)$ maps $\tl$ to the point $p$ in which $D$ meets $L$.
\item\label{thm:coordinates:b} Some compactification of $F$ that is regular with respect to
$(x_1,x_2)$ satisfies \ref{ass:F1}--\ref{ass:F7} if and only if $P$ has two points at infinity
with respect to $(x_1,x_2)$. In such a compactification, $\tl$ is a component of the linear chain
$\Lambda$ that joins $\tL_2$ to $\tD$.
\item\label{thm:coordinates:c} There are polynomial coordinates of the domain with respect to
which $P$ has two points at infinity, for instance coordinates in which the degree of $P$ is
minimal.
\end{enumerate}
\end{theorem}

\begin{proposition}[The degrees]\label{prop:degrees}
Let $F=(P,Q)$ be an Orevkov map and $(x_1,x_2)$ polynomial coordinates of the domain with
respect to which $P$ has two points at infinity. Then
\begin{align*}
  \deg P&=md_Dd_2\,(n+2d_H)=k_R\tilde d_D\tilde d_2+m\,d_Hd_Dd_2,\\
  \deg Q&=md_Rd_2\,(n+2d_H)=k_D\tilde d_D\tilde d_2+\tilde d_2+m\,d_Hd_Rd_2 .
\end{align*}
\end{proposition}

For $m=1$, these are the degrees \cite[(16)]{Orevkov2001}. For $m\ge2$, the terms $d_Hd_Dd_2$ and
$d_Hd_Rd_2$ printed there lack the factor $m$. We use the degrees in the proof of
\cref{cor:degree}.

\subsection{The line is contracted to \texorpdfstring{$p$}{p}}

We first show that every regular compactification maps $\tl$ to the point $p$.

\begin{proposition}\label{prop:line-position}
Let $F$ be an Orevkov map, $(x_1,x_2)$ polynomial coordinates of the domain, and
$(\tX',X,f')$ a compactification of $F$ that is regular with respect to $(x_1,x_2)$. Let
$\pi\colon\tX'\to\hX$ be the morphism of \cref{lem:domination}. Then $\tl$ lies in the branch of
$\tL'$ at $\tL_2$ that contains $\tD$. More precisely, $\tl$ is the proper transform of a
component of the chain $\Lambda$ between $\tL_2$ and $\tD$, or an exceptional curve of $\pi$ over a
point of $\Lambda$. If $\Lambda$ is empty, $\tl$ is an exceptional curve of $\pi$ over the point
$\tL_2\cap\tD$. In particular, $f'$ contracts $\tl$ to the point $p$.
\end{proposition}

\begin{proof}
By \cref{prop:line-branch}, $\tl$ lies in the total transform of the branch
$\Psi_A=\Lambda\cup\tD\cup H$ of $\hL$ at $\tL_2$, that is, it is the proper transform of a component of this
branch or an exceptional curve of $\pi$ over one of its points. The polynomial $P$ is not constant,
so it has a pole along $\tl$, and $f'$ maps $\tl$ into $L$. The map $\hf$ maps the points of
$\tD\cup H$ other than the point of $\tD\cap\hL_\infty$ into $\Cr$. Hence $\tl$ is neither $\tD$,
nor a component of $H$, nor an exceptional curve over such a point. The point of
$\tD\cap\hL_\infty$ is the point where $\tD$ meets $\Lambda$, or $\tL_2$ if $\Lambda$ is empty. So
$\tl$ is as stated. This point is mapped into $D\cap L=\{p\}$
\textup{(}\cref{lem:second-stage}\ref{lem:second-stage:c}\textup{)}, and so is $\Lambda$
\textup{(}\cref{lem:canonical}\ref{lem:canonical:p}\textup{)}. Hence $f'(\tl)=\{p\}$.
\end{proof}

As in \cref{subsec:range}, $P=u\circ F$ and $Q=v\circ F$. For $c\in\C$, we write $\ell_c$ for the
closure in $X$ of the line $\{u=c\}$.

\begin{corollary}[The ratio of the degrees]\label{cor:degree-ratio}
Let $F=(P,Q)$ be an Orevkov map. With respect to every system of polynomial coordinates of
the domain,
\[
  \deg P:\deg Q=d_D:d_R .
\]
\end{corollary}

\begin{proof}
Let $\xi_p$ be a local equation of $L_2$ at $p$. The polar divisor of $u$ on $X$ is supported on
$L$, and near $p$ the only component of $L$ is $L_2$. We show that the order of the pole of $u$
along $L_2$ is $d_Dd_2$. The curve $D$ meets $L$ only at $p$, where it is transversal to $L_2$
\textup{(}\cref{lem:second-stage}\ref{lem:second-stage:c}\textup{)}. So this order is the
intersection number of $D$ with the polar divisor of $u$. The divisor of the rational function
$u-c$ on $X$ is $\ell_c$ minus the polar divisor of $u$.
Indeed, $u-c$ vanishes along no component of $L$, because, by
\cref{lem:first-stage}\ref{lem:first-stage:c}, $u'$ has a pole along every component of $L$, and
$v'$ has a pole along every component of $L$ other than $E_X$ and is not constant on $E_X$. The
intersection number of the divisor of $u-c$ with the complete curve $D$ is $0$. Hence the order is $D\cdot\ell_c$. The curve $\ell_c$ meets
$L$ only at a point of the end curve $E_R$ of $\gR$ that lies on no other component of $L$
\textup{(}\cref{lem:first-stage}\ref{lem:first-stage:c} and the choice of $u$\textup{)}. This point
is not $p$, which lies on $L_2$. So $D\cdot\ell_c$ is the number $d_Dd_2$ of the points of
$D\cap\{u=c\}$ for general $c$. Hence $u=\xi_p^{-d_Dd_2}\cdot(\text{unit})$ near $p$, and in the
same way $v=\xi_p^{-d_Rd_2}\cdot(\text{unit})$.

Let $(\tX',X,f')$ be a compactification that is regular with respect to the given coordinates.
By \cref{prop:line-position}, $f'$ contracts $\tl$ to $p$, so the units have order $0$ along
$\tl$, and
\begin{equation}\label{eq:degrees-order}
  \deg P=d_Dd_2\cdot\ord_{\tl}(\xi_p\circ f'),\qquad
  \deg Q=d_Rd_2\cdot\ord_{\tl}(\xi_p\circ f') . \qedhere
\end{equation}
\end{proof}

\subsection{The line and the chain between \texorpdfstring{$\tL_2$}{L2} and
\texorpdfstring{$\tD$}{D}}

We next locate $\tl$ relative to the chain between $\tL_2$ and $\tD$.

\begin{lemma}[The compactification associated with the coordinates]\label{lem:Y}
Let $F$ be an Orevkov map and $(x_1,x_2)$ polynomial coordinates of the domain. Blow up the
center of the valuation $\ord_{\tl}$ on $\hX$ if it is a point, then its center on the new
surface if it is a point, and so on.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:Y:a} This process stops after finitely many steps, at a surface $Y$ on which the
center of $\ord_{\tl}$ is a curve $\tl$. With the composition $f_Y\colon Y\to X$ of $Y\to\hX$
and $\hf$, the triple $(Y,X,f_Y)$ is a compactification of $F$ that is regular with respect to
$(x_1,x_2)$. Every compactification of $F$ that is regular with respect to $(x_1,x_2)$ is
obtained from $Y$ by blow-ups at points of the boundary.
\item\label{lem:Y:b} Each center of the blow-ups that compose $Y\to\hX$ is a point of $\Lambda$,
or the point $\tL_2\cap\tD$ if $\Lambda$ is empty, or a point of an exceptional curve over such a
point. The exceptional curves of $Y\to\hX$ are contracted by $f_Y$ to the point $p$. If
$Y=\hX$, then $\tl$ is a component of $\Lambda$.
\item\label{lem:Y:c} The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every center of the blow-ups that compose $Y\to\hX$ is an intersection point of two
components of the boundary.
\item The curve $\tl$ lies on the path that joins $\tL_2$ to $\tD$ in the dual graph of the
boundary $\tL_Y$ of $Y$.
\item The triple $(Y,X,f_Y)$ satisfies \ref{ass:F1}--\ref{ass:F7}.
\end{enumerate}
\end{enumerate}
\end{lemma}

We call $(Y,X,f_Y)$ the compactification \emph{associated with} the coordinates $(x_1,x_2)$, and
write $\sigma\colon Y\to\PPd$ for the extension of the identity of $\Cd$.

\begin{proof}
A regular compactification dominates $\hX$, and $\tl$ is a curve on it. So the center of
$\ord_{\tl}$ becomes a curve after finitely many blow-ups, and by \cref{prop:line-position} all the
centers lie over the chain formed by $\tL_2$, $\Lambda$ and $\tD$. A blow-up at a point where two curves of the chain between $\tL_2$ and
$\tD$ meet makes the chain longer, and a blow-up at any other point starts a branch off the chain.
This gives \ref{lem:Y:c}.

\ref{lem:Y:a} Let $(\tX',X,f')$ be a compactification that is regular with respect to
$(x_1,x_2)$, with $\pi\colon\tX'\to\hX$ and $\sigma'\colon\tX'\to\PPd$
\textup{(}\cref{lem:common}\ref{lem:common:a}, \cref{lem:domination}\textup{)}. The center of
$\ord_{\tl}$ on a surface dominated by $\tX'$ is the image of the curve $\tl\subset\tX'$. By
\cref{lem:centre}\ref{lem:centre:b}, the process stops at a surface $Y$, and $\pi$ factors as
$\tX'\to Y\to\hX$. The surface $Y$ and the morphism $Y\to\hX$ are determined by the valuation
$\ord_{\tl}$, so they do not depend on $\tX'$. By \cref{lem:identity}, $Y\setminus\Cd$ has
simple normal crossings, and $Y\to\hX$ and $\pi'\colon\tX'\to Y$ are compositions of blow-ups at
points of the boundary. The curves contracted by $\pi'$ are components of $\tL'$ other than
$\tl$, so $\sigma'$ contracts them. The fibers of $\pi'$ are connected
\cite[Chapter~III, Corollary~11.4]{Hartshorne1977}, $\sigma'$ is constant on
them, and $Y$ is normal. Hence $\sigma'$ factors through a morphism $\sigma\colon Y\to\PPd$,
which extends the identity of $\Cd$.

\ref{lem:Y:b} By \cref{prop:line-position}, the image of $\tl\subset\tX'$ in $\hX$ is a component
of $\Lambda$, in which case $Y=\hX$, or a point of $\Lambda$, or the point $\tL_2\cap\tD$ if
$\Lambda$ is empty. In the last two cases, each further center is the image of $\tl$ on the
surface obtained so far, and it lies on the exceptional curve of the preceding blow-up. The point
is mapped to $p$, as in the proof of \cref{prop:line-position}, and so are the exceptional curves
over it.

\ref{lem:Y:c} If $Y=\hX$, all three statements hold, by \ref{lem:Y:b} and \cref{prop:shape}. Let
$Y\ne\hX$.

\textup{(i)}$\Rightarrow$\textup{(ii)} and \textup{(iii)}. By \ref{lem:Y:b}, the first center is
an intersection point of two consecutive curves of the chain formed by $\tL_2$, the components of
$\Lambda$ and $\tD$. A blow-up at such a point inserts the exceptional curve into this chain, and
by \ref{lem:Y:b} the next center lies on it. So all the centers are intersection points of
consecutive curves of the chain between $\tL_2$ and $\tD$. Hence $\tL_Y$ is obtained from $\hL$
by replacing $\Lambda$ by a longer linear chain $\Lambda_Y$ that joins $\tL_2$ to $\tD$, and
$\tl$, the last exceptional curve, is a component of $\Lambda_Y$. No valency changes. The new
curves are contracted to $p$, so they lie in $f_Y^{-1}(L)$. The curves $\tD$ and $H$, the curves
over $L_1$ and $L_2$, the points of $\tL_1$ and $\tL_2$ with their ramification indices, and the
branches at them other than the one that contains $\tD$ are the same as in $\hX$. So
\ref{ass:F1}--\ref{ass:F6} and \ref{ass:F7prime} pass from $\hX$
\textup{(}\cref{prop:shape}\textup{)} to $Y$, and \ref{ass:F7} holds.

\textup{(iii)}$\Rightarrow$\textup{(ii)} is contained in \ref{ass:F7}.

\textup{(ii)}$\Rightarrow$\textup{(i)}. Suppose that some center lies on only one component of the
boundary, and let $z$ be the first such center, on the component $C$. By the argument for
\textup{(i)}$\Rightarrow$\textup{(ii)}, the centers before $z$ are intersection points of
consecutive curves of the chain between $\tL_2$ and $\tD$. The point $z$ is a point of $\Lambda$
or lies on the exceptional curve of the preceding blow-up, by \ref{lem:Y:b}. So
$C$ is a component of this chain other than $\tL_2$ and $\tD$. The preimage of $z$ in $Y$ is
connected, it meets the proper transform of $C$, and it meets no other curve of $\tL_Y$ outside
itself. So it is a branch of $\tL_Y$ at $C$. By \ref{lem:Y:b}, $\tl$ lies in this branch, and
$\tL_2$ and $\tD$ do not. A path between two vertices outside a branch at $C$ does not enter the
branch. So $\tl$ does not lie on the path from $\tL_2$ to $\tD$.
\end{proof}

\begin{lemma}\label{lem:fibres}
Let $F$ be an Orevkov map, $(x_1,x_2)$ polynomial coordinates of the domain and $(Y,X,f_Y)$
the associated compactification. For general $c\in\C$, the closure $\tilde\ell_c$ in $Y$ of the fiber
$P^{-1}(c)$ meets $\tL_Y$ only in points of curves that are mapped onto the end curve $E_R$ of
$\gR$, and in points of $\tD$. It meets curves of both kinds. The curves mapped onto $E_R$ are
components of the twigs of $\tL_Y$ at $\tL_1$ over $p_R$. In particular, $\tilde\ell_c$ does not meet
$\tl$. The same holds for $Q$, with $E_D$ and $p_D$ in the place of $E_R$ and $p_R$.
\end{lemma}

\begin{proof}
By \cref{lem:first-stage}\ref{lem:first-stage:c} and the choice of $u$, the curve $\ell_c$ meets
$L$ in a single point $p_c$. It lies on $E_R$ and on no other component of $L$, and $\ell_c$ is
transversal to $E_R$ there. The curve $\tilde\ell_c$ is the closure of $f_Y^{-1}(\ell_c)\cap\Cd$, so
\[
  \tilde\ell_c\cap\tL_Y\subset f_Y^{-1}(p_c)\cup\bigl(\tilde\ell_c\cap(\tD\cup H)\bigr).
\]
The chain $H$ is mapped to a point of $\Cr$, and for general $c$ the line $\ell_c$ does not pass
through this point. So $\tilde\ell_c\cap H=\emptyset$. The point $p_c$ lies on only one component of $L$ and is different
from $p$. So $\bar X$ is smooth over $p_c$ \textup{(}\cref{lem:local-boundary}\ref{lem:local-boundary:b}\textup{)}, and $Y\to\bar X$ is an isomorphism there,
because $p_c\ne p$ \textup{(}\cref{lem:Y}\ref{lem:Y:b}\textup{)}. Hence $f_Y^{-1}(p_c)$ is a
finite set of points of the curves mapped onto $E_R$. The image in $\bar X$ of each of these
curves lies in a connected component $W$ of $\bar f^{-1}(V_R)$. As $W$ maps onto $V_R$, it
contains a point of $\tL_1$ over $p_R$, and the curve lies in the twig at this point
\textup{(}\cref{lem:canonical}\ref{lem:canonical:leaves}\textup{)}. The curve $\tl$ is mapped to
$p\ne p_c$, and the points of $\tilde\ell_c\cap\tD$ are mapped to points of $D$, hence do not lie on
$\tl$. So $\tilde\ell_c\cap\tl=\emptyset$.

It remains to see that $\tilde\ell_c$ meets curves of both kinds. As $f_Y$ is surjective, there is a point
$z$ over $p_c$. In local coordinates $(\tilde\xi_z,\tilde\eta_z)$ at $z$ and suitable coordinates at $p_c$,
the map $f_Y$ has the form $(\tilde\xi_z,\tilde\eta_z)\mapsto(\tilde\xi_z,\tilde\eta_z^{n_C})$, where $C=\{\tilde\eta_z=0\}$ is
the curve over $E_R$ and $n_C$ is the ramification index along it. This holds because $f_Y$ is a finite
covering near $z$ branched only along this smooth curve, whose map to $E_R$ is unramified at $z$
\textup{(}\cref{lem:local-boundary}\ref{lem:local-boundary:b}\textup{)}. %
As $\ell_c$ is transversal to
$E_R$, the curve $f_Y^{-1}(\ell_c)$ is near $z$ a smooth curve through $z$ whose other points lie
in $\Cd$. So $z\in\tilde\ell_c$. The line $\ell_c$ meets $D$ in
$d_Dd_2\ge1$ points. For general $c$, $\ell_c$ is transversal to $D$ at these points, and near the
points of $\tD$ over them $f_Y$ has the form $(\tilde\xi_z,\tilde\eta_z)\mapsto(\tilde\xi_z,\tilde\eta_z^n)$ with
$\tD=\{\tilde\eta_z=0\}$. By the
same argument, $\tilde\ell_c$ passes through these points of $\tD$.
\end{proof}

\begin{proposition}\label{prop:two-points}
Let $F=(P,Q)$ be an Orevkov map, $(x_1,x_2)$ polynomial coordinates of the domain, and
$(Y,X,f_Y)$ the associated compactification, with $\sigma\colon Y\to\PPd$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:two-points:a} The polynomials $P$ and $Q$ have the same points at infinity, namely the
points $\sigma(\tL_1)$ and $\sigma(\tD)$ of $\tl$, which may coincide. In particular, there are at
most two.
\item\label{prop:two-points:b} The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}, ref=\textup{(\roman*)}]
\item\label{prop:two-points:i} The polynomial $P$ has two points at infinity.
\item\label{prop:two-points:ii} The curves $\tL_1$ and $\tD$ lie in different branches of $\tL_Y$
at $\tl$.
\item\label{prop:two-points:iii} The triple $(Y,X,f_Y)$ satisfies \ref{ass:F1}--\ref{ass:F7}.
\item\label{prop:two-points:iv} There is a compactification of $F$, regular with respect to
$(x_1,x_2)$, that satisfies \ref{ass:F1}--\ref{ass:F7}.
\end{enumerate}
\item\label{prop:two-points:c} If $P$ has only one point at infinity, then $\tl$ has valency $1$
in $\tL_Y$, it does not lie on the path that joins $\tL_2$ to $\tD$, and $\sigma$ has only one
center on $\tl$.
\end{enumerate}
\end{proposition}

In \ref{prop:two-points:c}, the branch of $\tL_Y$ that contains $\tl$ is attached to a component
of the chain between $\tL_2$ and $\tD$ other than $\tL_2$ and $\tD$, by the proof of
\cref{lem:Y}\ref{lem:Y:c} \textup{(}\cref{fig:line}\textup{)}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  v/.style={circle,fill,inner sep=0pt,minimum size=4pt},
  br/.style={decorate,decoration={brace,amplitude=4pt,raise=3pt}},
  sm/.style={font=\scriptsize},
  grp/.style={font=\scriptsize,align=center,inner sep=1pt},
]
\begin{scope}
\node[font=\small] at (-1.2,1.0) {(i)};
\coordinate (T2) at (0,0);
\coordinate (l)  at (1.9,0);
\coordinate (D)  at (3.8,0);
\coordinate (H)  at (5.2,0);
\draw[dashed] (-1.0,0) -- (-0.25,0);
\draw (-0.25,0) -- (T2);
\draw (T2) -- ($(T2)!0.25!(l)$);
\draw[dashed] ($(T2)!0.25!(l)$) -- ($(T2)!0.75!(l)$);
\draw ($(T2)!0.75!(l)$) -- (l) -- ($(l)!0.25!(D)$);
\draw[dashed] ($(l)!0.25!(D)$) -- ($(l)!0.75!(D)$);
\draw ($(l)!0.75!(D)$) -- (D) -- ($(D)!0.3!(H)$);
\draw[dashed] ($(D)!0.3!(H)$) -- (H);
\node[v,label=above:$\tL_2$] at (T2) {};
\node[v,label=above:$\tl$] at (l) {};
\node[v,label=above:$\tD$] at (D) {};
\node[sm,above] at (H) {$H$};
\node[sm,left] at (-1.0,0) {$\tL_1$ side};
\draw[br] ($(D)!0.06!(T2)$) -- ($(T2)!0.06!(D)$)
  node[midway,below=7pt,grp] {the chain between $\tL_2$ and $\tD$ in $Y$\\ (the chain $\Lambda$ of (Sh7))};
\end{scope}
\begin{scope}[yshift=-2.9cm]
\node[font=\small] at (-1.2,1.0) {(ii)};
\coordinate (T2) at (0,0);
\coordinate (C)  at (1.9,0);
\coordinate (D)  at (3.8,0);
\coordinate (H)  at (5.2,0);
\coordinate (l)  at (1.9,-1.4);
\draw[dashed] (-1.0,0) -- (-0.25,0);
\draw (-0.25,0) -- (T2);
\draw (T2) -- ($(T2)!0.25!(C)$);
\draw[dashed] ($(T2)!0.25!(C)$) -- ($(T2)!0.75!(C)$);
\draw ($(T2)!0.75!(C)$) -- (C) -- ($(C)!0.25!(D)$);
\draw[dashed] ($(C)!0.25!(D)$) -- ($(C)!0.75!(D)$);
\draw ($(C)!0.75!(D)$) -- (D) -- ($(D)!0.3!(H)$);
\draw[dashed] ($(D)!0.3!(H)$) -- (H);
\draw (C) -- ($(C)!0.3!(l)$);
\draw[dotted, thick] ($(C)!0.3!(l)$) -- (l);
\node[v,label=above:$\tL_2$] at (T2) {};
\node[v,label=above:$C$] at (C) {};
\node[v,label=above:$\tD$] at (D) {};
\node[v,label=left:$\tl$] at (l) {};
\node[sm,above] at (H) {$H$};
\node[sm,left] at (-1.0,0) {$\tL_1$ side};
\node[grp,right] at ($(C)!0.6!(l)+(0.15,0)$)
  {the branch at $C$ that contains $\tl$,\\ mapped to $p$};
\end{scope}
\end{tikzpicture}
\caption{The proper transform $\tl$ of the line at infinity in the compactification $Y$
associated with polynomial coordinates of the domain
\textup{(}\cref{lem:Y,prop:two-points}\textup{)}. Only the part of the boundary beyond $\tL_2$ is
drawn. The rest is as in \cref{fig:domain}. Dashed segments are linear chains, possibly empty.
In~(i), $P$ has two points at infinity. Here, $\tl$ is a component of the chain between $\tL_2$ and
$\tD$, and \ref{ass:F7} holds. In~(ii), $P$ has one point at infinity. Here, $\tl$ has valency $1$ and
lies in a branch attached to a component $C$ of that chain other than $\tL_2$ and $\tD$. The dotted
segment stands for the rest of this branch. In both cases, $\tl$ is mapped to $p$.}
\label{fig:line}
\end{figure}

\begin{proof}
The proof of \ref{prop:two-points:b} rests on the observation that the branches of the boundary at
$\tl$ are the fibers of $\sigma$ over the points of $\tl$ at which $\sigma$ is not an isomorphism.

\emph{The branches at $\tl$ and the centers of $\sigma$.} Let $(\tX',X,f')$ be a compactification
of $F$ that is regular with respect to $(x_1,x_2)$, with $\sigma'\colon\tX'\to\PPd$. Let $z$ be
a point of $\tl$ over which $\sigma'$ is not an isomorphism. The fiber $\sigma'^{-1}(z)$ is
connected, and it meets $\tl$ in one point, because $\sigma'|_{\tl}$ is an isomorphism onto the
line $\tl$ of $\PPd$.
As $\tL'$ has simple normal crossings, exactly one component of $\sigma'^{-1}(z)$ passes through
this point. Hence the exceptional curves over $z$ form one branch of $\tL'$ at $\tl$. Conversely,
every branch at $\tl$ is connected and consists of curves contracted by $\sigma'$, so it is
contracted to one point. Thus two components of $\tL'$ other than $\tl$ are mapped by $\sigma'$
to the same point of $\tl$ if and only if they lie in the same branch at $\tl$.

By \cref{prop:line-position}, $\tl$ is contracted to $p$, so $\tl$ is neither $\tL_1$ nor $\tD$,
nor a component of a twig at $\tL_1$, nor a component of the chain $\tilde\gamma_Q$ between $\tL_1$
and $\tL_2$.

\ref{prop:two-points:a} For general $c$, the closure in $\PPd$ of the fiber $P^{-1}(c)$ is $\sigma(\tilde\ell_c)$, and it
meets $\tl$ in $\sigma(\tilde\ell_c\cap\tL_Y)$. By \cref{lem:fibres}, $\tilde\ell_c\cap\tL_Y$ consists of points of
twigs at $\tL_1$ over $p_R$ and of points of $\tD$, and there are points of both kinds. A twig at
$\tL_1$ does not contain $\tl$, so it lies in the same branch at $\tl$ as $\tL_1$, and $\sigma$
maps it to the point $\sigma(\tL_1)$. Hence the points at infinity of $P$ are $\sigma(\tL_1)$ and
$\sigma(\tD)$. For $Q$, the same argument applies, with the twigs over $p_D$.

\ref{prop:two-points:b} By \ref{prop:two-points:a} and the first step,
\ref{prop:two-points:i}$\Leftrightarrow$\ref{prop:two-points:ii}. Two vertices of a tree lie in
different branches at a third vertex if and only if this vertex lies on the path between them.
The path from $\tL_1$ to $\tD$ consists of $\tL_1$, the chain $\tilde\gamma_Q$, the
curve $\tL_2$ and the path from $\tL_2$ to $\tD$, and $\tl$ is not one of the curves before
$\tL_2$ or $\tL_2$ itself. So \ref{prop:two-points:ii} holds if and only if $\tl$ lies on the path
from $\tL_2$ to $\tD$, which by \cref{lem:Y}\ref{lem:Y:c} is equivalent to
\ref{prop:two-points:iii}. As $(Y,X,f_Y)$ is regular with respect to $(x_1,x_2)$,
\ref{prop:two-points:iii} implies \ref{prop:two-points:iv}.

\ref{prop:two-points:iv}$\Rightarrow$\ref{prop:two-points:i}. Let $(\tX',X,f')$ be a
compactification that is regular with respect to $(x_1,x_2)$ and satisfies
\ref{ass:F1}--\ref{ass:F7}. By \cref{lem:Y}\ref{lem:Y:a}, there is a morphism
$\pi'\colon\tX'\to Y$ with $\sigma'=\sigma\circ\pi'$. By \ref{ass:F4}--\ref{ass:F7}, in $\tL'$,
the curve $\tl$ lies on the path from $\tL_1$ to $\tD$. So $\tL_1$ and $\tD$ lie in different
branches at $\tl$, and $\sigma'(\tL_1)\ne\sigma'(\tD)$ by the first step. In $\tX'$ and in $Y$,
the curves $\tL_1$ and $\tD$ are the proper transforms of the only curve of $\bar X$ over $L_1$
and of the only curve of $\bar X$ over $D$. So $\pi'$ maps the curves $\tL_1$ and $\tD$ of
$\tX'$ onto those of $Y$. Hence $\sigma(\tL_1)\ne\sigma(\tD)$, and \ref{prop:two-points:i} follows
from \ref{prop:two-points:a}.

\ref{prop:two-points:c} By \ref{prop:two-points:b}, $\tL_1$ and $\tD$ lie in the same branch
$\Psi_0$ of $\tL_Y$ at $\tl$, and $\tl$ does not lie on the path from $\tL_2$ to $\tD$. Suppose that
there is another branch $\Psi'$ at $\tl$. The complement in $\hL$ of the branch
$\Psi_A$ at $\tL_2$ is connected and contains $\tL_1$. The components of
$\Lambda$, the exceptional curves of $Y\to\hX$ and the components of $H$ are contracted by $f_Y$
\textup{(}\cref{lem:Y}\ref{lem:Y:b}\textup{)}. So every curve of $\tL_Y$ that is mapped onto a
component of $L$ is the proper transform of a component of this complement. The proper transform
of this complement in $Y$ is connected and does not contain $\tl$, because $\tl$ lies over $\Lambda$ or
over the point $\tL_2\cap\tD$. So these curves lie in $\Psi_0$, and so do $\tD$ and $H$. Hence $f_Y$
contracts every component of $\Psi'$ to a point, and $f_Y(\Psi')$ is one point, because $\Psi'$ is
connected. By the first step, $\Psi'$ is the preimage under $\sigma$ of a point $z'$ of $\tl$.
Blow-ups at distinct points of $\tl$ can be performed in any order. So $\sigma$ factors as
$Y\to Y'\to\PPd$, where $Y\to Y'$ consists of the blow-ups of $\sigma$ over $z'$ and contracts
$\Psi'$ to a smooth point, and $Y'\to\PPd$ of the others. The surface $Y'$ is smooth and contains
$\Cd$, and its boundary is the total transform of $\tl$ and has simple normal crossings. The map
$f_Y$ is constant on the fibers of $Y\to Y'$, which are connected, and $Y'$ is normal. So $f_Y$
factors through a morphism $f_{Y'}\colon Y'\to X$. Thus $(Y',X,f_{Y'})$ is a compactification of
$F$ that is regular with respect to $(x_1,x_2)$. By \cref{lem:Y}\ref{lem:Y:a}, there is a morphism
$Y'\to Y$ that is the identity on $\Cd$. Its composition with $Y\to Y'$ is the identity of $Y$,
which contradicts the fact that $Y\to Y'$ contracts a curve. Hence $\Psi_0$ is the only branch at
$\tl$. So the valency of $\tl$ is $1$, and $\sigma$ has exactly one center on $\tl$.
\end{proof}

\begin{lemma}[Abhyankar]\label{lem:abhyankar}
Let $F=(P,Q)\colon\Cd\to\Cr$ be a non-injective Keller map. In polynomial coordinates of the
domain in which the degree of $P$ is minimal, $P$ has two points at infinity.
\end{lemma}

\begin{proof}
If the degree of $P$ is $1$, then $P=x_1$ after an affine change of coordinates, and the
condition on the Jacobian determinant gives a constant $c\ne0$ such that $Q-cx_2$ is a polynomial
in $x_1$. Then $F$ is an automorphism, which is excluded. So $\deg P\ge2$. By
\cite[Theorem~(19.2)]{Abhyankar1977}, if $P$ has only one point at infinity and $\deg P\ge2$,
there are polynomial coordinates in which the degree of $P$ is smaller. These are coordinates of
the domain, because the proof of \cite[Theorem~(19.2)]{Abhyankar1977} changes them by a linear
automorphism followed by an automorphism $(x_1,x_2)\mapsto(x_1+cx_2^{j},x_2)$ or
$(x_1,x_2)\mapsto(x_1,x_2+cx_1^{j})$ \cite[Remark~(19.3)]{Abhyankar1977}, and the range is not
changed. Hence $P$ has at least two points at infinity, and it has at most two by
\cite[Corollary~(18.15)]{Abhyankar1977} \textup{(}for an Orevkov map also by
\cref{prop:two-points}\ref{prop:two-points:a}\textup{)}.
\end{proof}

\begin{proof}[Proof of \cref{thm:coordinates}]
\ref{thm:coordinates:a} is \cref{prop:line-position}. \ref{thm:coordinates:b} is the equivalence of
\ref{prop:two-points:i} and \ref{prop:two-points:iv} in
\cref{prop:two-points}\ref{prop:two-points:b}. Its last sentence is \ref{ass:F7}. \ref{thm:coordinates:c} The degree of $P$ is a
positive integer, so there are coordinates in which it is minimal, and \cref{lem:abhyankar} applies
to them.
\end{proof}

\subsection{The degrees}

\begin{proof}[Proof of \cref{prop:degrees}]
The idea is to compute the determinant of a part of the chain between $\tL_2$ and $\tD$ in two
ways: by the edge formula, and in the toric surface over the neighborhood $V_p$ of $p$. The
second way gives the order of $\xi_p\circ f_Y$ along $\tl$, and \eqref{eq:degrees-order} gives
the degrees.

Let $(Y,X,f_Y)$ be the associated compactification. By
\cref{prop:two-points}\ref{prop:two-points:b}, $(Y,X,f_Y)$ satisfies
\ref{ass:F1}--\ref{ass:F7}. So $\tL_Y$ is $\hL$ with $\Lambda$ replaced by a linear chain
$\Lambda_Y$ that joins $\tL_2$ to $\tD$ and contains $\tl$. If $Y=\hX$, then $\Lambda_Y=\Lambda$
\textup{(}\cref{lem:Y}\ref{lem:Y:b}\textup{)}. Otherwise, this is shown in the proof of
\textup{(i)}$\Rightarrow$\textup{(ii)} in \cref{lem:Y}\ref{lem:Y:c}. Let $\Lambda'$ be the part of
$\Lambda_Y$ between $\tl$ and $\tD$.

\emph{The edge formula.} We apply \cref{lem:det}\ref{lem:det:c} to the vertices $\tl$ and $\tD$
of $\tL_Y$, across $\Lambda'$. Here, $\det\tL_Y=-1$, and the two branches at $\tl$ have
determinant $1$ \textup{(}\cref{prop:O-proclaim}\ref{prop:O-proclaim:a},\,\ref{prop:O-proclaim:b},
applied to $\sigma$\textup{)}.
The branches at $\tD$ are $H$, of determinant $d_H$, and $f_Y^{-1}(L)$, which contains $\tl$. The
latter is the total transform of $\hL_\infty$, because $Y\to\hX$ blows up points of $\hL_\infty$
and points over them. So its determinant is $\det\hL_\infty=d_\infty$
\textup{(}\cref{lem:det}\ref{lem:det:d}\textup{)}. Hence $-\det\Lambda'=1\cdot d_\infty-1\cdot d_H$, that
is, $\det\Lambda'=d_H-d_\infty$.

\emph{The toric surface.} Let $(\xi_p,\eta_p)$ be the local coordinates at $p$ with respect to
which the neighborhood $V_p$ of $p$ is toric \textup{(}\cref{def:neighborhoods}\textup{)}, with
$L_2=\{\xi_p=0\}$ and $D=\{\eta_p=0\}$. The rays of $L_2$ and $D$ are $(1,0)$ and
$(0,1)$.
Let $W_p$ be as in \cref{lem:canonical}\ref{lem:canonical:p}. Its degree over $V_p$ is $mn$
\textup{(}\cref{lem:local-boundary}\ref{lem:local-boundary:d}\textup{)}. By
\cref{lem:toric}\ref{lem:toric:a}, $W_p$ is an open subset of the toric surface of the cone
spanned by these rays with respect to a sublattice $\Xi\subset\Z^2$ of index $mn$. The vector
$(0,n)$ is primitive in $\Xi$, because $\hf$ ramifies along $\tD$ with index $n$. Over $W_p$, the surface
$\hX$ is the
minimal resolution of $W_p$, which is toric \textup{(}\cref{lem:toric}\ref{lem:toric:d}\textup{)},
and $\Lambda$ is the fiber over the point of $W_p$ over $p$
\textup{(}\cref{lem:canonical}\ref{lem:canonical:p}\textup{)}. The blow-ups of $Y\to\hX$ are
centered at fixed points of the torus, so they are toric as well. Hence each component of
$\Lambda_Y$ is the divisor of a vector $(i,j)$ that is primitive in $\Xi$, and $\xi_p\circ f_Y$
vanishes along it to the order $i$ \cite[\S3.3]{Fulton1993}. For the vector $(i,j)$ of $\tl$,
\cite[Proposition~1.5\,(d)]{Orevkov2001}, applied in a basis of $\Xi$, gives
\[
  \det\Lambda'=\frac{(i,j)\wedge(0,n)}{mn}=\frac im .
\]

Hence $\ord_{\tl}(\xi_p\circ f_Y)=i=m(d_H-d_\infty)=m(n+2d_H)$ by \eqref{eq:O15}, and
\eqref{eq:degrees-order} in the proof of \cref{cor:degree-ratio} gives the first expressions. For
the second, $m(n+2d_H)=-md_\infty+md_H$ by \eqref{eq:O15}, $-md_\infty=k_R/(\iota_D\iota_2)$ by \eqref{eq:closed}, and
$d_D=\iota_D\tilde d_D$, $d_2=\iota_2\tilde d_2$ by \eqref{eq:O11}. So $-md_\infty d_Dd_2=k_R\tilde d_D\tilde d_2$, and
$-md_\infty d_Rd_2=k_Rd_R\tilde d_2/\iota_D=\tilde d_2+k_D\tilde d_D\tilde d_2$, because $k_Rd_R=\iota_D+k_Dd_D$ by \eqref{eq:O12}.
\end{proof}
\section{Orevkov maps of small topological degree}\label{sec:degree}

This section proves \cref{cor:degree}. The numerical data of an Orevkov map with $N\le9$ are
unique. We call it $\mathfrak S(1)$, as it
is the first member of an infinite series of solutions $\mathfrak S(e)$ \cite{PaperII}. Its values
are
\begin{equation}\label{eq:S1}
\begin{gathered}
  N=9,\quad n=2,\quad m=1,\quad d_H=1,\quad d_\infty=-3,\quad n_1=n_2=1,\\
  m_1=9,\quad d_R=3,\quad d_D=4,\quad \iota_D=1,\quad \tilde d_D=4,\quad k_R=3,\quad k_D=2,\\
  \iota_Q=5,\quad k_Q=4,\quad m_2=5,\quad d_2=\tilde d_2=4,\quad \iota_2=1,\quad k_2=1,\\
  \iota_\Lambda=2,\quad d_Q=25,\quad \tilde d_Q=5,\quad d_2'=23,\quad \tilde d_1'=d_\Lambda=1 .
\end{gathered}
\end{equation}

\begin{proof}[Proof of \cref{cor:degree}]
Let $F$ be an Orevkov map with topological degree $N$. By \cref{prop:relations} and
\cref{lem:positive}, its numerical data are integers that satisfy the relations
\eqref{eq:O8}--\eqref{eq:O15}, with $d_\infty\le-2$, the others positive, $d_R,d_D\ge2$ and $k_D,k_Q,k_2\ge1$, and
\eqref{eq:closed} holds. So the numerical data satisfy the hypotheses of \texttt{BoundaryData}, a structure of the Lean
formalization, and $N=n_1m_1$ \textup{(}\cref{sec:computations}\textup{)}. The theorem
\texttt{BoundaryData.eq\_seriesIII\_one} states that the data of a \texttt{BoundaryData} with
$n_1m_1\le9$ have $n_1m_1=9$ and are, by \eqref{eq:O9} for $d_2'$, the data $\mathfrak S(1)$ of \eqref{eq:S1}. Hence $N\ge9$, with equality only for the data
$\mathfrak S(1)$. This is the result reported in \cite[\S2.4]{Orevkov2001}.

Suppose that $N=9$. By \cref{thm:coordinates}\ref{thm:coordinates:c}, there are polynomial
coordinates of the domain with respect to which $P$ has two points at infinity. In them,
\cref{prop:degrees} gives $\deg P=md_Dd_2(n+2d_H)=64$ and $\deg Q=md_Rd_2(n+2d_H)=48$.
A Keller map with these degrees is injective. Moh states this as part of his result for degrees at
most $100$ \cite[p.~211]{Moh1983}. For these degrees, his Appendix~II prints a reduction to $10$
unknown coefficients, but not the computation that completes it \cite[pp.~207--209]{Moh1983}.
Valqui, Guccione and Guccione solve the remaining equations by computer
\cite[\S3.5]{VGG2013}, and with \cite[Theorem~8.12]{GGV} this excludes the degrees. They are also
among the degrees excluded in \cite[Theorem~2.1]{GGHV}. As $F$ is not injective, $N\ne9$. For
Orevkov maps, \cite[Theorem~\PEmain{} with $e=1$]{PaperII} excludes $N=9$ without the degrees and without a computer.
\end{proof}
\section{Open questions}\label{sec:open}

The following questions concern the definition of an Orevkov map and the compactifications
used in this paper.

\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{open:figures} \emph{The curve over $L_1$.} Let $F$ have exactly one dicritical component,
and let its branch curve have one place at infinity and two characteristic pairs there. Is $L_1$
unsplit under $F$, as \cref{ass:class}\ref{ass:class:L1} requires? By \cref{thm:star}, this is
equivalent to asking whether some component of $L$ is unsplit under $F$.

\item\label{open:range} \emph{The compactification of the range.} Orevkov allows every
compactification of the range in which the complement of $\Cr$ and the closure of the branch curve have
normal crossings. The surface $X$ is the smallest of them that is obtained from $\PPr$ by
blow-ups at infinity. A smaller one can exist, for instance when $l$ is a $(-1)$-curve at the
end of a twig of $L$. This is the case for the branch curve of the example of \cite[\S3]{Orevkov2001},
which uses a compactification of the range that is not $X$ \cite[Fig.~7]{Orevkov2001}. Read on
a compactification on which $\ord_{L_1}$ has a curve as center, his assumption $(\ast)$ defines
the class of Orevkov maps \textup{(}\cref{cor:star-compactifications}\textup{)}. Is the class
smaller for compactifications on which $\ord_{L_1}$ has a point as center?

\item\label{open:general} \emph{Other classes.} %
Do \cref{thm:shape,thm:star,thm:coordinates} have
analogues for maps with several dicritical components, or for branch curves with three or more
characteristic pairs at infinity? Do they extend to the meromorphic immersions of $(+1)$-pairs of
\cite{Orevkov2001}? The proofs of this paper use that the domain is $\C^2$. The immersion of
\cite[\S3]{Orevkov2001}, which does not come from a polynomial map
\cite[Proposition~4.1]{Orevkov2001}, is constructed so that its
compactification at infinity has a prescribed boundary graph \cite[\S3.1, Fig.~7]{Orevkov2001}.
\end{enumerate}

\appendix
\crefalias{section}{appendix}
\section{Formalization}\label{sec:computations}

The proofs of this paper do not use computer calculations, except for the finite enumeration in
the proof of \cref{cor:degree}. The case $N=9$ of that proof rests on the cited exclusions of the
degrees $(64,48)$, some of which use computer calculations. This enumeration, the rules for determinants, the
arithmetic of \cref{lem:count,prop:line-branch,cor:leaves} and a part of the arithmetic of Orevkov's relations are proved in
Lean~4 with Mathlib.
The Lean files are in the public repository \cite{LeanRepo}.

The Lean files, with the extension \texttt{.lean}, are \texttt{Chain}, \texttt{Forest}, \texttt{ForestMatrix}, \texttt{Dual},
\texttt{Reduced}, \texttt{Proclaim}, \texttt{Shape}, \texttt{Relations}, \texttt{LinePosition}
and \texttt{Examples}, in the folder \texttt{PlaneJacobian/Orevkov}. They are written for Lean v4.37.0-rc1 and Mathlib at the tag of
the same name. They contain no \texttt{sorry} and declare no axioms, and the theorems of
\cref{tab:lean,tab:lean2} depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. In \cref{tab:lean,tab:lean2}, the names are in the namespace
\texttt{PlaneJacobian.Orevkov}, followed by \texttt{BoundaryData} for the files \texttt{LinePosition},
\texttt{Relations} and \texttt{Examples} unless they are marked OD \textup{(}for
\texttt{OrevkovData}\textup{)}, and by \texttt{LeafData} or \texttt{ShapeData}, marked LD or
SD, for the file \texttt{Shape}. Subscript digits in the names are typeset as subscripts.

\begin{table}[tbp]
\footnotesize
\begin{tabular}{@{}p{0.50\textwidth}l@{}}
\toprule
Statement & Lean theorems\\\midrule
\multicolumn{2}{@{}l}{\emph{Files \texttt{Chain}, \texttt{Forest}, \texttt{ForestMatrix},
\texttt{Dual}, \texttt{Reduced}, \texttt{Proclaim}}}\\[1pt]
\cref{lem:det}\ref{lem:det:a}: the determinant defined by the recurrence at an end vertex of a
chain, or by the vertex formula at the root of a tree, is that of minus the intersection matrix &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{det\_chainMatrix}, \texttt{chainDet\_cons}, \texttt{Forest.det\_mat},
\texttt{Forest.det\_mat\_tree}}\\[1pt]
\cref{lem:det}\ref{lem:det:b}: for chains; for trees, at an edge at the root &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{chainDet\_append}, \texttt{Forest.treeDet\_edge}}\\[1pt]
\cref{lem:det}\ref{lem:det:c}: the edge formula across a chain, for trees &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{Forest.treeDet\_mul\_chainDet}}\\[1pt]
\cref{lem:det}\ref{lem:det:d}: for chains, a point of the end curve and an intersection point;
for trees, a point of the root curve and its intersection with a neighbor &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{chainDet\_blowUp\_end}, \texttt{chainDet\_blowUp\_edge},
\texttt{Forest.treeDet\_blowUp\_vertex}, \texttt{Forest.treeDet\_blowUp\_edge}}\\[1pt]
\cref{lem:det}\ref{lem:det:e}: $\det[b_1,\dots,b_r]>\det[b_2,\dots,b_r]\ge1$; the chain is
determined by these two determinants; a chain of determinant $1$ is empty &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{chainDet\_tail\_lt}, \texttt{one\_le\_chainDet},
\texttt{chain\_ext\_of\_chainDet}, \texttt{chainDet\_eq\_one\_iff}}\\[1pt]
\cref{lem:dual}: the relations of its proof at $w=s$ and at $w\ne s$, for every value of
$\det\Gamma$ &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{Forest.ell\_relation\_root}, \texttt{Forest.ell\_relation}}\\[1pt]
\cref{prop:O-proclaim}: $\det\Gamma=-1$ in \ref{prop:O-proclaim:a}; \ref{prop:O-proclaim:b};
\ref{prop:O-proclaim:c} &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{Forest.Blown.treeDet\_eq}, \texttt{Forest.Blown.allOne},
\texttt{Forest.Blown.good}}\\[3pt]
\multicolumn{2}{@{}l}{\emph{File \texttt{Shape}}}\\[1pt]
\cref{lem:count}\ref{lem:count:b}--\ref{lem:count:d} &
\parbox[t]{0.45\textwidth}{\raggedright LD: \texttt{fu\_eq}, \texttt{fw\_eq},
\texttt{fu\_eq\_one}, \texttt{fu\_nonpos}, \texttt{fu\_of\_two}, \texttt{fw\_of\_none},
\texttt{fw\_of\_one}}\\[1pt]
\cref{lem:general}: \eqref{eq:g8}, \eqref{eq:g9}, $d_\infty<0$ and $d_\Lambda\le n$ &
\parbox[t]{0.45\textwidth}{\raggedright SD: \texttt{g8}, \texttt{g9}, \texttt{x\_pos},
\texttt{d}$\Lambda$\texttt{\_le}}\\[1pt]
\cref{prop:line-branch}, \cref{cor:leaves} &
\parbox[t]{0.45\textwidth}{\raggedright SD: \texttt{line\_branch}, \texttt{leaves}}\\[1pt]
the hypotheses are satisfiable &
\parbox[t]{0.45\textwidth}{\raggedright SD: \texttt{seriesIII},
\texttt{seriesIII\_leaves}}\\\bottomrule
\end{tabular}
\caption{Statements of this paper and their formal counterparts. The Lean code writes $x$ for
$-d_\infty$.}\label{tab:lean}
\end{table}

\begin{table}[tbp]
\footnotesize
\begin{tabular}{@{}p{0.50\textwidth}l@{}}
\toprule
Statement & Lean theorems\\\midrule
\multicolumn{2}{@{}l}{\emph{Files \texttt{LinePosition}, \texttt{Relations},
\texttt{Examples}}}\\[1pt]
the formulas \eqref{eq:closed}, with the denominators cleared &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{td}$_1$\texttt{\textquotesingle\_mul},
\texttt{x\_mul}}\\[1pt]
\cref{prop:relations}\ref{prop:relations:D2},\,\ref{prop:relations:T} and
\cref{rem:three-cases}: $\tilde d_2\ge2$, $d_A\ne1$, $d_T=1$; \eqref{eq:O15} and \eqref{eq:O10} &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{two\_le\_td}$_2$, \texttt{dA\_ne\_one}, \texttt{dT\_eq\_one}, \texttt{x\_eq}; OD:
\texttt{rel10\textquotesingle}}\\[1pt]
\cref{prop:relations}\ref{prop:relations:kappa}: $k_R\kappa=-\iota_D(d_2+m_2d_T)$ \textup{(}the form
of \eqref{eq:g8}\textup{)}, $\kappa\le-1$, $d_A=-\tilde d_2-n_2\kappa\le0$ &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{dT\_formula},
\texttt{kR\_mul\_kappa}, \texttt{kappa\_le}, \texttt{dA\_eq}, \texttt{dA\_nonpos}}\\[1pt]
\cref{lem:positive}: $k_D,k_Q,k_2\ge1$, $d_R,d_D\ge2$ and $d_\infty\le-2$ &
\parbox[t]{0.45\textwidth}{\raggedright OD: \texttt{one\_le\_kD};
\texttt{one\_le\_kQ}, \texttt{one\_le\_k}$_2$,
\texttt{two\_le\_dR}, \texttt{two\_le\_dD}, \texttt{two\_le\_x}}\\[1pt]
\cref{prop:degrees}: the two expressions for each degree agree &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{degP},
\texttt{degQ}}\\[1pt]
\eqref{eq:S1} satisfies the relations \textup{(}the case $e=1$\textup{)} &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{seriesIII}, \texttt{seriesIII\_rel9}}\\[1pt]
\cref{cor:degree}: the enumeration of the data with $N\le9$ &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{eq\_seriesIII\_one}}\\
\bottomrule\end{tabular}
\caption{Statements of this paper and their formal counterparts, continued. The Lean code writes
$x$ for $-d_\infty$.}\label{tab:lean2}
\end{table}

The formal statements are about trees with an integer at each vertex, integers and finite lists.
A tree of curves is encoded by the numbers $-t^2$ at its vertices $t$, the self-intersections with
the sign changed, and the trees of \cref{prop:O-proclaim} are defined by the effect of a blow-up on
these numbers. That the boundary of a surface is such a tree
is not formalized. Every other geometric fact enters as a hypothesis of one of the following
structures or, for the position of the line at infinity, of the theorems \texttt{line\_branch} and
\texttt{leaves}. Each hypothesis is a statement proved in this paper.
\begin{itemize}
\item \texttt{BoundaryData} \textup{(}file \texttt{LinePosition}\textup{)}. It consists of integers named as in
\cref{def:data}, with $x=-d_\infty$, together with the determinants $d_T$ and $d_A$ of the branches at $\tL_2$ that
contain $\tL_1$ and $\tD$. %
The hypotheses are the positivity of the numerical data other than $k_R$, $d_D$, $d_2$ and
$x$, which the formalization derives \textup{(}with $k_D,k_Q,k_2\ge0$\textup{)}, the relations \eqref{eq:O11}--\eqref{eq:O14} with
the denominators cleared, and the two relations \eqref{eq:withT}. They also include the edge
formula $-d_\infty d_A=d_\Lambda-d_T\tilde d_2d_H$ and the disjunction
\begin{gather*}
  (d_T=1\ \text{or}\ \tilde d_2=1)\quad\text{or}\quad\bigl(d_T\ge1\ \text{and}\ (d_T=1\ \text{or}\ d_A=1)\bigr)\\
  \text{or}\quad(d_A=1\ \text{or}\ \tilde d_2=1) ,
\end{gather*}
whose three members are what \cref{lem:common}\ref{lem:common:d},\,\ref{lem:common:e} give at
$\tL_2$ for the three positions of the line at infinity in \cref{rem:three-cases}. Nothing is assumed about the signs
of $d_T$ and $d_A$. For an Orevkov map, the hypotheses hold with $d_T=1$. Indeed, the signs are given by
\cref{lem:positive}, the relations are \cref{prop:relations}\ref{prop:relations:a}, and the edge
formula is the formula for $d_A$ in \cref{prop:relations}\ref{prop:relations:kappa} together with
$-d_\infty=d_H+n$.
\item \texttt{LeafData} and \texttt{ShapeData} \textup{(}file \texttt{Shape}\textup{)}.
\texttt{LeafData} consists of the positive integers $d_R$, $d_D$, $d_2$, $m_1$, of $\iota_Q$, $m_2$,
$\iota_\Lambda$ and of three lists, of the determinants $\tilde d_z$ of the twigs of
\cref{subsec:shape-notation} for $z$ in $I_R$, in $I_D$ and in $I_2$. The hypotheses are that the
numbers of the three lists divide $d_R$, $d_D$ and $d_2$, that the ramification indices
$d_R/\tilde d_z$ \textup{(}$z\in I_R$\textup{)}, $d_D/\tilde d_z$ \textup{(}$z\in I_D$\textup{)} and
$d_2/\tilde d_z$ \textup{(}$z\in I_2$\textup{)} add up to $m_1$, $m_1$ and $m_2$, and \cref{lem:count}\ref{lem:count:a}. \texttt{ShapeData} adds the other
numbers of \cref{subsec:shape-notation}, with $n,n_1,n_2,m>0$. Its hypotheses are
\eqref{eq:g1} and \eqref{eq:g2} with the denominators cleared, \eqref{eq:g3}--\eqref{eq:g5},
\eqref{eq:g7}, $\gcd(d_R,d_D)=1$ \eqref{eq:coprime}, $\iota_Q\le m_1$
\textup{(}\cref{lem:canonical}\ref{lem:canonical:copies}\textup{)}, $n_1\iota_Q=n_2m_2$
\textup{(}\cref{lem:canonical}\ref{lem:canonical:main}\textup{)} and $d_H>0$
\textup{(}\cref{lem:a-positive}\textup{)}. The relation \eqref{eq:g6} is not a hypothesis, and
\eqref{eq:g8} and \eqref{eq:g9} are proved from the others. The position of $\tl$ enters only the
theorems \texttt{line\_branch} and \texttt{leaves}. The theorem \texttt{line\_branch} assumes \cref{lem:common}\ref{lem:common:d}
for $\Psi_A$, and for $\Psi_T$ if $\tl$ does not lie in it, and \cref{lem:common}\ref{lem:common:e} at
$\tL_1$ and at $\tL_2$. It also
assumes that $\tl$ lies in the branch at $\tL_1$ that contains $\tL_2$ if $\tl$ does not lie in
$\Psi_T$. The theorem \texttt{leaves} assumes \cref{lem:common}\ref{lem:common:e} at $\tL_1$ and at
$\tL_2$. Both state \cref{lem:common}\ref{lem:common:e} for the lists of the determinants of the
branches without the branch that contains $\tl$. The twigs of determinant $1$ over $p_Q$ are left
out of these lists, which only weakens the hypotheses. \item \texttt{OrevkovData} \textup{(}file \texttt{Relations}\textup{)}. It has the same integers without
$d_A$ and, in place of the edge formula and of the disjunction, the hypotheses $d_T>0$ and
``$\tilde d_2\ge2$ implies $d_T=1$''. Every \texttt{BoundaryData} gives an \texttt{OrevkovData}
\textup{(}\texttt{toOrevkovData}\textup{)}.
\end{itemize}

The hypotheses are satisfiable. The data \eqref{eq:S1} are an instance of \texttt{BoundaryData}
\textup{(}\texttt{seriesIII} for $e=1$\textup{)}, and, with the twigs of \cref{lem:dictionary}, they
satisfy the hypotheses of \texttt{ShapeData} and of \texttt{leaves} \textup{(}\texttt{seriesIII\_leaves}\textup{)}.

\begin{remark}[The three positions of the line at infinity]\label{rem:three-cases}
The disjunction in \texttt{BoundaryData} is what
\cref{lem:common}\ref{lem:common:d},\,\ref{lem:common:e} give at $\tL_2$ for the three positions of
$\tl$, namely outside the total transforms of $\Psi_T$ and of the twig of determinant $\tilde d_2$,
in the latter, and in the former. With the other hypotheses, the theorems \texttt{two\_le\_td}$_2$ and
\texttt{dA\_ne\_one} exclude $\tilde d_2=1$ and $d_A=1$, so the disjunction gives $d_T=1$
\textup{(}\texttt{dT\_eq\_one}\textup{)}.
Given the pattern of the twigs at $\tL_2$ that \texttt{BoundaryData} assumes, this is a second
proof of $d_T=1$ \textup{(}\cref{cor:leaves}\ref{cor:leaves:b}\textup{)} and of $\tilde d_2\ge2$.
\end{remark}

\begin{sloppypar}
\emph{The enumeration in the proof of \cref{cor:degree}.} The proof of
\texttt{BoundaryData.eq\_seriesIII\_one} bounds the data first. By \eqref{eq:O11} and \eqref{eq:O13}, $n=d_\Lambda(k_2+1)\ge2$, so
$-d_\infty=d_H+n\ge3$, and $m_1=k_Rd_R\ge2k_R\ge-2d_\infty\ge6$ by \cref{lem:positive} and \eqref{eq:closed}.
Hence $n_1=1$, and $2k_R\le m_1\le9$ gives $k_R=-d_\infty m\iota_D\iota_2\le4$, which forces $m=\iota_D=\iota_2=1$. Then $d_\infty$, $d_R$, $d_D$ and $k_2$ are bounded,
and the remaining cases are checked one by one. Finally, \eqref{eq:O9} gives
$d_2'=d_Rd_Dd_2-d_Q=23$, the value in \eqref{eq:S1}.
\end{sloppypar}

The derivation of the hypotheses above from the geometry is not formalized, and neither is the
use of the degrees in the proof of \cref{cor:degree}.

\end{document}